\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[letterpaper,hmargin=.95in,top=.97in,bottom=.98in,headheight=14pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage{booktabs,enumitem,needspace,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{173F60}
\definecolor{sea}{HTML}{086D70}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdftitle={On the support of a product of linear forms: weighted permanents and additive bases},
 pdfauthor={Amir Jafari and M. J. Moghaddamzadeh},
 pdfsubject={Coefficient bounds, Newton polytopes and Frobenius powers}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\setlist{nosep,leftmargin=2.1em,topsep=.3em}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{main}{Theorem}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newtheorem{question}{Question}
\newif\ifcomplements
\complementstrue
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\one}{\mathbf 1}
\newcommand{\cA}{\mathcal A}
\newcommand{\cV}{\mathcal V}
\newcommand{\cH}{\mathcal H}
\newcommand{\cX}{\mathcal X}

\newcommand{\cE}{\mathcal E}
\newcommand{\sM}{\mathsf M}
\newcommand{\diff}{\mathrm d}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\bx}{\operatorname{box}}
\newcommand{\bxo}{\operatorname{box}_0}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\cobx}{\operatorname{cobox}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\degen}{\operatorname{degen}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\prk}{\operatorname{perrank}}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\dec}{\operatorname{dec}}
\newcommand{\bc}{\operatorname{bcdec}}
\newcommand{\rbc}{\operatorname{rbcdec}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\ch}{\operatorname{char}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\T}{\mathsf T}
\title[Products of linear forms]{On the support of a product of linear forms\\
\large Weighted permanents and additive bases}
\author{Amir Jafari}
\address{Department of Mathematical Sciences, Sharif University, Tehran, Iran}
\email{amirjafa@gmail.com}
\author{M. J. Moghaddamzadeh}
\address{Department of Mathematical Sciences, Sharif University, Tehran, Iran}
\email{javad\_mz123@yahoo.com}
\date{December 20, 2026}
\begin{document}
\begin{abstract}
Different selections of variables from a product of linear forms
can give the same monomial and cancel. We study which coefficients
survive. Let $u^a=\prod_{i=1}^n u_i^{a_i}$ with $a_i\ge1$, put
$E_i=\prod_{\ell\ne i}u_\ell$, and let $T$ and $\Lambda$ denote the
support and the lattice points of the Newton polytope. We prove
\[
              T(u^a)+\Lambda(E_i)=\Lambda(u^aE_i)
\]
for every $i$ in characteristic zero and in characteristic
$p>|a|$ with $p\ge |a|+n-1$. For $n\ge2$ the second bound implies the first. The uniform threshold
$|a|+n-1$ for $n\ge2$ and the number of auxiliary factors are sharp
in general.

A directional derivative removes one prescribed label from a
coefficient certificate. This gives an alternative final step in the
weighted permanent theorem of Wu and Yang. In characteristic $p$ we
control their logarithmic exchanges by the excess on connected flats.
In particular Saxton's support condition guarantees an $n\times n$ minor
with nonzero permanent for $n$ rows whenever $p\ge2n-1$. We also give bounds for
products of two bases and, under a connected-flat hypothesis, the sharp
threshold $p\ge3r-1$ for rooted products of squares.

For powers up to $p-1$ we use private variables to reduce the problem
to Zhou's norm theorem. Among $p-1+a$ bases of $\F_p^n$, after any
$p-1$ deletions, one can select $an$ vectors whose subset sums meet
every box of side $p-a$. We determine the low-degree equations and
Hilbert function of the solution sets on the remaining columns, with
a sharp trade-off between degree and deletions. After $p-1+\delta$
deletions, $0\le\delta\le a$, a fixed set of $an-\delta$ vectors still
meets at least $(p-\delta)p^{n-1}$ translates of each such box by subset
sums. This bound is sharp.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{intro}

\subsection{The problem}
Expand a product of linear forms. Each term of the expansion comes from
selecting one variable from each factor. The exponent vectors that can
arise in this way are the lattice points of the Newton polytope of the
product. The coefficient of a monomial is a sum over all the selections
that produce it, and this sum can vanish. For instance $xy$ does not occur
in $(x+y)(x-y)$. This paper studies which coefficients survive.

Throughout, $K$ is a field and $u_1,\ldots,u_n$ are nonzero linear forms
in the variables $x_1,\ldots,x_m$ over $K$. We write
$u_i=\sum_jM_{ij}x_j$ and call $M$ the coefficient matrix. We use
$[n]=\{1,\ldots,n\}$ and $\N=\{0,1,\ldots\}$. For vectors of integers,
$|a|=\sum_ia_i$, $a(I)=\sum_{i\in I}a_i$, inequalities are coordinatewise,
and $\one$ is the vector of ones. For $a\in\N^n$ and $c\in\N^m$ put
\[
 u^a=\prod_{i=1}^nu_i^{a_i},\qquad
 R_c=K[x_1,\ldots,x_m]/(x_j^{c_j+1}:1\le j\le m).
\]
We call $a$ the \emph{exponents} and $c$ the \emph{capacities}. The
monomials $x^\alpha$ with $\alpha\le c$ form a basis of $R_c$. Our basic
question is the following.
\begingroup\renewcommand{\theHequation}{Q}
\begin{equation}\label{Q}\tag{Q}
\begin{minipage}{.86\textwidth}
\emph{Is $u^a\ne0$ in $R_c$? Equivalently, does $u^a$ have a nonzero
coefficient at some monomial $x^\alpha$ with $\alpha\le c$?}
\end{minipage}
\end{equation}
\endgroup
The Combinatorial Nullstellensatz \cite{Alon} gives the answer a concrete
meaning. If $u^a\ne0$ in $R_c$, then for all sets $X_j\subseteq K$ of size
$c_j+1$ and all sets $C_i\subseteq K$ of size $a_i$ there is a point
$x\in\prod_jX_j$ with $u_i(x)\notin C_i$ for every $i$
(Corollary~\ref{forbidden}). Two classical problems are the extreme cases.

\smallskip\noindent\textbf{Permanents.}
Let $a=\one$ and $c=\one$. The coefficient of a squarefree monomial
$\prod_{j\in J}x_j$ in $u_1\cdots u_n$ is the permanent of the $n\times n$
submatrix of $M$ on the columns in $J$. So \eqref{Q} asks for an
$n\times n$ submatrix with nonzero permanent. Kahn and Tarsi conjectured
that $[A\ A]$ contains one for every nonsingular square matrix $A$ (see
\cite{DeVos,Yu2}), and Saxton \cite{Saxton} and Yu \cite{Yu2} proposed
conditions on the supports of the rows alone. Write $\supp u_i$ for the set of indices $j$
with $M_{ij}\ne0$ and $J(I)=\bigcup_{i\in I}\supp u_i$. Wu and Yang
\cite{WY} proved, in characteristic zero and for $a\ge\one$, that
\begingroup\renewcommand{\theHequation}{W}
\begin{equation}\label{W}\tag{W}
 c(J(I))\ \ge\ a(I)+|I|-1\qquad\text{for every nonempty }I\subseteq[n]
\end{equation}
\endgroup
implies $u^a\ne0$ in $R_c$. This statement is equivalent to a weighted
conjecture of Yu \cite[Conjecture~L7.3]{Yu2}. For $a=c=\one$ the
hypothesis says that any $k$ rows of $M$ have nonzero entries in at least
$2k-1$ columns, which is Saxton's condition. Davis \cite{Davis} gave an
independent proof.

\smallskip\noindent\textbf{Additive bases.}
Let $K=\F_p$, $a=(p-1)\one$ and $c=\one$, and let $v_1,\ldots,v_m\in\F_p^n$
be the columns of $M$. If $u^a\ne0$ in $R_c$, some squarefree monomial
$\prod_{j\in J}x_j$ with $|J|=(p-1)n$ has a nonzero coefficient, and then
every vector of $\F_p^n$ is the sum of a sublist of $(v_j)_{j\in J}$, by a
criterion of Alon, Linial and Meshulam \cite{ALM}. The additive basis
conjecture of Jaeger, Linial, Payan and Tarsi \cite{JLPT} asks for a
number $c(p)$ such that the union of any $c(p)$ bases of $\F_p^n$ has
the additive basis property for every $n$. Keevash
\cite[Theorem~1.1]{K} and Zhou \cite[Theorem~1]{Zhou} proved it with
$2p-2$ bases. Lowen, Zhu and anonymous contributors \cite{LZ}
also announced this bound.

\smallskip
The two theorems are recent and their proofs are very different. Wu and
Yang use logarithmic differential forms. Zhou uses a complex over the
group algebra of $(\Z/p)^n$. Our aim is to extract from both proofs what
they say about \eqref{Q} in general: for arbitrary exponents, in arbitrary
characteristic, and with information on \emph{where} a surviving
coefficient lies.

To state the results we need two sets attached to a polynomial $g$. The
\emph{support} $T(g)$ is the set of exponents $\alpha$ with
$[x^\alpha]g\ne0$. The set $\Lambda(g)$ consists of the lattice points of
the Newton polytope of $g$. Thus $T(g)\subseteq\Lambda(g)$. For a product
of linear forms, $\Lambda(g)$ is the set of all exponent vectors that
selections can produce. We call them \emph{loads}. A load below $c$
exists exactly when a condition of Hall type holds
(Proposition~\ref{hall}). Question~\eqref{Q} is therefore a question
about the gap between $T(u^a)$ and $\Lambda(u^a)$.

\subsection{Characteristic zero: an exact sumset}
Our first theorem says that the gap is filled by the loads of a product
of only $n-1$ forms. For $i\in[n]$ put
\[
                    E=u_1\cdots u_n,\qquad E_i=E/u_i=\prod_{l\ne i}u_l .
\]
\begin{main}[Exact sumset]\label{A}
Let $\ch K=0$ and $a\ge\one$. For every $i\in[n]$,
\begin{equation}\label{sumset}
              T(u^a)+\Lambda(E_i)=\Lambda(u^aE_i).
\end{equation}
The number $n-1$ of auxiliary factors is best possible: for
$u_1\cdots u_n=x^n-y^n$ over $\C$, no product $E'$ of fewer than $n-1$
linear forms in $x,y$ satisfies $T(x^n-y^n)+\Lambda(E')=\Lambda((x^n-y^n)E')$.
\end{main}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.5cm,y=1cm,font=\small]
 \draw[ink!35,thick] (0,0)--(5,0);
 \foreach \i in {0,...,5}{
   \fill[ink] (\i,0) circle (2.1pt);
   \node[below=4pt] at (\i,0) {$(\i,\the\numexpr5-\i\relax)$};}
 \draw[sea,thick,rounded corners=5pt] (-.32,-.2) rectangle (2.32,.2);
 \draw[sea,thick,rounded corners=5pt] (2.68,-.2) rectangle (5.32,.2);
 \node[above] at (1,.25) {$(0,3)+\Lambda(E_i)$};
 \node[above] at (4,.25) {$(3,0)+\Lambda(E_i)$};
\end{tikzpicture}
\caption{Theorem~\ref{A} for $x^3-y^3$. The support is
$\{(3,0),(0,3)\}$, and $E_i$ is a product of two of the three linear
factors, with loads $(2,0),(1,1),(0,2)$. The two translates tile the six
lattice points of degree five. With fewer auxiliary factors a gap would
remain.}\label{tiling}
\end{figure}

The identity holds for any list of nonzero forms. It is strongest when
proportional forms are grouped, so that $n$ is the number of distinct
directions. Each load of $E_i$ has total degree $n-1$, whatever the
exponents $a$ are. So \eqref{sumset} locates a nonzero coefficient near
\emph{every} lattice point of the Newton polytope, with an error that does
not grow with the exponents. We state three consequences.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textbf{The weighted permanent theorem follows.} If \eqref{W} holds,
then some $E_i$ and some lattice point $c'\le c$ of $\Lambda(u^aE_i)$ can
be found by a short submodularity argument. Theorem~\ref{A} writes
$c'=\alpha+\gamma$ with $\alpha\in T(u^a)$, and $\alpha\le c$
(Corollary~\ref{wycor}).
\item \textbf{The error is controlled on both sides.} For every load
$\beta$ of $u^a$ and every load $\gamma$ of $E_i$ there are a nonzero term
$x^\alpha$ of $u^a$ and a second load $\gamma'$ of $E_i$ with
$\alpha-\beta=\gamma-\gamma'$. Hence $|\alpha_j-\beta_j|$ is at most the
number of forms involving $x_j$, and $\sum_j|\alpha_j-\beta_j|\le2(n-1)$
(Corollary~\ref{twosided}).
\item \textbf{No bound in terms of the loads alone is possible.} There are
products with a load below $\one$, a nonzero term below $2\cdot\one$,
and a lattice point at distance $\lfloor n/2\rfloor$ from the support
(Proposition~\ref{unbounded}).
\end{enumerate}

\subsection{Positive characteristic: large primes}
In characteristic $p$ the support of $(x+y)^p$ consists of just two
points. The next theorem gives the sharp uniform prime bound in terms
of the degree and the number of forms.

\begin{main}[Large primes]\label{Bthm}
Let $\ch K=p>0$, let $a\ge\one$ and put $N=|a|+n$. Suppose that
\begin{equation}\label{primecondition}
                     p>|a| \qquad\text{and}\qquad p\ge N-1 .
\end{equation}
Then the exact identity \eqref{sumset} holds for every $i\in[n]$.
Consequently $T(u^a)+\Lambda(E)=\Lambda(u^aE)$, and if \eqref{W} holds
then $u^a\ne0$ in $R_c$. For $n\ge2$ the bound $p\ge N-1$ alone suffices.
There are counterexamples with $n=2$ and $p=N-2$ for every prime $p$.
\end{main}

In particular $p\ge N$ always suffices. For $a=\one$ we obtain the
following statement. \emph{Let $M$ be an $n\times m$ matrix over a field
of characteristic $p\ge2n-1$. If any $k$ rows of $M$ have nonzero
entries in at least $2k-1$ columns, for every $1\le k\le n$, then $M$
has an $n\times n$ submatrix with nonzero permanent}
(Corollary~\ref{saxtonp}). No rank hypothesis is required.

Theorem~\ref{Bthm} follows from a more flexible criterion,
Theorem~\ref{flatbound}. Consider the list $\cA$ of the $m$ coordinates
and the $n$ forms. A \emph{flat} is the set of all members of $\cA$ in
some subspace. To a flat $F$ we attach the integer
\[
 \Delta(F)=\sum_{u_i\in F}(a_i+1)-\sum_{x_j\in F}c_j ,
\]
which compares the number of factors of $u^aE$ in $F$ with the capacity
of the coordinates in $F$. \textbf{Theorem~\ref{flatbound} gives a
nonzero coefficient below $c$ whenever $c$ is a load of $u^aE$ and
$\Delta(F)\le p$ for every proper connected flat.} The bound is sharp. For $(x_1+\cdots+x_{p+1})^p$ and $c=\one$ the only
violation is $\Delta=p+1$ on one flat, and the conclusion fails
(Example~\ref{sharpflat}). In characteristic zero there is no condition
on flats, and Theorem~\ref{flatbound} is the source of Theorem~\ref{A}.
The same criterion gives a nonzero permanental minor in the union of two
bases of $K^n$ even after one deletion whenever $p\ge2n-2$
(Corollaries~\ref{fewbases} and~\ref{fewdel}).
\subsection{Exponents up to \texorpdfstring{$p-1$}{p-1}: between permanent minors and additive bases}
When the total degree reaches $p$, Theorem~\ref{Bthm} does not
apply. In the additive basis problem the exponents are $p-1$ and the
number of factors is $(p-1)n$. For this range we use a different
principle, which requires nothing of the size of $p$. Instead it tests
the supports of all linear combinations of the forms. The following
theorem is its simplest consequence. It places permanental minors
$(a=1)$ and additive bases $(a=p-1)$ in one family.

\begin{main}[Between permanent minors and additive bases]\label{C}
Let $p$ be prime and $a,k$ integers with $1\le a\le p-1$ and
$0\le 2k\le p-1$. Let $M$ be an
$n\times m$ matrix over $\F_p$ whose columns are the union of $p-1+a$
bases of $\F_p^n$, from which at most $p-1-2k$ columns have been
deleted.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Nonvanishing.} The product $u_1^a\cdots u_n^a$ is nonzero in
$\F_p[x]/(x_1^2,\ldots,x_m^2)$. Consequently there is a set $J$ of $an$
columns of $M$ such that, for all subsets $T_1,\ldots,T_n$ of $\F_p$ with
$p-a$ elements, some subset of $J$ has its sum in
$T_1\times\cdots\times T_n$.
\item \emph{Equations.} Fix such sets $T_i$ and let
$\cX=\{x\in\{0,1\}^m:\ Mx\in T_1\times\cdots\times T_n\}$. Every
polynomial of degree $e\le k$ that vanishes on $\cX$ is a combination,
with polynomial coefficients and with all terms of degree at most $e$, of
the polynomials
\[
 x_j^2-x_j\quad(1\le j\le m),\qquad
 \prod_{\beta\in T_i}(u_i-\beta)\quad(1\le i\le n).
\]
The polynomials of degree at most $k$ define a space of functions on
$\cX$ of dimension
\[
        [t^k]\ \frac{(1+t)^m\,(1-t^{\,p-a})^n}{1-t}.
\]
\item \emph{Sharpness.} The number $p-1-2k$ of deletions cannot be
increased. For all $p$, $a$ and $k$ as above there are examples with
$p-2k$ deletions in which \textup{(i)} fails if $k=0$, and \textup{(ii)}
fails in degree $k$ if $k\ge1$.
\end{enumerate}
\end{main}

For $a=p-1$ the sets $T_i$ are single values. Part (i) then says that
$J$ is an additive basis. This is the theorem of Zhou \cite{Zhou}:
$2p-2$ bases suffice, even after $p-1$ deletions. For $a=1$ part (i)
gives an $n\times n$ submatrix with nonzero permanent in the union of
$p$ bases. The intermediate powers give a box condition. Among any six
bases of $\F_5^n$, after any four deletions, there are $2n$ vectors whose
subset sums meet every box $T_1\times\cdots\times T_n$ with $|T_i|=3$.
If a fifth vector is deleted, $2n-1$ vectors still suffice to meet at
least four fifths of the translates of every such box. More generally
Theorem~\ref{translates} gives sharp bounds on the number of translates
and on the dimension of polynomial functions on their set of shifts.

Part (ii) describes all equations through degree $k$. For $a=p-1$
we deduce it from Zhou's annihilator statement \cite[Section~7]{Zhou}.
With $a=p-1$ and $k=1$ it says
\emph{if at most $p-3$ columns are deleted from the union of $2p-2$ bases
of $\F_p^n$, then for every $b\in\F_p^n$ the subsets of the remaining
columns with sum $b$ affinely span the solution space of $Mx=b$}
(Example~\ref{affineex}).

Theorem~\ref{C} is a special case of results for arbitrary exponents
$a_i\le p-1$ and capacities $c_j\le p-1$, proved in
Section~\ref{additive}. The \textbf{subspace test}
(Theorem~\ref{subspace}) gives a condition under which $u^a\ne0$ in
$R_c$ and, more precisely, under which the annihilator of $u^a$ in low
degrees is generated by the powers $u_i^{\,p-a_i}$. If the test fails by
$d$, at most $d$ factors of $u^a$ have to be given up
(Theorem~\ref{omitp}). The mechanism is simple. We give each form $u_i$
a private variable $z_i$ of capacity $p-1-a_i$ and consider
$\prod_i(u_i+z_i)^{p-1}$. This reduces arbitrary exponents to the case of
equal exponents $p-1$, which is the theorem of Zhou. His theorem is the
external algebraic input for the subspace test.

\subsection{Two applications}
The flat criterion is well suited to products built from a few bases.
We give two examples. For $A\in\GL_d(K)$ let
$B_A=\prod_{i=1}^d(Ax)_i$ be the product of the forms given by the rows
of $A$.

\begin{main}[Two bases]\label{D}
Let $\ch K=p$ and $A\in\GL_d(K)$. Let $0\le a\le p-2$ and put
$a_*=\min\{a,\,p-2-a\}$. If
\[
 a_*=0\qquad\text{or}\qquad p\ \ge\ (a_*+1)\max\{1,d-2\},
\]
then $B_A^{\,a}$ has a nonzero term in which every exponent is at most
$a+1$. In particular:
\begin{enumerate}[label=\textup{(\roman*)}]
\item if $p=3$, or $p\ge5$ and $d\le p/2+2$, then $[A\ A]$ has a
$d\times d$ submatrix with nonzero permanent;
\item if $p\ge5$, and $d\le4$ or $p\ge3(d-2)$, then
$x_1\cdots x_d\,B_A^{\,2}$ has a nonzero term in which every exponent is
at most $4$.
\end{enumerate}
\end{main}

Part (i) is the conjecture of Kahn and Tarsi in characteristic $p$ for
matrices of order at most $p/2+2$. In characteristic zero both
statements hold for all $d$ (Corollary~\ref{basis}). The bound $4$ in
(ii) cannot be lowered (Section~\ref{certify}). The proof of
Theorem~\ref{D} uses the flat criterion twice, for $A$ and, through a
duality that exchanges the two bases, for $A^{-1}$.

For the second application let $Y_1$ be a set of coordinates and let
$Y_2,\ldots,Y_r$ be independent sets of linear forms in
$x_1,\ldots,x_d$, where $r\ge2$. Put
\[
 \Theta_Y=\prod_{L\in Y_1}L\ \cdot\ \prod_{i=2}^r\ \prod_{L\in Y_i}L^2 .
\]
Products of this shape arise as leading terms in the group algebra of
$\F_p^d$ when one looks for a point outside a union of hyperplanes
(Proposition~\ref{compression}).

\begin{main}[Rooted squares]\label{E}
Let $Y_1,\ldots,Y_r$ and $\Theta_Y$ be as above.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In characteristic zero, $\Theta_Y$ has a nonzero term in which
every exponent is at most $3r-2$. For every $r$ this bound is attained
over $\C$ with $d=2$.
\item In characteristic $p\ge3$ the same holds if
\[
            3\,\nu(F)-3(r-1)\,b(F)\ \le\ p
\]
for every proper connected flat $F$ of the list of the coordinates and
the forms in $Y_2,\ldots,Y_r$, where $\nu(F)$ and $b(F)$ are the numbers
of forms and of coordinates in $F$. Under this condition
$\Theta_Y\notin(x_1^p,\ldots,x_d^p)$ whenever $p\ge3r-1$.
\item The uniform threshold in \textup{(ii)} is sharp. For every prime
$p\equiv1\pmod3$ there are $r=(p+2)/3$ bases of $\F_p^3$ that satisfy
the condition in \textup{(ii)}, with $p=3r-2$ and
$\Theta_Y\in(x_1^p,x_2^p,x_3^p)$.
\end{enumerate}
\end{main}

The smallest example in (iii) consists of three bases of $\F_7^3$
(Example~\ref{seven}). In these examples there still are points outside
all the hyperplanes. They show that a prescribed product can vanish
although the nowhere-zero problem has a solution.

\subsection{The ideas}
Four ideas carry the paper.

\smallskip\noindent\emph{Reading the certificate.} Wu and Yang prove
their theorem by constructing a polynomial $H$ of degree $n$ with
$[x^c](u^aH)=1$. Every nonzero term of $H$ occurs in the product of the $n$ labels
left over by some basis of $\cA$, so its exponent is a load of $E$ (Lemma~\ref{compl}). The certificate thus shows that
$c-\alpha$ is a load of $E$ for some nonzero term $x^\alpha$ of $u^a$.

\smallskip\noindent\emph{Removing a prescribed factor.} Apply the
certificate with the $i$th exponent lowered by one. Its terms come from
bases of $\cA$. A basis avoiding $u_i$ already gives the desired type of
term. If a basis contains $u_i$, a derivative in the direction dual to
$u_i$ replaces it by a linear combination of bases avoiding $u_i$.
The only division is by $a_i$. This avoids the second copy of the list
used by Wu and Yang \cite[Section~5]{WY} and keeps the total weight at
$N-1$.

\smallskip\noindent\emph{Connected flats and the order of the
exchanges.} The polynomial $H$ is built by $N=|a|+n$ exchange steps,
which divide by integers. Wu and Yang order the steps, separately for
each flat, so that these integers are positive. This suffices in
characteristic zero. We show that the integers are differences of
counts over \emph{connected} flats, and that for each flat the steps can
be interleaved so that the integers stay between $1$ and $\max\{1,\Delta(F)-1\}$.
This gives the condition $\Delta(F)\le p$, and it explains why the
condition is sharp. Section~\ref{logproof} contains a complete proof of
the certificate theorem in all characteristics.

\smallskip\noindent\emph{Private variables.} This is the reduction of
arbitrary exponents to equal exponents described above.

\subsection{Relation to recent work}
We use two preprints of December 2026 as primary inputs. From Wu and Yang
\cite{WY} we take the method of logarithmic forms with parameters. Our
Section~\ref{logproof} follows their argument and can be read
independently of their paper. From Zhou \cite{Zhou} we use three
statements without reproving them: his Theorem~2, its extension to
annihilators at the end of his Section~7, and his Proposition~7. They
enter only in Section~\ref{additive}\ifcomplements; one lemma of the
complements, Lemma~\ref{strings}, also quotes the proof of his
Lemma~5\fi. We cite the numbering of Zhou's first version. The
prime-field criterion and the annihilator statement also appear in
\cite[Corollary~5 and Section~7.1]{ZhouII}. Keevash \cite{K} gives
a different proof of the additive basis conjecture. In
Theorem~\ref{translates} we adapt his argument on images of grids
\cite[Section~5.3]{K}. Sections~\ref{charzero}, \ref{flats},
\ref{two} and~\ref{rooted} do not depend on \cite{Zhou} or \cite{K}.

\subsection{Organization}
Table~\ref{summary} lists the main criteria for a nonzero coefficient.
Section~\ref{prelim} fixes notation. Section~\ref{charzero} proves
Theorem~\ref{A} and its consequences in characteristic zero.
Section~\ref{flats} states the flat criterion and proves
Theorem~\ref{Bthm}. Section~\ref{additive} treats exponents up to $p-1$
and proves Theorem~\ref{C}. Sections~\ref{two} and~\ref{rooted} prove
Theorems~\ref{D} and~\ref{E}. Section~\ref{logproof} proves the
certificate theorem. It is placed late because its methods differ from
those of the other sections, which use only its statement.
\ifcomplements
Sections~\ref{exact} and~\ref{nbc} contain complements on exact
cancellation in special families.
\fi
Section~\ref{questions} lists open problems.

\begin{table}[ht]
\caption{Criteria for a nonzero coefficient of $u^a$ below $c$. Here
$a\ge\one$ in the first four lines, $N=|a|+n$, and $\Delta(F)$ runs over
the proper connected flats.}\label{summary}
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Result & Field & Hypothesis & Conclusion\\
\midrule
Theorem~\ref{A} & $\ch K=0$ & $c\in\Lambda(u^aE_i)$ &
 $c-\alpha\in\Lambda(E_i)$ for some $\alpha\in T(u^a)$\\
Corollary~\ref{wycor} \cite{WY} & $\ch K=0$ & \eqref{W} & $u^a\ne0$ in $R_c$\\
Theorem~\ref{Bthm} & \eqref{primecondition} & as in the two lines above & the same\\
Theorem~\ref{flatbound} & any & $c\in\Lambda(u^aE)$, $\Delta(F)\le p$ &
 $c-\alpha\in\Lambda(E)$ for some $\alpha\in T(u^a)$\\
Theorem~\ref{subspace} & $a_i,c_j\le p-1$ & test on all subspaces &
 $\Ann(u^a)_k=(u_i^{\,p-a_i})_k$\\
\bottomrule
\end{tabular}
\end{table}
\section{Loads, supports and the box algebra}\label{prelim}

This section fixes the vocabulary. The results in it are standard, and
we include short proofs to keep the paper self-contained.

\subsection{Selections and loads}
Regard $u^a$ as a product of $|a|$ factors, of which $a_i$ are equal to
$u_i$. A \emph{selection} chooses, for each factor, one of the variables
occurring in it. Its \emph{load} is the vector $\beta\in\N^m$ in which
$\beta_j$ counts the factors that chose $x_j$. Expanding the product,
\[
 [x^\beta]\,u^a=\sum_{\text{selections of load }\beta}\
 \prod_{\text{factors}}(\text{coefficient of the chosen variable}).
\]
So every exponent of a nonzero term is a load, but a load need not be the
exponent of a nonzero term. For $U\subseteq[m]$ let
\[
 I_U=\{i\in[n]:\supp u_i\subseteq U\}
\]
be the set of forms that involve only variables in $U$. Recall that
$J(I)=\bigcup_{i\in I}\supp u_i$.

\begin{prop}[Loads]\label{hall}
Let $u_1,\ldots,u_n$ be nonzero linear forms over any field and
$a\in\N^n$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The loads of $u^a$ are exactly the lattice points of its Newton
polytope, and
\[
 \Lambda(u^a)=\{\beta\in\N^m:\ |\beta|=|a|,\ \ \beta(U)\ge a(I_U)
 \text{ for all }U\subseteq[m]\}.
\]
\item Every vertex of the Newton polytope is the load of exactly one
selection. In particular it belongs to $T(u^a)$.
\item For $c\in\N^m$ the following are equivalent: some load of $u^a$
is at most $c$; $c(U)\ge a(I_U)$ for all $U\subseteq[m]$;
$c(J(I))\ge a(I)$ for all $I\subseteq[n]$.
\end{enumerate}
\end{prop}
\begin{proof}
Let $\Delta_S$ be the convex hull of the unit vectors $\mathbf e_j$,
$j\in S$, and let $Q$ be the Minkowski sum of the simplices
$\Delta_{\supp u_i}$, one for each factor. Let $\Lambda'$ denote the
right side of (i).

Every load is a sum of one vertex from each summand, so it lies in
$Q$. If $\beta\in Q$, the summands coming from factors with support
inside $U$ contribute their full weight to $\beta(U)$. Hence
$Q\cap\Z^m\subseteq\Lambda'$.

Next let $c\in\N^m$ satisfy $c(U)\ge a(I_U)$ for all $U$. Replace the
coordinate $j$ by $c_j$ slots and join a factor to the slots of the
variables that occur in it. A set of factors whose supports have union
$U$ has at most $a(I_U)$ members and is joined to $c(U)$ slots. By Hall's
theorem \cite{Hall} the factors can be matched to distinct slots. This
is a selection whose load is at most $c$. If $|c|=|a|$, all slots are
used and the load is $c$. Thus $\Lambda'$ consists of loads, and the first
two conditions in (iii) are equivalent, since a load $\beta\le c$ gives
$c(U)\ge\beta(U)\ge a(I_U)$. The second and third conditions are
equivalent: use $J(I_U)\subseteq U$ in one direction and
$I\subseteq I_{J(I)}$ in the other.

Finally let $v$ be a vertex of $Q$ and let $\varphi$ be a linear
functional whose maximum on $Q$ is attained only at $v$. Then $\varphi$
attains its maximum on each summand at a single vertex, and a selection
has load $v$ only if every factor chooses that vertex. The coefficient of
$x^v$ is therefore a single product of nonzero entries of $M$. So the
vertices of $Q$ lie in $T(u^a)$. Since $T(u^a)$ is contained in the set
of loads, which is contained in $Q$, the Newton polytope is $Q$. All
three assertions follow.
\end{proof}

For positive real entries there is no cancellation. The equality
$T(u^a)=\Lambda(u^a)$ also holds for nonzero entries algebraically
independent over the prime field if $\ch K=0$ or every $a_i<p$ in
characteristic $p$. Indeed, a fixed array of choices counted by row
and column contributes a product of nonzero multinomial coefficients,
and different arrays give different monomials in the entries. The
restriction matters since $(s x+t y)^p=s^px^p+t^py^p$. In general the two sets differ, and a missing
point can lie in the interior or on a proper face of the polytope.
Figure~\ref{hex} shows the smallest interesting case.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm,y=.78cm,font=\small]
 \draw[ink,thick,fill=ink!4] (0:1.6) \foreach \a in {60,120,180,240,300}{--(\a:1.6)} --cycle;
 \foreach \ang/\lab/\where in {0/{(2,1,0)}/right,60/{(2,0,1)}/above,120/{(1,0,2)}/above,180/{(0,1,2)}/left,240/{(0,2,1)}/below,300/{(1,2,0)}/below}{
  \fill[ink] (\ang:1.6) circle(2.05pt) node[\where,black] {$\lab$};}
 \draw[sea,very thick,fill=white] (0,0) circle(2.85pt);
 \node[below=3pt] at (0,0) {$(1,1,1)$};
 \node[anchor=west,align=left,text width=7.3cm] at (3.2,0)
 {\raggedright $V_3=(x_1-x_2)(x_1-x_3)(x_2-x_3)$\\[4pt]
 Six selections give the six vertices. The two remaining selections
 both have load $(1,1,1)$ and cancel.\\[4pt]
 $\bxo(V_3)=1,\ \ \bx(V_3)=2,\ \ \rad(V_3)=1$.};
\end{tikzpicture}
\caption{The seven lattice points of the Newton polytope of $V_3$. The
filled points form the support.}\label{hex}
\end{figure}

\subsection{Three measures of cancellation}
For a nonzero product $g$ of linear forms put
\begin{align*}
 \bxo(g)&=\min_{\beta\in\Lambda(g)}\|\beta\|_\infty,
 &\bx(g)&=\min_{\alpha\in T(g)}\|\alpha\|_\infty,
 &\rad(g)&=\max_{\beta\in\Lambda(g)}\min_{\alpha\in T(g)}
          \|\beta-\alpha\|_\infty .
\end{align*}
Thus $g\ne0$ in $R_{k\one}$ exactly when $\bx(g)\le k$. The number
$\bxo(g)$ is what $\bx(g)$ would be without cancellation, and $\rad(g)$
is the largest distance from a load to the support. Clearly
$\bxo(g)\le\bx(g)\le\bxo(g)+\rad(g)$. Constant capacities in
Proposition~\ref{hall}(iii) give
\begin{equation}\label{floor}
 \bxo(u^a)=\max_{\varnothing\ne U\subseteq[m]}\ceil{\frac{a(I_U)}{|U|}}.
\end{equation}

\subsection{The box algebra and forbidden values}
The link between \eqref{Q} and points of a grid is the coefficient form
of the Combinatorial Nullstellensatz \cite[Theorem~1.2]{Alon}: if $F$ is
a polynomial of degree $|\alpha|$ with $[x^\alpha]F\ne0$, and
$X_j\subseteq K$ are sets with $|X_j|>\alpha_j$, then $F$ does not vanish
identically on $\prod_jX_j$. We use it in two ways.

\begin{cor}[Forbidden values]\label{forbidden}
Suppose $u^a\ne0$ in $R_c$. Let $X_j\subseteq K$ have $c_j+1$ elements
and let $C_i\subseteq K$ have $a_i$ elements. Then some
$x\in\prod_jX_j$ satisfies $u_i(x)\notin C_i$ for every $i$.
\end{cor}
\begin{proof}
The polynomial $F=\prod_i\prod_{\gamma\in C_i}(u_i-\gamma)$ has degree
$|a|$ and its part of degree $|a|$ is $u^a$. By hypothesis some
monomial $x^\alpha$ with $\alpha\le c$ has a nonzero coefficient in
$u^a$, hence in $F$. Since $|X_j|>\alpha_j$, the polynomial $F$ is
nonzero at some point of the grid.
\end{proof}

\begin{cor}[Top forms of equations]\label{topform}
Let $X_j\subseteq K$ have $c_j+1$ elements. If a polynomial $F$ vanishes
on $\prod_jX_j$, its homogeneous part of highest degree is zero in $R_c$.
\end{cor}
\begin{proof}
A monomial $x^\alpha$ of highest degree with $\alpha\le c$ and a nonzero
coefficient would show that $F$ does not vanish on the grid.
\end{proof}

\subsection{Permanents}
For $a\in\N^n$ and $\alpha\in\N^m$ with $|a|=|\alpha|$ let $M[a,\alpha]$
be the square matrix that repeats the $i$th row of $M$ exactly $a_i$
times and the $j$th column exactly $\alpha_j$ times. A selection of load
$\alpha$ assigns the $|a|$ rows to the columns, and the $\alpha_j$ rows
assigned to copies of column $j$ can be distributed among these copies
in $\alpha_j!$ ways. Hence
\begin{equation}\label{rep}
 \per M[a,\alpha]=\alpha!\,[x^\alpha]u^a,\qquad
 \alpha!=\prod_j\alpha_j! .
\end{equation}
For $a=\one$ and a squarefree monomial this is the statement in the
introduction. Define the \emph{permanent rank} $\prk$ of a matrix as the
largest order of a square submatrix with nonzero permanent. When all
$c_j!$ are nonzero in $K$, \eqref{rep} shows that
\begin{equation}\label{prk}
 \prk M[a,c]=\max\{|b|:\ b\le a,\ u^b\ne0\text{ in }R_c\}.
\end{equation}
Applying \eqref{rep} to $M$ and to its transpose gives the symmetric
identity
\begin{equation}\label{transpose}
 \alpha!\,[x^\alpha]u^a=a!\,[y^a]\prod_{j=1}^m
 \big((M^{\T}y)_j\big)^{\alpha_j},
\end{equation}
which is valid over any field and will be used in Section~\ref{two}.
\section{Characteristic zero: certificates and the exact sumset}\label{charzero}

We first describe the certificate that produces nonzero coefficients.
Then we prove Theorem~\ref{A} and derive its consequences. Throughout,
$a\ge\one$ unless stated otherwise.

\subsection{Labels, bases and complements}
Let
\[
              \cA=(x_1,\ldots,x_m,u_1,\ldots,u_n)
\]
be the list of the $m$ coordinates and the $n$ forms. Its members are
called \emph{labels}. A label is a nonzero linear form, and different
labels may be proportional or even equal as forms. A \emph{basis} of
$\cA$ is a set of $m$ labels that are linearly independent. For a set
$D$ of labels write $P_D=\prod_{\ell\in D}\ell$. The complement of a
basis has $n$ labels, so $P_{\cA\setminus B}$ has degree $n$. Two
examples will be used repeatedly.
\begin{itemize}
\item The coordinates form a basis, with complement product $E=u_1\cdots u_n$.
\item If $x_j$ occurs in $u_i$, replacing $x_j$ by $u_i$ in the coordinate
basis gives a basis with complement product $x_jE_i$.
\end{itemize}
We write
\[
 \cH=\Span_K\{P_{\cA\setminus B}:\ B\text{ a basis of }\cA\}
\]
for the space spanned by all these products. Its elements are homogeneous
polynomials of degree $n$.

\begin{lem}[Loads of basis complements]\label{compl}
Over any field, $\Lambda(P_{\cA\setminus B})\subseteq\Lambda(E)$ for
every basis $B$ of $\cA$. Consequently $T(H)\subseteq\Lambda(E)$ for
every $H\in\cH$.
\end{lem}
\begin{proof}
Let $U\subseteq[m]$. Exactly $|U|+|I_U|$ labels involve only variables
in $U$. They lie in a space of dimension $|U|$, so a basis contains at
most $|U|$ of them. Hence at least $|I_U|$ labels of the complement are
supported in $U$, and every load $\gamma$ of $P_{\cA\setminus B}$ has
$\gamma(U)\ge|I_U|$. Since $|\gamma|=n$,
Proposition~\ref{hall}(i) for the product $E$ gives
$\gamma\in\Lambda(E)$. The last assertion holds because the support of a
sum is contained in the union of the supports.
\end{proof}

\subsection{The certificate}
The following theorem is the engine of this section.

\begin{thm}[Certificate in characteristic zero]\label{cert0}
Let $\ch K=0$, $a\in\N^n$ and $c\in\Lambda(u^aE)$. Then there is a
polynomial $H\in\cH$ with
\[
                         [x^c]\,(u^aH)=1 .
\]
Consequently $c=\alpha+\gamma$ for some $\alpha\in T(u^a)$ and
$\gamma\in\Lambda(E)$.
\end{thm}

By Proposition~\ref{hall}, the hypothesis $c\in\Lambda(u^aE)$ means that
$|c|=|a|+n$ and
\begin{equation}\label{balance}
 c(J(I))\ \ge\ a(I)+|I|\qquad\text{for all }I\subseteq[n].
\end{equation}
The second assertion follows from the first. The coefficient
$[x^c](u^aH)$ is the sum of the products $[x^\alpha]u^a\cdot[x^\gamma]H$
over $\alpha+\gamma=c$. One of them is nonzero, and
$\gamma\in T(H)\subseteq\Lambda(E)$ by Lemma~\ref{compl}.

For $a\ge\one$ Theorem~\ref{cert0} is due to Wu and Yang. It combines
\cite[Theorem~2.4, Proposition~2.2 and Lemma~2.3]{WY}, and it is how
they prove that \eqref{balance} implies $u^a\ne0$ in $R_c$. We shall
prove a more general statement, Theorem~\ref{flatbound}, which also
covers positive characteristic. Its proof occupies
Section~\ref{logproof} and is independent of the rest of the paper. The
reader may take Theorem~\ref{cert0} for granted at this point. What we
add in characteristic zero is the use we make of the certificate: the
polynomial $H$ remembers which factors were \emph{not} used, and
Lemma~\ref{compl} converts this into a statement about loads.
Section~\ref{logproof} allows zero exponents as well. Even then the
factor $E$ supplies at least one copy of every label.

\begin{ex}\label{toycert}
Let $m=2$, $u_1=x_1+x_2$, $a_1=1$ and $c=(1,1)$. The bases of
$\cA=(x_1,x_2,u_1)$ are its three pairs, and $\cH$ is spanned by
$u_1,x_1,x_2$. Both $H=x_1$ and $H=x_2$ satisfy $[x_1x_2](u_1H)=1$.
For $u_1=x_1-x_2$ and $u_2=x_1+x_2$ with $a=(1,1)$ and $c=(2,2)$ one
may take
\[
 H=\tfrac12\,x_2u_2-\tfrac12\,x_2u_1=x_2^2 ,
\]
a combination of the complement products of the bases $\{x_1,u_1\}$ and
$\{x_1,u_2\}$. Here $u^a=x_1^2-x_2^2$ has no term $x_1x_2$. The
certificate finds the term $x_1^2$ instead, and $(2,2)=(2,0)+(0,2)$
with $(0,2)$ a load of $E=u_1u_2$.
\end{ex}

\subsection{Removing a prescribed label}\label{removal}
Wu and Yang \cite[Section~5]{WY} pass from \eqref{balance} to
\eqref{W} by doubling the list. We give another argument that keeps the
original list. It works with whole congruence classes of coefficients,
a feature we shall need in characteristic $p$.

Fix $i$, let $h$ be the label $u_i$ and set $\cA_i=\cA\setminus\{h\}$.
The coordinates are still in $\cA_i$, even if $u_i$ is a coordinate.
Put
\[
 \cH_i=\Span_K\{P_{\cA_i\setminus B}:\ B\text{ a basis of }\cA_i\}.
\]
By Lemma~\ref{compl} on the shorter list, $T(H_i)\subseteq\Lambda(E_i)$
for every $H_i\in\cH_i$. Let $\mathcal D(c)$ denote $\{c\}$ in
characteristic zero and $(c+p\Z^m)\cap\N^m$ in characteristic $p$.

\begin{lem}[Removing a label]\label{remove}
Suppose $a\ge\one$ and $a_i\ne0$ in $K$. For each $H\in\cH$ and
$c\in\N^m$ there is $H_i\in\cH_i$ such that
\begin{equation}\label{removeeq}
 [x^\delta]\,u^{a-\mathbf e_i}H=[x^\delta]\,u^aH_i
             \qquad\text{for all }\delta\in\mathcal D(c).
\end{equation}
\end{lem}
\begin{proof}
Set $P=u^aE_i$, $X=x_1\cdots x_m$, and assign weights
\[
 w_{u_\ell}=a_\ell+1-[\ell=i],\qquad w_{x_j}=-c_j .
\]
Here brackets denote an indicator, and the weights are indexed by
labels. For each basis $B$ of $\cA$ the corresponding polynomial is
\[
 Q_B=u^{a-\mathbf e_i}P_{\cA\setminus B}=\frac{XP}{P_B}.
\]
If $h\notin B$, then $Q_B=u^aP_{\cA_i\setminus B}$ already. Suppose
$h\in B$, and put $S=B\setminus\{h\}$. Choose the unique constant
directional derivative $D$ with $D h=1$ and $D s=0$ for $s\in S$.
A label $\ell$ has $D\ell\ne0$ precisely when $S\cup\{\ell\}$ is a
basis. The product rule gives
\begin{equation}\label{derexchange}
 D\!\left(\frac{P}{x^c P_S}\right)
 =\sum_{\ell:\,D\ell\ne0}w_\ell(D\ell)
              \frac{P}{x^c P_{S\cup\{\ell\}}}.
\end{equation}
Indeed $P/x^c=\prod_{\ell\in\cA}\ell^{w_\ell}$ and the derivative of
$P_S$ is zero. All displayed quotients are Laurent polynomials since
$P$ contains every form label at least once.

Take the coefficient of $x^{\delta-c-\one}$ for
$\delta\in\mathcal D(c)$. It vanishes on the left. For the partial
derivative in $x_j$ the incoming monomial has exponent $\delta_j-c_j$
in that variable, which is zero in $K$. Each quotient on the right is
$Q_{S\cup\{\ell\}}/(x^cX)$. Thus
\[
 a_i[x^\delta]Q_B
 =-\!\!\sum_{\substack{\ell\ne h\\D\ell\ne0}}
     w_\ell(D\ell)[x^\delta]Q_{S\cup\{\ell\}} .
\]
Every basis on the right avoids $h$. The coefficients in this relation
are independent of $\delta$. Dividing by $a_i$ proves \eqref{removeeq}
for a basis complement, and linearity proves it for $H$.
\end{proof}

\begin{proof}[Proof of the identity \eqref{sumset}]
Combining selections gives the inclusion from left to right.
Conversely let $c\in\Lambda(u^aE_i)$. We have
$u^aE_i=u^{a-\mathbf e_i}E$. Apply Theorem~\ref{cert0} with exponents
$a-\mathbf e_i$ and then Lemma~\ref{remove}. We obtain $H_i\in\cH_i$
with $[x^c]u^aH_i=1$. Some nonzero summand of this coefficient gives
$c=\alpha+\gamma$ with $\alpha\in T(u^a)$ and
$\gamma\in T(H_i)\subseteq\Lambda(E_i)$.
\end{proof}

For example take $u_1=x+y$, $u_2=x-y$, $a=(1,1)$, $i=1$ and
$c=(2,1)$. For $B=\{u_1,y\}$ we have $S=\{y\}$ and $D=\partial_x$.
The relation gives
\[
 [x^2y]\,x(x-y)^2
 =2[x^2y]\,(x+y)(x-y)^2-2[x^2y]\,x(x+y)(x-y).
\]
Both sides are $-2$. The two terms on the right contain the full
product $u_1u_2$.

\begin{proof}[Proof that $n-1$ is best possible]
Let $u_1\cdots u_n=x^n-y^n$ over $\C$, so that
$T=\{(n,0),(0,n)\}$ and $\Lambda(x^n-y^n)$ consists of all $(s,n-s)$
with $0\le s\le n$. Let $E'$ be a product of $l\le n-2$ linear forms in
$x,y$. Its loads are the points $(s,l-s)$ with $s_0\le s\le s_1$, for
some $0\le s_0\le s_1\le l$, and the loads of $(x^n-y^n)E'$ are the points
whose first coordinate lies between $s_0$ and $n+s_1$. The first
coordinates of the points of $T+\Lambda(E')$ fill the two intervals
$[s_0,s_1]$ and $[n+s_0,n+s_1]$. Since $s_1-s_0\le n-2$, the value
$s_1+1$ is missed.
\end{proof}

\begin{rem}\label{fullE}
Adding $\Lambda(u_i)$ to both sides of \eqref{sumset} gives the weaker
identity $T(u^a)+\Lambda(E)=\Lambda(u^aE)$, which is the second assertion
of Theorem~\ref{cert0}. If the forms split into groups that use disjoint
sets of variables, \eqref{sumset} can be applied to each group, and one
form may be omitted in each group.
\end{rem}
\subsection{The weighted permanent theorem and omissions}
The sumset identity implies the theorem of Wu and Yang by a short
argument about tight sets. The combinatorial part is valid over any
field and will be used again.

\begin{lem}[One unit can be saved at one form]\label{saveone}
Let $a\in\N^n$ and $c\in\N^m$ satisfy \eqref{W}. Then there is an index
$i$ such that some load of $u^aE_i$ is at most $c$.
\end{lem}
\begin{proof}
For $I\subseteq[n]$ put $f(I)=c(J(I))-a(I)-|I|$. Then $f(\varnothing)=0$
and \eqref{W} says that $f(I)\ge-1$ for $I\ne\varnothing$. Call $I$
\emph{tight} if $f(I)=-1$. Since $J(I\cup I')=J(I)\cup J(I')$ and
$J(I\cap I')\subseteq J(I)\cap J(I')$, the function $f$ is submodular:
\[
           f(I\cup I')+f(I\cap I')\le f(I)+f(I').
\]
If $I$ and $I'$ are tight, the right side is $-2$. This forces
$f(I\cap I')=-1$. In particular $I\cap I'$ is nonempty and tight. Hence
the intersection of all tight sets is tight, and we can choose an index
$i$ that belongs to every tight set. If there is no tight set, any $i$
will do.

Now let $I\subseteq[n]$. If $i\in I$, then $c(J(I))\ge a(I)+|I|-1$ by
\eqref{W}. If $i\notin I$, then $I$ is not tight and
$c(J(I))\ge a(I)+|I|$. In both cases $c(J(I))$ is at least the number
of factors of $u^aE_i$ that come from the forms in $I$. By
Proposition~\ref{hall}(iii) some load of $u^aE_i$ is at most $c$.
\end{proof}

\begin{cor}[Wu and Yang {\cite[Theorem~5.1]{WY}}]\label{wycor}
Let $\ch K=0$ and $a\ge\one$. If \eqref{W} holds, then $u^a\ne0$ in
$R_c$.
\end{cor}
\begin{proof}
Lemma~\ref{saveone} gives an index $i$ and a load $c'\le c$ of $u^aE_i$.
By Theorem~\ref{A}, $c'=\alpha+\gamma$ with $\alpha\in T(u^a)$. Then
$\alpha\le c'\le c$.
\end{proof}

When \eqref{W} fails, it fails by a definite amount, and this amount
bounds the number of factors that have to be given up. Write
$[t]_+=\max(t,0)$.

\begin{cor}[Omissions]\label{omit0}
Let $\ch K=0$ and $a\ge\one$, and put
\[
 d=\max_{\varnothing\ne I\subseteq[n]}\,[\,a(I)+|I|-1-c(J(I))\,]_+ .
\]
Then $u^b\ne0$ in $R_c$ for some $b\le a$ with $|a-b|\le d$.
Equivalently, the matrix $M[a,c]$ has permanent rank at least $|a|-d$.
\end{cor}
\begin{proof}
Adjoin $d$ new variables $t_1,\ldots,t_d$ of capacity one and put
$\tau=t_1+\cdots+t_d$ and $\tilde u_i=u_i+\tau$. Every nonempty set of
the new forms involves all the new variables. So \eqref{W} holds for the
forms $\tilde u_i$, and $\tilde u^a\ne0$ in $R_c[t]/(t_1^2,\ldots,t_d^2)$
by Corollary~\ref{wycor}. Expanding,
\[
 \tilde u^a=\sum_{b\le a}\ \prod_i\binom{a_i}{b_i}\ u^b\,\tau^{|a-b|},
\]
and $\tau^r=0$ for $r>d$. Hence $u^b\ne0$ in $R_c$ for some $b$ with
$|a-b|\le d$. The last assertion is \eqref{prk}.
\end{proof}

The loss can be exact. For a single form with $m$ nonzero coefficients,
unit capacities and $a>m$, the corollary gives $d=a-m$, and $u^b\ne0$
exactly when $b\le m$.

\subsection{Two-sided estimates}
For a set $U$ of variables let $l_i(U)$ be the number of forms other
than $u_i$ whose support is contained in $U$, and let $r_i(U)$ be the
number of forms other than $u_i$ whose support meets $U$. Let $\sigma_j$
be the number of forms that involve $x_j$.

\begin{cor}[Two-sided estimates]\label{twosided}
Let $\ch K=0$ and $a\ge\one$, and fix $i$. For every
$\beta\in\Lambda(u^a)$ and every $\gamma\in\Lambda(E_i)$ there are
$\alpha\in T(u^a)$ and $\gamma'\in\Lambda(E_i)$ with
\[
               \alpha-\beta=\gamma-\gamma' .
\]
For every such $\alpha$ and every $U\subseteq[m]$,
\begin{equation}\label{twosidedU}
 \gamma(U)-r_i(U)\ \le\ \alpha(U)-\beta(U)\ \le\ \gamma(U)-l_i(U).
\end{equation}
In particular $\sum_j|\alpha_j-\beta_j|\le2(n-1)$ and
$|\alpha_j-\beta_j|\le\min\{n-1,\sigma_j\}$ for every $j$. Consequently
\begin{equation}\label{holecap}
 \rad(u^a)\le\min_{i}\ \min_{\gamma\in\Lambda(E_i)}\ \max_j\
 \max\{r_i(\{j\})-\gamma_j,\ \gamma_j-l_i(\{j\})\}
 \le\min\{n-1,\ \max_j\sigma_j\}.
\end{equation}
\end{cor}
\begin{proof}
The point $\beta+\gamma$ is a load of $u^aE_i$. By Theorem~\ref{A} it
equals $\alpha+\gamma'$ with $\alpha\in T(u^a)$ and
$\gamma'\in\Lambda(E_i)$. In a selection for $E_i$ the forms supported
in $U$ choose variables in $U$, and only forms meeting $U$ can do so.
Thus $l_i(U)\le\gamma'(U)\le r_i(U)$, which gives \eqref{twosidedU}. The
remaining assertions follow from $|\gamma|=|\gamma'|=n-1$ and
$0\le\gamma_j,\gamma'_j\le\sigma_j$.
\end{proof}

The corollary concerns one exponent $\alpha$ and all coordinates at
once. Compare this with \eqref{W}, which bounds $\alpha$ from above
only. The following bound for the least uniform capacity is the
one-sided version.

\begin{cor}\label{onesided}
Let $\ch K=0$ and $a\ge\one$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\displaystyle\bx(u^a)\ \le\ \max_{\varnothing\ne U\subseteq[m]}
 \ceil{\frac{a(I_U)+|I_U|-1}{|U|}}\ \le\ 2\,\bxo(u^a)$.
\item For every load $\beta$ of $u^a$ there is a nonzero term $x^\alpha$
of $u^a$ with
$\alpha_j-\beta_j\le\max_{U\ne\varnothing}\ceil{(|I_U|-1)/|U|}$ for
all $j$.
\end{enumerate}
\end{cor}
\begin{proof}
(i) Let $k$ be the maximum in the middle and $c=k\one$. For a nonempty set
$I$ of forms put $U=J(I)$. Then $I\subseteq I_U$ and
$c(J(I))=k|U|\ge a(I_U)+|I_U|-1\ge a(I)+|I|-1$. So \eqref{W} holds and
Corollary~\ref{wycor} applies. The second inequality follows from
$|I_U|\le a(I_U)$ and \eqref{floor}.

(ii) Let $k$ be the maximum in the statement and $c=\beta+k\one$. Since
$\beta(U)\ge a(I_U)$, we get $c(U)\ge a(I_U)+|I_U|-1$ for all $U$, and
\eqref{W} follows as in (i).
\end{proof}

The factor $2$ is attained. Over $\C$ the product $x^{2s}-y^{2s}$ has
$\bxo=s$ and $\bx=2s$.

\subsection{Sparse supports}
When every variable occurs in few forms, or every form involves few
variables, the estimate \eqref{holecap} is strong.

\begin{cor}\label{sparsehole}
Let $\ch K=0$ and $a\ge\one$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose each form involves at most two variables. Let
$\Gamma_i$ be the multigraph on $[m]$ with one edge for each form other
than $u_i$ that involves two variables, and let $\Delta_i$ be its
maximum degree. Then $\rad(u^a)\le\min_i\ceil{\Delta_i/2}$.
\item In two variables, $\rad(u^a)\le\floor{n/2}$, with equality for
$x^n-y^n$ over $\C$.
\item Let $A\in\GL_d(K)$ have at most two nonzero entries in each column,
and let $B_A=\prod_{i=1}^d(Ax)_i$. For every $s\ge1$ the power $B_A^s$
has a nonzero term in which every exponent is $s-1$, $s$ or $s+1$.
\end{enumerate}
\end{cor}
\begin{proof}
(i) Orient $\Gamma_i$ so that the indegree and the outdegree differ by at
most one at every vertex. This is possible: join the vertices of odd
degree in pairs by new edges, orient along Euler tours, and remove the
new edges. Let $\gamma$ be the load of the selection in which each form
with two variables selects the head of its edge. A form with one
variable contributes equally to all loads. For any other load $\gamma'$
of $E_i$ the difference $\gamma_j-\gamma'_j$ therefore lies between
$-\ceil{\deg(j)/2}$ and $\ceil{\deg(j)/2}$. Apply
Corollary~\ref{twosided}.

(ii) The bound follows from (i), since $\Delta_i\le n-1$. For
$x^n-y^n$ the load $(\floor{n/2},\ceil{n/2})$ is at distance
$\floor{n/2}$ from the support.

(iii) The forms $(Ax)_i$ are independent, so a nonzero term of
$\det A$ gives a selection of load $\one$ for $B_A$. Hence
$c=(s+1)\one$ is a load of $B_A^{s}\cdot B_A$. By
Remark~\ref{fullE}, $c=\alpha+\gamma$ with $\alpha\in T(B_A^s)$ and
$\gamma\in\Lambda(B_A)$. Each variable occurs in at most two forms, so
$0\le\gamma_j\le2$.
\end{proof}

\subsection{The scale of the error}
The bound $n-1$ for the distance cannot be replaced by a function of
$\bxo$. The next example separates the three measures of
Section~\ref{prelim}.

\begin{prop}[Distance from the support]\label{unbounded}
For $n\ge3$ let $S=x_1+\cdots+x_{n-1}$ and $g_n=S^n-x_n^n$ over $\C$.
Then
\[
 \bxo(g_n)=1,\qquad\bx(g_n)=2,\qquad\rad(g_n)=\floor{n/2}.
\]
\end{prop}
\begin{proof}
The product $g_n$ has the $n$ factors $S-\zeta x_n$ with $\zeta^n=1$,
and each of them involves all the variables. So every
$\beta\in\N^n$ with $|\beta|=n$ is a load, and $\bxo=1$. The support
consists of all such $\beta$ with $\beta_n=0$ and of the point
$n\mathbf e_n$. The points with $\beta_n=0$ distribute $n$ units over
$n-1$ coordinates, which gives $\bx=2$. Let $\beta$ be a load with
$\beta_n=k$. Its distance to the points of the support with last
coordinate zero is $k$, because the $k$ units can be moved to the other
coordinates. Its distance to $n\mathbf e_n$ is $n-k$. The maximum of
$\min(k,n-k)$ is $\floor{n/2}$.
\end{proof}

\subsection{Unions of bases}
We record what the results of this section say about the motivating
examples.

\begin{cor}[Bases in characteristic zero]\label{basis}
Let $\ch K=0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $Q$ be the product of the members of $s$ bases of the space
of linear forms in $d$ variables. Then $\bxo(Q)=s$ and $\bx(Q)\le2s$.
Both values are attained by $x^{2s}-y^{2s}$ over $\C$, whose factors can
be grouped into $s$ bases.
\item If a matrix $D$ has a nonzero entry in every row, with these
entries in distinct columns, then $[D\ D]$ has a square submatrix of
full row size with nonzero permanent.
\item If $u_1,\ldots,u_d$ are independent forms in $d$ variables and
$a\ge1$, then $\bx((u_1\cdots u_d)^a)\le a+1$. In particular
$\bx(x_1\cdots x_d\,(u_1\cdots u_d)^2)\le4$.
\end{enumerate}
\end{cor}
\begin{proof}
(i) A basis has at most $|U|$ members supported in $U$, and exactly $d$
when $U=[d]$. So $\bxo(Q)=s$ by \eqref{floor}, and $\bx(Q)\le2s$ by
Corollary~\ref{onesided}. (ii) The hypothesis gives a selection of load
at most $\one$ for the product of the row forms. Hence $\bxo\le1$ and
$\bx\le2$, and \eqref{rep} applies. (iii) Any $k$ of the forms involve at
least $k$ variables. So \eqref{W} holds with $c=(a+1)\one$.
\end{proof}

For a square matrix, part (ii) contains the conjecture of Kahn and Tarsi
in characteristic zero, and also the stronger form in which only the
diagonal entries are assumed to be nonzero, as observed in \cite{WY}.
Part (iii) is the model for Section~\ref{two}.
\section{Positive characteristic: connected flats and large primes}\label{flats}

In characteristic $p$ the certificate of Theorem~\ref{cert0} still
exists under a condition on the flats of the list $\cA$. We state this
condition, show that it is sharp, and deduce Theorem~\ref{Bthm}. We allow
$a\in\N^n$ in the certificate. In applications to \eqref{sumset}
the original exponent vector has $a\ge\one$.

\subsection{Flats and their excess}
\begin{defn}\label{flatdef}
A set $F$ of labels of $\cA$ is a \emph{flat} if it contains every label
that lies in the linear span of $F$. A flat is \emph{proper} if its span
is not the whole space of linear forms. A nonempty set of labels is
\emph{connected} if it cannot be divided into two nonempty parts $F_1$,
$F_2$ with $\Span F_1\cap\Span F_2=0$. The \emph{excess} of a flat $F$
is the integer
\[
 \Delta(F)=\sum_{u_i\in F}(a_i+1)\ -\sum_{x_j\in F}c_j .
\]
\end{defn}

The excess compares, inside the span of $F$, the number of factors of
$u^aE$ with the capacity of the coordinates. If $c$ is a load of $u^aE$,
the excess of the whole list is zero. These are the flats and the
connected sets of the linear matroid of $\cA$. A label is a
\emph{coloop} of a set $S$ if it is not in the span of the other members
of $S$. A connected set with more than one member has no coloop, and any
two of its members lie in a common circuit.

\begin{ex}\label{flatex}
(a) If no other label is proportional to $u_i$, then $\{u_i\}$ is a
connected flat of excess $a_i+1$.

(b) Suppose $m\ge2$ and every $m$ labels of $\cA$ are independent. Then every proper
flat is an independent set, and the only proper connected flats are the
single labels. Their largest excess is $\max_i(a_i+1)$.

(c) Let $m=4$, let $u_1,\ldots,u_4$ be independent, $a=2\cdot\one$ and
$c=3\cdot\one$. A flat that consists of three forms has excess $9$. It is
the direct sum of its three members, hence not connected. A proper
connected flat with more than one member contains a coordinate and at
most three forms, so its excess is at most $9-3=6$.
\end{ex}

\subsection{The certificate}
\begin{thm}[Certificate under the flat condition]\label{flatbound}
Let $K$ be any field, let $a\in\N^n$ and $c\in\Lambda(u^aE)$. If
$\ch K=p>0$, assume that
\begin{equation}\label{flatcond}
 \Delta(F)\le p\qquad\text{for every proper connected flat $F$ of }\cA .
\end{equation}
Then there is a polynomial $H\in\cH$ with
\[
 [x^c]\,(u^aH)=1,\qquad\text{and}\qquad
 [x^{c+p\beta}]\,(u^aH)=0\ \ \text{for all }0\ne\beta\in\Z^m
 \text{ if }\ch K=p .
\]
Consequently $c=\alpha+\gamma$ with $\alpha\in T(u^a)$ and
$\gamma\in\Lambda(E)$. In particular $u^a\ne0$ in $R_c$.
\end{thm}

In characteristic zero there is no condition, and the theorem is
Theorem~\ref{cert0}. The proof is given in Section~\ref{logproof}. It
follows the method of Wu and Yang. The new points are the role of
connected flats and an ordering of the steps of the proof which keeps
all denominators prime to $p$.

Only connected flats enter. In Example~\ref{flatex}(c) the theorem
applies for $p=7$, although a flat of excess $9$ is present. The
condition \eqref{flatcond} involves the integer $\Delta(F)$ and not its
residue. It cannot be relaxed.

\begin{ex}[The flat condition is sharp]\label{sharpflat}
Let $u=x_1+\cdots+x_{p+1}$, $a=p$ and $c=\one$. Any $p+1$ of the $p+2$
labels are independent, so the proper connected flats are the single
labels, as in Example~\ref{flatex}(b). The only positive excess is
$\Delta(\{u\})=p+1$. The conclusion fails: $u^p=x_1^p+\cdots+x_{p+1}^p$
vanishes in $R_\one$. With $p$ variables and $a=p-1$ the excess is $p$,
the theorem applies, and indeed every squarefree monomial of degree
$p-1$ has the coefficient $(p-1)!\ne0$ in $u^{p-1}$.
\end{ex}

\subsection{A prescribed omission and the prime bound}
In the following statement the excess is computed with one fewer copy
of a specified label. No enlargement of the arrangement is needed.

\begin{thm}[Certificate with one omission]\label{omitcert}
Let $a\ge\one$, $c\in\Lambda(u^aE_i)$ and $\ch K=p>0$. Suppose that
$p\nmid a_i$ and that for each proper connected flat $F$ of $\cA$,
\begin{equation}\label{omitflat}
 \Delta_i(F):=\sum_{u_\ell\in F}(a_\ell+1)-[u_i\in F]
                  -\sum_{x_j\in F}c_j\ \le\ p .
\end{equation}
There exists $H_i\in\cH_i$ satisfying
\[
 [x^c]u^aH_i=1,\qquad
 [x^{c+p\beta}]u^aH_i=0\quad(0\ne\beta\in\Z^m).
\]
In particular $c\in T(u^a)+\Lambda(E_i)$.
\end{thm}
\begin{proof}
The product for Theorem~\ref{flatbound} with exponents $a-\mathbf e_i$
is $u^{a-\mathbf e_i}E=u^aE_i$, and its flat excess is $\Delta_i(F)$.
That theorem gives $H\in\cH$ with the required coefficients for
$u^{a-\mathbf e_i}H$. Lemma~\ref{remove} preserves all these coefficients
simultaneously. A coefficient with a negative index is zero by convention.
For the last assertion apply Lemma~\ref{compl} to $\cA_i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Bthm}]
For any prescribed $i$ and any $c\in\Lambda(u^aE_i)$, every flat has
$\Delta_i(F)\le |a|+n-1=N-1$. By \eqref{primecondition} we also have
$1\le a_i<p$, so Theorem~\ref{omitcert} gives the required inclusion.
The other inclusion follows by combining selections. Add
$\Lambda(u_i)$ to obtain the identity with $E$. Under \eqref{W},
Lemma~\ref{saveone} gives an index $i$ and a load $c'\le c$ of
$u^aE_i$, and \eqref{sumset} then gives $\alpha\in T(u^a)$ below $c$.

For $n\ge2$, $N-1>|a|$. To see the obstruction at $p=N-2$ take
$L=x_1+\cdots+x_{p+1}$, $u_1=u_2=L$ and $a=(p-1,1)$. Then $N=p+2$
and $c=\one$ is a load of $L^{p+1}$. But $u^a=L^p=\sum_jx_j^p$
has no term below $\one$. Here even \eqref{W} holds. For distinct
directions take $u_2=L+z$ instead, and give $z$ capacity zero. The
same load and the same obstruction remain. Finally for $n=1$,
$a_1=p$ and $u_1=x+y$ show why $p=N-1$ alone is insufficient.
\end{proof}

\begin{cor}[Permanental minors modulo $p$]\label{saxtonp}
Let $M$ be an $n\times m$ matrix over a field of characteristic
$p\ge2n-1$. If any $k$ rows of $M$ have nonzero entries in at least
$2k-1$ columns for every $1\le k\le n$, then $M$ has an $n\times n$
submatrix with nonzero permanent. More generally, under
\eqref{primecondition} and \eqref{W} with $a\ge\one$,
$\per M[a,\alpha]\ne0$ for some $\alpha\le c$ with $|\alpha|=|a|$.
\end{cor}
\begin{proof}
For $a=\one$ and $c=\one$ the stated row condition is \eqref{W},
and $p\ge2n-1$ implies \eqref{primecondition}, also for $n=1$ since
$p\ge2$. In general Theorem~\ref{Bthm} gives $\alpha\le c$ with
$[x^\alpha]u^a\ne0$. Since $|\alpha|=|a|<p$, the factorial $\alpha!$
in \eqref{rep} is nonzero.
\end{proof}

No rank hypothesis is used in Corollary~\ref{saxtonp}. The proofs of
Corollaries~\ref{omit0}, \ref{twosided}, \ref{onesided}
and~\ref{sparsehole} also carry over under \eqref{primecondition}.
The extra variables in Corollary~\ref{omit0} do not change $N$, and in
\eqref{prk} only factorials with indices at most $|a|$ are needed.
\subsection{An intrinsic criterion}
The ideal $(x_1^p,\ldots,x_m^p)$ is generated by the $p$th powers of all
linear forms, so it does not depend on the coordinates. A product of
linear forms lies outside it exactly when $\bx\le p-1$. The next
criterion refers to the forms $u_i$ alone. A flat of the list
$(u_1,\ldots,u_n)$ is defined as in Definition~\ref{flatdef}.

\begin{cor}[A criterion without coordinates]\label{intrinsic}
Let $\ch K=p$ and $a\ge\one$. Suppose that $u_1,\ldots,u_n$ span the
space of linear forms in $m$ variables and that $N=|a|+n\le m(p-1)$.
If every proper connected flat $F$ of the list $(u_1,\ldots,u_n)$
satisfies
\[
                    \sum_{u_i\in F}(a_i+1)\le p ,
\]
then $u^a\notin(x_1^p,\ldots,x_m^p)$. More precisely, after a general
linear change of coordinates over an infinite extension of $K$, the
product $u^a$ has a nonzero term with all exponents at most
$\ceil{N/m}$.
\end{cor}
\begin{proof}
For $m=1$ the product is a nonzero multiple of $x_1^{|a|}$ and
$|a|<N\le p-1$. Let $m\ge2$. Membership in the ideal is not affected by
an extension of the field or by a linear change of coordinates. So we
may assume that $K$ is infinite and choose new coordinates
$y_1,\ldots,y_m$ one after the other, each outside all proper subspaces
spanned by the forms $u_i$ and the coordinates already chosen.

Consider the list $\cA'=(y_1,\ldots,y_m,u_1,\ldots,u_n)$. We claim that
every circuit of $\cA'$ that contains a coordinate has $m+1$ members.
Let $y_k$ be the last coordinate in such a circuit $C$. Then $y_k$ lies
in the span of $C\setminus\{y_k\}$, whose members were present when
$y_k$ was chosen. By the choice of $y_k$ this span is the whole space,
so $C\setminus\{y_k\}$ has at least $m$ members.

Two consequences follow. First, each $u_i$ involves every $y_k$:
otherwise $u_i$ and $m-1$ coordinates would be dependent and would
contain a circuit with at most $m$ members. Secondly, a proper flat of
$\cA'$ contains no circuit with $m+1$ members, so every coordinate in it
is a coloop of it. Hence a proper connected flat of $\cA'$ is a single
coordinate, of excess at most zero, or a proper connected flat of
$(u_1,\ldots,u_n)$, of excess at most $p$ by hypothesis.

Choose $c\in\N^m$ with $|c|=N$ and all $c_k$ equal to $\floor{N/m}$ or
$\ceil{N/m}$. As every form involves every coordinate, $c$ is a load of
$u^aE$. Theorem~\ref{flatbound} gives a nonzero term of $u^a$ with
exponent at most $c$, and $\ceil{N/m}\le p-1$.
\end{proof}

\subsection{Few bases}
For unions of bases the flat condition is easy to check, and it gives
nonvanishing with very few bases when $p$ is large compared with the
dimension. This complements Theorem~\ref{C}, where the number of bases
is $p-1+a$ and the dimension is arbitrary.

\begin{cor}[Few bases]\label{fewbases}
Let $\ch K=p$ and $1\le a\le p-1$. Let the columns of the $n\times m$
matrix $M$ be the union of $a+1$ bases of $K^n$, so that $m=(a+1)n$. If
\[
                      p\ \ge\ (a+1)\max\{1,n-1\},
\]
then $u_1^a\cdots u_n^a\ne0$ in $K[x]/(x_1^2,\ldots,x_m^2)$. In
particular, in characteristic $p\ge2n-2$ the union of two bases of
$K^n$ contains $n$ columns that form a matrix with nonzero permanent.
\end{cor}
\begin{proof}
Take $c=\one$. The restriction of any $r$ rows of $M$ to the columns of
one basis has rank $r$, so these rows have nonzero entries in at least
$r$ columns of each basis. Hence $c(J(I))\ge(a+1)|I|$ for all $I$, with
equality for $I=[n]$, and $c\in\Lambda(u^aE)$.

We bound the excess of a proper connected flat $F$ of $\cA$. A single
label has excess at most $a+1$. Otherwise $F$ contains a circuit. The
forms $u_i$ are independent, and so are the coordinates. So the circuit
gives a relation $\sum_{i\in I'}\mu_iu_i=\sum_{j\in J'}\nu_jx_j$ with
nonzero coefficients and nonempty $I'$, $J'$. The form on the left is a
nonzero combination of the rows. Its restriction to each basis is
nonzero, so $J'$ meets each of the $a+1$ bases. Thus $F$ contains at
least $a+1$ coordinates, and its excess is at most $(a+1)n-(a+1)$.
Theorem~\ref{flatbound} applies.
\end{proof}

For $n=2$ the corollary covers every exponent $a\le p-1$. With $a=p-1$
it shows that $p$ bases of $\F_p^2$ suffice for the additive basis
property, by the argument of Section~\ref{additive}. For odd $p$ this
number is best possible, because $p-1$ bases need not suffice in
dimension two \cite[p.~204]{ALM}.

\begin{cor}[One deletion]\label{fewdel}
The conclusion of Corollary~\ref{fewbases} holds after one arbitrary
column is deleted, under the same bound $p\ge(a+1)\max\{1,n-1\}$.
\end{cor}
\begin{proof}
Write $u_1,\ldots,u_n$ for the remaining row forms. The $a$ intact
bases ensure row independence. For any nonempty set $I$ of rows,
$|J(I)|\ge(a+1)|I|-1$. By Lemma~\ref{saveone} there is an $i$ for
which $\prod_\ell u_\ell^a\, E_i$ has a load below $\one$. This load
equals $\one$ since there are $(a+1)n-1$ columns.

A singleton has modified excess at most $a+1$. Every larger connected
flat contains a circuit, and the circuit argument of
Corollary~\ref{fewbases} now gives at least $a$ coordinates, one in
each intact basis. Thus its modified excess is at most
\[
                    (a+1)n-1-a=(a+1)(n-1).
\]
As $1\le a<p$, Theorem~\ref{omitcert} applies. This also covers $n=1$.
\end{proof}
\section{Exponents up to \texorpdfstring{$p-1$}{p-1}: from permanent minors to additive bases}\label{additive}

In this section $\ch K=p$, and all exponents and capacities are at most
$p-1$. We allow zero row forms after deletions, with the convention
$u_i^0=1$ even when $u_i=0$. The condition on flats of Section~\ref{flats} is replaced by a
condition on the supports of all linear combinations of the forms. It
does not involve the size of $p$ relative to the degree. The source is
the theorem of Zhou \cite{Zhou}, which treats the exponents
$a=(p-1)\one$. A device with one private variable for each form reduces
arbitrary exponents to that case. We then determine annihilators in low
degrees, which gives equations of solution sets, and we prove
Theorem~\ref{C}.

\subsection{Private variables}
\begin{lem}[Private variables]\label{pad}
Let $0\le a_i\le p-1$ and $0\le c_j\le p-1$. Adjoin variables
$z_1,\ldots,z_n$, where $z_i$ has capacity $p-1-a_i$, and put
\[
 R'=R_c[z_1,\ldots,z_n]/(z_i^{\,p-a_i}:1\le i\le n),\qquad
 v_i=u_i+z_i,\qquad \Nm=\prod_{i=1}^nv_i^{\,p-1}.
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $f\in R_c$ we have $f\,\Nm=0$ in $R'$ if and only if
$f\,u^a=0$ in $R_c$.
\item $v_i^{\,p}=0$ in $R'$.
\item The substitution $z_i\mapsto-u_i$ induces an isomorphism
$R'/(v_1,\ldots,v_n)\cong R_c/I_a$, where
\[
               I_a=(u_1^{\,p-a_1},\ldots,u_n^{\,p-a_n})\subseteq R_c .
\]
In particular $(v_1,\ldots,v_n)R'\cap R_c=I_a$.
\end{enumerate}
\end{lem}
\begin{proof}
(i) Since $z_i^s=0$ for $s>p-1-a_i$,
\[
 v_i^{\,p-1}=\sum_{s=0}^{p-1-a_i}\binom{p-1}{s}\,z_i^{\,s}\,
 u_i^{\,p-1-s},\qquad \binom{p-1}{s}=(-1)^s .
\]
Every term is divisible by $u_i^{a_i}$, and the coefficient of the
highest power of $z_i$ is $\pm u_i^{a_i}$. Hence every coefficient of
$\Nm$, as a polynomial in $z$ over $R_c$, is a multiple of $u^a$, and one
of them is $\pm u^a$. As $R'$ is a free $R_c$-module on the monomials in
$z$, this proves (i). (ii) $v_i^p=u_i^p+z_i^p$, and $x_j^p=0$,
$z_i^p=0$ because the capacities are less than $p$. (iii) Setting
$z_i=-u_i$ turns the relation $z_i^{\,p-a_i}=0$ into
$u_i^{\,p-a_i}=0$.
\end{proof}

The lemma says that the equal exponents $p-1$ of the forms $v_i$ force
the exponents $a_i$ on the forms $u_i$: the variable $z_i$ can absorb at
most $p-1-a_i$ of the $p-1$ factors $v_i$.

\subsection{The norm theorem with capacities}
Let $C\in\{0,\ldots,p-1\}^{m'}$ be capacities on variables
$x_1,\ldots,x_{m'}$ and $A=R_C$. Let $v_1,\ldots,v_n\in A_1$ be linearly
independent with span $U$. The \emph{support} of a subspace
$W\subseteq U$ is the union of the supports of its elements, where
variables of capacity zero are disregarded. Its \emph{weight}
$C(\supp W)$ is the sum of the capacities of the variables in it.

\begin{thm}[Zhou's theorem, with capacities]\label{zhouinput}
Let $k$ be an integer with $0\le2k\le p-1$. Suppose that
\begin{equation}\label{Zcond}
 C(\supp W)\ \ge\ (2\dim W-1)(p-1)+2k\qquad
 \text{for every nonzero subspace }W\subseteq U .
\end{equation}
Then a homogeneous element $f\in A_k$ satisfies
$f\,\prod_iv_i^{\,p-1}=0$ if and only if $f\in(v_1,\ldots,v_n)$. In
particular $\prod_iv_i^{\,p-1}\ne0$ in $A$.
\end{thm}
\begin{proof}
One implication is clear because $v_i^{\,p}=0$. For $k=0$ the other
implication says that the product is nonzero.

\smallskip\noindent\emph{Unit capacities, $p$ odd.} This is the theorem
of Zhou: \cite[Theorem~2]{Zhou} for $k=0$, and the consequence recorded
at the end of \cite[Section~7]{Zhou} for general $k$. Zhou's hypothesis
is $B(U)>2(p-1)n-p+2k$, where $B(U)$ is the minimum of
$|\supp W|+2(p-1)(n-\dim W)$ over all subspaces $W\subseteq U$. For
$W=0$ this inequality holds because $2k\le p-1$, and for $W\ne0$ it is
\eqref{Zcond}.

\smallskip\noindent\emph{General capacities, $p$ odd.} Replace $x_j$ by
a sum $y_{j1}+\cdots+y_{jC_j}$ of new variables with square zero. The
$s$th power of this sum is $s!$ times the elementary symmetric
polynomial of degree $s$, and $s!\ne0$ for $s\le C_j\le p-1$. So the
substitution identifies $A$ with the subalgebra of invariants of the
group $\Gamma=\prod_j\mathfrak S_{C_j}$ in the square-zero algebra $A'$
on the variables $y_{js}$. A form with support $S$ becomes a form with
$C(S)$ variables, so \eqref{Zcond} becomes the same condition with unit
capacities. By the first case, $f\in(v_1,\ldots,v_n)A'$. Average an
expression $f=\sum_iv_if_i$ over $\Gamma$, whose order
$\prod_jC_j!$ is prime to $p$. As $f$ and the $v_i$ are invariant, this
gives an expression with invariant $f_i$, that is, with $f_i\in A$.
For $k=0$ this substitution is used in the same way in
\cite[Corollary~8]{Zhou}.

\smallskip\noindent\emph{The case $p=2$.} Here $k=0$ and all capacities
are $0$ or $1$. In characteristic two the ideal generated by the squares
of the variables is generated by the squares of all linear forms, so it
is invariant under
linear changes of variables. Extend $v_1,\ldots,v_n$ to a system of
coordinates. Their product is a squarefree monomial in these
coordinates.
\end{proof}

\subsection{The subspace test}
We return to the forms $u_1,\ldots,u_n$ with exponents $a$ and capacities
$c$. For $\mu\in K^n$ write $u_\mu=\sum_i\mu_iu_i$. For a subspace
$W\subseteq K^n$ put
\[
 I(W)=\bigcup_{\mu\in W}\supp\mu,\qquad
 J(W)=\bigcup_{\mu\in W}\supp u_\mu,\qquad
 \wt(W)=c(J(W))+\sum_{i\in I(W)}(p-1-a_i).
\]
Thus $I(W)$ is the set of forms that are used by $W$, and $J(W)$ is the
set of variables that occur in the combinations $u_\mu$, $\mu\in W$. The
number $\wt(W)$ is the weight of the support of the combinations
$v_\mu=u_\mu+\sum_i\mu_iz_i$ in the ring $R'$ of Lemma~\ref{pad}.

\begin{thm}[Subspace test]\label{subspace}
Let $\ch K=p$, $0\le a_i,c_j\le p-1$ and $0\le2k\le p-1$. Suppose that
\begin{equation}\label{Tk}
 \wt(W)\ \ge\ (2\dim W-1)(p-1)+2k\qquad
 \text{for every nonzero subspace }W\subseteq K^n .
\end{equation}
Then the annihilator of $u^a$ in degree $k$ is as small as it can be:
\begin{equation}\label{relative}
 \Ann_{R_c}(u^a)_k=(I_a)_k,\qquad
 I_a=(u_1^{\,p-a_1},\ldots,u_n^{\,p-a_n}).
\end{equation}
In particular, if \eqref{Tk} holds for $k=0$, then $u^a\ne0$ in $R_c$.
\end{thm}
\begin{proof}
Apply Theorem~\ref{zhouinput} to the forms $v_i=u_i+z_i$ in the ring
$R'$ of Lemma~\ref{pad}. By \eqref{Tk} for lines, every $v_\mu$ with
$\mu\ne0$ has nonempty support. So the $v_i$ are independent, and
\eqref{Zcond} for their span is \eqref{Tk}. Let $f\in(R_c)_k$. By
Lemma~\ref{pad}(i), $fu^a=0$ if and only if $f\,\Nm=0$. By
Theorem~\ref{zhouinput} this holds if and only if
$f\in(v_1,\ldots,v_n)R'$, and by Lemma~\ref{pad}(iii) if and only if
$f\in I_a$.
\end{proof}

The forms $u_i$ need not be independent in Theorem~\ref{subspace}. For
$a=(p-1)\one$ the theorem is Zhou's: for $c=\one$ it is his Theorem~2
with its extension to annihilators, and for $k=0$ and general capacities
it is the coefficient form of \cite[Corollary~8]{Zhou}. The reduction above treats unequal
exponents and retains capacities for $k\ge1$. It is instructive to
compare \eqref{Tk} with the condition \eqref{W} of Wu and Yang. For the
coordinate subspace $W=K^I$ and $k=0$, the inequality \eqref{Tk} reads
\[
             c(J(I))\ \ge\ a(I)+(|I|-1)(p-1).
\]
For a single form both conditions say $c(\supp u_i)\ge a_i$. Each
further form costs $p-1$ units in \eqref{Tk} and one unit in \eqref{W}.
In return \eqref{Tk} requires nothing of $p$, whereas
Theorem~\ref{Bthm} assumes \eqref{primecondition}. Example~\ref{charcut} shows
that subspaces other than coordinate subspaces cannot be omitted.

\subsection{Computing the test}
There are infinitely many subspaces if $K$ is infinite, but only
finitely many conditions. For $k$ with $0\le2k\le p-1$ define the
\emph{deficit}
\[
 d_k=\max_{0\ne W\subseteq K^n}\,[\,(2\dim W-1)(p-1)+2k-\wt(W)\,]_+ .
\]
Thus \eqref{Tk} holds exactly when $d_k=0$. For $I\subseteq[n]$ and
$J\subseteq[m]$ let $M_{I,J^c}$ be the submatrix of $M$ on the rows in
$I$ and the columns outside $J$.

\begin{prop}[Cut formula]\label{cutprop}
\begin{equation}\label{cut}
 d_k=\max_{I,J}\ [\,a(I)+(p-1)\,(|I|-1-2\rk M_{I,J^c})+2k-c(J)\,]_+ ,
\end{equation}
where the maximum is over the pairs $(I,J)$ with $\rk M_{I,J^c}<|I|$.
In particular $d_k$ does not change under extension of the field.
\end{prop}
\begin{proof}
Let $V_{I,J}$ be the space of all $\mu\in K^n$ with $\supp\mu\subseteq I$
and $\supp u_\mu\subseteq J$. Its dimension is $|I|-\rk M_{I,J^c}$. For
$W=V_{I,J}$ we have $I(W)\subseteq I$ and $J(W)\subseteq J$, so
$\wt(W)\le c(J)+(p-1)|I|-a(I)$, and the term of \eqref{cut} for $(I,J)$
is at most the term of $W$ in the definition of $d_k$. Conversely let
$W\ne0$ and put $I=I(W)$, $J=J(W)$. Then $W\subseteq V_{I,J}$ and
$\wt(W)=c(J)+(p-1)|I|-a(I)$, so the term of $W$ is at most the term of
\eqref{cut} for $(I,J)$.
\end{proof}

\begin{ex}[A combination missed by subsets of the forms]\label{charcut}
Let $p=3$, with unit capacities, $L=x_1+\cdots+x_5$, $u_1=L$,
$u_2=L+x_6$ and $a=(2,2)$. There are no private variables, and
\eqref{Tk} for $k=0$ asks for $2$ variables on each line and $6$
variables on the plane. The forms $u_1$, $u_2$ and their span pass. The
line spanned by $u_2-u_1=x_6$ sees one variable, so $d_0=1$. Indeed
$u_1^2u_2^2=L^4+2L^3x_6=0$, since $L^3=0$ and $x_6^2=0$, while
$u_1^2u_2=L^2x_6\ne0$. In characteristic zero the product $u_1^2u_2^2$
is nonzero, by Corollary~\ref{wycor}.
\end{ex}

\subsection{Omissions}
As in Corollary~\ref{omit0}, a positive deficit bounds the number of
factors that must be given up.

\begin{thm}[Omissions]\label{omitp}
Let $\ch K=p$, $0\le a_i,c_j\le p-1$ and $0\le2k\le p-1$. For every
homogeneous $f\in(R_c)_k$ with $f\notin I_a$ there is $b\le a$ with
\[
               |a-b|\le d_k\qquad\text{and}\qquad f\,u^b\ne0 .
\]
In particular $u^b\ne0$ in $R_c$ for some $b\le a$ with
$|a-b|\le d_0$, and $\prk M[a,c]\ge|a|-d_0$.
\end{thm}
\begin{proof}
Let $D=d_k$. We may extend $K$, since both the hypothesis and the
conclusion are unaffected. Adjoin $D$ new variables $t_1,\ldots,t_D$ of
capacity one and put $\tilde u_i=u_i+\sum_sP_{is}t_s$, where $P$ is an
$n\times D$ matrix chosen as follows. Each column $P_s$ defines the
linear functional $\mu\mapsto\sum_i\mu_iP_{is}$ on $K^n$. For each of the
finitely many spaces $V=V_{I,J}$ of Proposition~\ref{cutprop} we require
that the restrictions to $V$ of any $\min\{D,\dim V\}$ of these
functionals are independent. A general matrix $P$ over an infinite field
has this property.

We claim that the enlarged forms have deficit zero in degree $k$. Let
$W\ne0$, put $V=V_{I(W),J(W)}$ and $l=\dim V-\dim W$. The functionals on
$V$ that vanish on $W$ form a space of dimension $l<\dim V$, so at most
$l$ of the new functionals vanish on $W$. Hence the combinations
$\tilde u_\mu$, $\mu\in W$, involve at least $D-l$ new variables.
Moreover $\wt(W)=\wt(V)$ and, by the definition of $D$,
$\wt(V)\ge(2\dim V-1)(p-1)+2k-D$. Therefore the weight of $W$ for the
enlarged forms is at least
\[
 (2\dim V-1)(p-1)+2k-D+(D-l)\ \ge\ (2\dim W-1)(p-1)+2k ,
\]
because $2l(p-1)\ge l$.

Let $\tilde I_a$ be the ideal generated by the powers
$\tilde u_i^{\,p-a_i}$. If $f\notin I_a$, then $f\notin\tilde I_a$:
setting $t=0$ maps $\tilde I_a$ to $I_a$. By
Theorem~\ref{subspace}, $f\,\tilde u^a\ne0$. Expand $\tilde u^a$ in the
variables $t$. Each $t_s$ occurs at most once in a nonzero term, so
$\tilde u^a$ is a combination of products of $u^b$ with monomials in $t$
of degree $|a-b|\le D$. Hence $f\,u^b\ne0$ for one of these $b$. For
$f=1$ the last assertion follows from \eqref{prk}.
\end{proof}

\begin{cor}[Forbidden values with omissions]\label{exception}
Let $\ch K=p$ and let $d$ be the deficit $d_0$. Let $X_j\subseteq K$
have $c_j+1$ elements and let $C_i\subseteq K$ have $a_i$ elements.
There are integers $0\le b_i\le a_i$ with $|a-b|\le d$, depending only on $M$,
$a$ and $c$, such that for all subsets $C_i'\subseteq C_i$ of size $b_i$
some $x\in\prod_jX_j$ has $u_i(x)\notin C_i'$ for all $i$. In particular
some point of the grid violates at most $d$ of the $|a|$ prohibitions
$u_i(x)\ne\gamma$, $\gamma\in C_i$. The same holds over a field of
characteristic zero with the deficit of Corollary~\ref{omit0}.
\end{cor}
\begin{proof}
Take $b$ from Theorem~\ref{omitp}, or from Corollary~\ref{omit0}, and
apply Corollary~\ref{forbidden} to $u^b$.
\end{proof}
\subsection{Freeness in low degrees}\label{freesec}
Theorem~\ref{zhouinput} has a structural form, which we need in order to
count dimensions. Let $p$ be odd and let $A=R_C$ and
$U=\Span(v_1,\ldots,v_n)$ be as in Theorem~\ref{zhouinput}. Since
$v_i^{\,p}=0$, the rule $y_i\mapsto v_i$ makes $A$ a graded module over
\[
               S=K[y_1,\ldots,y_n]/(y_1^p,\ldots,y_n^p).
\]
As an ungraded algebra, $S$ is the group algebra of $(\Z/p)^n$. Put
\[
 \rho=\min_{W\subseteq U}\{C(\supp W)+2(p-1)(n-\dim W)\},\qquad
 k_0=\floor{\frac{\rho-(2n-1)(p-1)}{2}} ,
\]
where the minimum includes $W=0$. Thus $\rho\le2(p-1)n$ and
$k_0\le(p-1)/2$, and the hypotheses of Theorem~\ref{zhouinput} hold for
$k$ exactly when $0\le k\le k_0$. Let $\Nm=\prod_iv_i^{\,p-1}$. It is the
image of the element $\Nm_S=(y_1\cdots y_n)^{p-1}$, which spans the socle
of $S$.

The algebra $A$ has a perfect pairing: let $\tr(g)$ be the coefficient
of the top monomial $x^C$ in $g$, and pair $g,g'$ to $\tr(gg')$.

\begin{thm}[Free summand]\label{free}
Let $G$ be a graded subspace of $A$ complementary to $\Ann_A(\Nm)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The multiplication map $S\otimes_KG\to A$,
$s\otimes g\mapsto s(v)\,g$, is injective. Its image $F$ is a free
graded $S$-module on which the pairing is nondegenerate, and
\[
            A=F\oplus F^\perp,\qquad \Nm\cdot F^\perp=0,
\]
is an orthogonal decomposition into graded $S$-submodules.
\item Suppose $k_0\ge0$. Then $A_e\subseteq F$ for $e\le k_0$ and for
$e\ge|C|-k_0$. For $e\le k_0$ and $0\le b_i\le p-1$,
\begin{align}
 \Ann_A(v^b)_e&=(v_1^{\,p-b_1},\ldots,v_n^{\,p-b_n})_e ,\label{kernpow}\\
 \dim(A/UA)_e&=[t^e]\ \prod_j(1+t+\cdots+t^{C_j})\,(1-t)^n .\label{hf}
\end{align}
Moreover the $p^n$ monomials $v^b$, $0\le b_i\le p-1$, are linearly
independent.
\end{enumerate}
\end{thm}
\begin{proof}
(i) The form $\beta(g,g')=\tr(\Nm\,gg')$ on $A$ has radical
$\Ann_A(\Nm)$, so it is nondegenerate on $G$. Let
$\xi=\sum_by^b\otimes g_b$ be a nonzero element of $S\otimes G$. Choose
$b$ of least total degree with $g_b\ne0$. Multiplication by
$y^{(p-1)\one-b}$ annihilates $y^{b'}$ unless $b'\le b$, so it sends $\xi$
to $\Nm_S\otimes g_b$. Choose $g'\in G$ with $\beta(g_b,g')\ne0$. Then
the images of $\xi$ and of $y^{(p-1)\one-b}\otimes g'$ in $A$ have
product with trace $\tr(\Nm\,g_bg')\ne0$. This proves that the map is
injective and that the pairing is nondegenerate on $F$. Hence
$A=F\oplus F^\perp$. Multiplication by $v_i$ is self-adjoint, so
$F^\perp$ is an $S$-submodule. Finally
$\Nm\cdot A=\Nm\cdot G\subseteq F$, so $\Nm\cdot F^\perp$ lies in
$F\cap F^\perp=0$.

(ii) For $e\le k_0$, Theorem~\ref{zhouinput} gives
$\Ann_A(\Nm)_e=(UA)_e$. So $A_e=G_e+\sum_iv_iA_{e-1}$, and
$A_e\subseteq F$ by induction on $e$. Thus $F^\perp$ vanishes in degrees
$e\le k_0$. As the pairing is nondegenerate on $F^\perp$ and pairs
degree $e$ with degree $|C|-e$, it also vanishes in degrees
$e\ge|C|-k_0$. In the free module $S\otimes G$ the annihilator of $y^b$
is generated by the $y_i^{\,p-b_i}$. This proves \eqref{kernpow}, since
the right side annihilates $v^b$ in any case. The Hilbert series of $F$
is $((1-t^p)/(1-t))^n$ times that of $G$, and $G_e\cong(A/UA)_e$,
$F_e=A_e$ for $e\le k_0$. Comparing coefficients of $t^e$ for
$e\le k_0<p$ gives \eqref{hf}. Finally $G_0=K$, and $S\otimes G_0$
embeds in $A$.
\end{proof}

The same argument, with the full statement of Zhou's Proposition~7, gives
a bound for all common annihilators.

\begin{prop}[Common annihilators]\label{extline}
Let $p$ be odd. If $0\ne z\in A_k$ and $v_iz=0$ for all $i$, then
$2k\ge\rho$.
\end{prop}
\begin{proof}
For unit capacities this is the case of \cite[Proposition~7]{Zhou} in
which the exterior degree and the parameter degree are zero: the
element $z$ is a cocycle of weight $2k$ in Zhou's complex, there are no
coboundaries in this bidegree, and the cohomology vanishes in weights
below $B(U)=\rho$. For general capacities use the substitution in the
proof of Theorem~\ref{zhouinput}. It is injective and does not change
$\rho$.
\end{proof}

\begin{rem}\label{extrem}
In the language of homological algebra, \cite[Proposition~7]{Zhou} says
that $\Ext_S^j(K,A)$ vanishes in internal degree $\delta$ whenever
$2\delta+pj<\rho$. Indeed, applying $\Hom_S(-,A)$ to the standard
resolution of $K$ over $S$, the tensor product of the periodic
resolutions over the rings $K[y_i]/(y_i^p)$ \cite{Tate}, gives Zhou's
complex, and his weight is $2\delta+pj$. Proposition~\ref{extline} is the
case $j=0$. For unit capacities and coefficients in $\F_p$ this is also
Keevash's Theorem~1.2 \cite{K}, by the matroid union formula for
$\rho$ given below. Vanishing of this kind is related to the
detection of projective modules over $S$ on cyclic subalgebras
\cite{Dade}; Zhou's argument gives a graded and quantitative form.
Note that $\rho/2$ bounds the degrees of common
annihilators, not the degrees in which $A$ fails to be free: for one
form $x_1+\cdots+x_s$ with $s<p-1$ in the square-zero algebra, the
submodule $S\cdot1$ is not free.
\end{rem}

Now apply Theorem~\ref{free} to the forms $v_i=u_i+z_i$ of
Lemma~\ref{pad}.

\begin{cor}[Hilbert function]\label{padhf}
Let $\ch K=p$, $0\le a_i,c_j\le p-1$ and $0\le2k\le p-1$, and suppose
that $d_k=0$. Then for all $e\le k$,
\[
 \dim(R_c/I_a)_e=[t^e]\ \prod_{j=1}^m(1+t+\cdots+t^{c_j})\
 \prod_{i=1}^n(1-t^{\,p-a_i}).
\]
\end{cor}
\begin{proof}
For $p=2$ we have $k=0$ and both sides are $1$. Let $p$ be odd. The
hypothesis says that $k\le k_0$ for the ring $R'$ and the forms $v_i$.
The Hilbert series of $R'$ is the product of the polynomials
$1+\cdots+t^{c_j}$ and of the $n$ quotients $(1-t^{\,p-a_i})/(1-t)$.
Now use
\eqref{hf} and the isomorphism $R'/(v_1,\ldots,v_n)\cong R_c/I_a$ of
Lemma~\ref{pad}(iii), which preserves degrees.
\end{proof}

\subsection{Equations on a grid}
Let $K=\F_p$. Let $X_j\subseteq\F_p$ have $c_j+1$ elements and let
$T_i\subseteq\F_p$ have $p-a_i$ elements. Consider the set
\[
 \cX=\Big\{x\in\prod_jX_j:\ u_i(x)\in T_i\ \text{ for }i=1,\ldots,n\Big\}
\]
of points of the grid at which the $i$th form avoids the $a_i$ values
outside $T_i$. Let $h_\cX(k)$ be the dimension of the space of functions
on $\cX$ that are given by polynomials of degree at most $k$. The
obvious equations of $\cX$ are
\begin{equation}\label{obvious}
 \prod_{\xi\in X_j}(x_j-\xi)\quad(1\le j\le m),\qquad
 \prod_{\beta\in T_i}(u_i-\beta)\quad(1\le i\le n).
\end{equation}

\begin{thm}[Equations on a grid]\label{grid}
Let $0\le a_i,c_j\le p-1$ and $0\le2k\le p-1$, and suppose that $d_k=0$.
Then every polynomial of degree $e\le k$ that vanishes on $\cX$ is a
combination of the polynomials \eqref{obvious} with polynomial
coefficients, in which every term has degree at most $e$. Moreover
\[
 h_\cX(k)=[t^k]\ \frac1{1-t}\ \prod_{j=1}^m(1+t+\cdots+t^{c_j})\
 \prod_{i=1}^n(1-t^{\,p-a_i}).
\]
\end{thm}
\begin{proof}
Let $P$ have degree $e\le k$ and vanish on $\cX$, and let $P_e$ be its
part of degree $e$. The polynomial
\[
            P\cdot\prod_i\prod_{\gamma\notin T_i}(u_i-\gamma)
\]
vanishes on the whole grid: at a point outside $\cX$ one of the factors
$u_i-\gamma$ is zero. Its part of highest degree is $P_e\,u^a$. By
Corollary~\ref{topform}, $P_e\,u^a=0$ in $R_c$. Since $d_e\le d_k=0$,
Theorem~\ref{subspace} shows that $P_e\in I_a$. Lifting to the polynomial
ring,
\[
 P_e=\sum_jA_j\,x_j^{\,c_j+1}+\sum_iB_i\,u_i^{\,p-a_i}
\]
with homogeneous $A_j$, $B_i$. Replace each $x_j^{c_j+1}$ and each
$u_i^{p-a_i}$ on the right by the corresponding polynomial in
\eqref{obvious}, which has this power as its part of highest degree and
vanishes on $\cX$. Subtracting the result from $P$ gives a polynomial of
degree less than $e$ that vanishes on $\cX$. The first assertion follows
by induction on $e$.

The argument shows more: for $e\le k$ a form of degree $e$ is the highest
part of a polynomial of degree $e$ vanishing on $\cX$ if and only if it
lies in the ideal $(x_j^{c_j+1},u_i^{p-a_i})$. So the space of functions
of degree at most $e$ modulo those of degree at most $e-1$ has the
dimension of $(R_c/I_a)_e$. Add the values given by
Corollary~\ref{padhf} for $e=0,\ldots,k$.
\end{proof}

\begin{ex}\label{affineex}
Let $p$ be odd, $a=(p-1)\one$, $c=\one$ and $X_j=\{0,1\}$.
Then each $T_i$ is a
single value $b_i$, and $\cX$ is the set of subsets of the columns of
$M$ with sum $b$. If $d_1=0$, the theorem gives $h_\cX(1)=1+m-n$, so the
affine span of $\cX$ has dimension $m-n$. The condition $d_1=0$ also
forces $M$ to have rank $n$. In other words, \emph{the subsets of the
columns with sum $b$ affinely span the solution space of $Mx=b$}, for
every $b\in\F_p^n$.
\end{ex}
\subsection{Unions of bases: proof of Theorem \ref{C}}
For unions of bases the subspace test is a count.

\begin{prop}[Unions of bases]\label{basesinterp}
Let $\ch K=p$. Let the columns of $M$ be the union of $l$ bases of
$K^n$, from which $D$ columns have been deleted. Take unit capacities,
exponents $1\le a_i\le a_{\max}\le p-1$, and $0\le2k\le p-1$. If
\begin{equation}\label{basecount}
 (p-1+a_{\max}-l)\,r+D+2k\ \le\ p-1\qquad\text{for }1\le r\le n ,
\end{equation}
then $d_k=0$. In particular this holds when $l\ge p-1+a_{\max}$ and
$D+2k\le p-1$.
\end{prop}
\begin{proof}
Let $W\subseteq K^n$ have dimension $r\ge1$. The restriction of the
combinations $u_\mu$, $\mu\in W$, to the columns of one basis is
injective, so they involve at least $r$ of these columns. Hence
$|J(W)|\ge lr-D$. Also $|I(W)|\ge r$. Therefore
$\wt(W)\ge lr-D+(p-1-a_{\max})\,r$, and \eqref{basecount} says that this
is at least $(2r-1)(p-1)+2k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C}\textup{(i)} and \textup{(ii)}]
Here $a_i=a$ for all $i$, $l=p-1+a$ and $D\le p-1-2k$. By
Proposition~\ref{basesinterp}, $d_k=0$, and then also $d_0=0$.

(i) By Theorem~\ref{subspace}, $u_1^a\cdots u_n^a\ne0$ in the square-zero
algebra. So some squarefree monomial $\prod_{j\in J}x_j$ with $|J|=an$
has a nonzero coefficient in this product. Set the variables outside $J$
equal to zero. The coefficient does not change. Let
$T_1,\ldots,T_n\subseteq\F_p$ have $p-a$ elements. By
Corollary~\ref{forbidden}, with $X_j=\{0,1\}$ for $j\in J$ and
$C_i=\F_p\setminus T_i$, there is a point $x\in\{0,1\}^J$ with
$u_i(x)\in T_i$ for all $i$. The columns $j\in J$ with $x_j=1$ have
their sum in $T_1\times\cdots\times T_n$.

(ii) This is Theorem~\ref{grid} for $c=\one$ and $X_j=\{0,1\}$, where
$\prod_{\xi\in X_j}(x_j-\xi)=x_j^2-x_j$.
\end{proof}

\begin{rem}\label{robust}
The set $J$ in Theorem~\ref{C}(i) is chosen before the sets $T_i$. The
proof shows more. The same $J$ works if each column in $J$ is multiplied
by a nonzero scalar, since this multiplies the coefficient of
$\prod_{j\in J}x_j$ by a nonzero scalar. It also works if the
coefficients $x_j\in\{0,1\}$ are replaced by coefficients in arbitrary
two-element sets $X_j\subseteq\F_p$. For $a=p-1$ these are the
statements of Zhou \cite[Theorem~1 and Corollary~8]{Zhou}.
\end{rem}

Without deletions the condition \eqref{basecount} allows fewer bases:
$l=p-1+a-\floor{(p-1)/n}$ bases suffice for the conclusion of
Theorem~\ref{C}(i). Corollary~\ref{fewbases} gives a different trade:
$a+1$ bases suffice if $p\ge(a+1)(n-1)$.

\subsection{The deletion allowance is sharp}
We prove Theorem~\ref{C}(iii).

\begin{prop}[Sharpness]\label{margin}
Let $1\le a\le p-1$. In dimension $n=1$ take $p-1+a$ copies of the basis
$\{1\}$ of $\F_p$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item After $p$ deletions the conclusion of
Theorem~\ref{C}\textup{(i)} fails.
\item Let $1\le k\le(p-1)/2$, so that $p$ is odd. After $p-2k$
deletions both assertions of Theorem~\ref{C}\textup{(ii)} fail in degree
$k$, for a suitable set $T_1$.
\end{enumerate}
The same holds in every dimension, for $p-1+a$ copies of the coordinate
basis of $\F_p^n$ with all deletions made in the first coordinate
direction.
\end{prop}
\begin{proof}
(i) There remain $a-1$ variables and $u=x_1+\cdots+x_{a-1}$, so $u^a=0$
in the square-zero algebra.

(ii) There remain $m=a+2k-1$ variables, and $u=x_1+\cdots+x_m$. Work in
the square-zero algebra $R$ and put
\[
 F=\prod_{i=1}^k(x_{2i-1}-x_{2i}),\qquad
 G=F\cdot\prod_{j>2k}x_j .
\]
Since $(x_{2i-1}+x_{2i})(x_{2i-1}-x_{2i})=0$ in $R$, we have
$F\,u=F\cdot(x_{2k+1}+\cdots+x_m)$. This gives $u\,G=0$, and
$F\,u^a=0$ because only $a-1$ variables are left. On the other hand
\[
            F\,G=(-2)^k\,x_1x_2\cdots x_m\ne0 .
\]
So $F$ is not a multiple of $u$ in $R$: otherwise $FG$ would be a
multiple of $uG=0$. In particular $F$ is an element of degree $k$ of
$\Ann_R(u^a)$ that does not lie in $(u^{p-a})$.

Now let $T_1$ be the complement of the set of the $a$ residues
$k,k+1,\ldots,k+a-1$, and let
$\cX=\{x\in\{0,1\}^m:\ u(x)\in T_1\}$. If $F(x)\ne0$ for a point
$x\in\{0,1\}^m$, then $x_{2i-1}\ne x_{2i}$ for $i\le k$. So the number of
coordinates of $x$ equal to one lies between $k$ and $k+a-1$, and
$x\notin\cX$. Thus $F$ is a polynomial of degree $k$ that vanishes on
$\cX$. If it were a combination of the polynomials $x_j^2-x_j$ and
$\prod_{\beta\in T_1}(u-\beta)$ with all terms of degree at most $k$,
its part of degree $k$, which is $F$ itself, would lie in the ideal
$(x_j^2,u^{p-a})$. We have seen that it does not.

For the dimension formula, note first that multiplication by $u^{p-a}$
is injective on $R_{e'}$ for $e'\le k-(p-a)$. This follows from
Theorem~\ref{subspace}, applied to the single form $u$ with the exponent
$p-a$ in degree $e'$: the test \eqref{Tk} reads $m+a-1\ge p-1+2e'$,
which holds, and $(u^{a})_{e'}=0$ because $e'<a$. Hence the quotient
$R/(u^{p-a})$ has the dimensions predicted by Theorem~\ref{grid} in
degrees up to $k$. The space of top forms of the equations of $\cX$
contains $F$ in addition, so $h_\cX(k)$ is strictly smaller than the
formula.

In dimension $n$ assertion (i) is clear, since $u_1^a=0$ in the
square-zero algebra. For (ii) choose $T_1$ as above and $T_2,\ldots,T_n$
arbitrarily. Then $\cX$ is a product of $n$ sets, one for each
coordinate direction, and $F$ vanishes on $\cX$. A combination as in
Theorem~\ref{C}(ii) would show, as before, that $F$ lies in the ideal
generated by the squares of the variables and by
$u_1^{\,p-a},\ldots,u_n^{\,p-a}$. Setting the variables of the other
directions equal to zero maps $u_2,\ldots,u_n$ to zero, and we are back
in the case $n=1$. For the dimension formula, the ring of polynomial
functions on a product, graded by the degree filtration, is the tensor
product of the graded rings of the factors. The other factors have the
predicted dimensions in degrees up to $k$, and the first factor has them
in degrees less than $k$, by Proposition~\ref{basesinterp} and
Theorem~\ref{grid}. So the drop in degree $k$ of the first factor
persists.
\end{proof}

For example let $p=5$ and $a=4$, and start from eight copies of $1$.
After two deletions the subsets of the six remaining ones with a given
sum $b$ affinely span a space of dimension five, for every $b$. After
three deletions the subsets with sum zero are the empty set and the
whole set, which span a line.

\subsection{How many translates survive further deletions?}
Given $T=\prod_iT_i\subseteq\F_p^n$ and a set $J$ of labelled columns
$v_j$, write $\Sigma(J)$ for their subset sums and put
\[
 Z_T(J)=\{b\in\F_p^n:(b+T)\cap\Sigma(J)\ne\varnothing\}=\Sigma(J)-T.
\]
For a set $Z$ write $h_Z(k)$ for the dimension of the functions on $Z$
represented by polynomials of degree at most $k$.

\begin{thm}[Translates of boxes]\label{translates}
Let $1\le a\le p-1$ and $0\le\delta\le a$ be integers. From the
union of $p-1+a$ bases of $\F_p^n$ delete at most $p-1+\delta$
columns. There is a set $J$ of $an-\delta$ remaining columns such that
for every choice of $T_i\subseteq\F_p$ of size $p-a$,
\begin{align}
 |Z_T(J)|&\ge (p-\delta)p^{n-1},\label{shiftcount}\\
 h_{Z_T(J)}(k)&\ge [t^k]\,
  \frac{(1+t+\cdots+t^{p-1})^{n-1}(1+t+\cdots+t^{p-1-\delta})}
       {1-t}\qquad(k\ge0).\label{shifthf}
\end{align}
The same $J$ works with arbitrary two-element coefficient sets in
$\F_p$ in place of $\{0,1\}$. Both bounds are sharp, simultaneously in all degrees.
\end{thm}
\begin{proof}
\emph{Choosing the columns.}
By the count in Proposition~\ref{basesinterp}, a subspace of dimension
$r\ge1$ has weight at least
$2r(p-1)-(p-1+\delta)$, so $d_0\le\delta$.
Theorem~\ref{omitp} gives $b_i\le a$ with $|b|\ge an-\delta$ and
$u^b\ne0$ in the square-zero algebra. We may decrease exponents to get
$|b|=an-\delta$, since a divisor of a nonzero product is nonzero.
Take $J$ supporting a nonzero squarefree coefficient of $u^b$ and
restrict the row forms to $J$, writing them as $u_i'$.

\emph{Passing to an image.}
Set $s=p-1-a$ and $L_i=u_i'+z_i$. In the box algebra with square-zero
$x_j$ for $j\in J$ and $z_i^{s+1}=0$, put
$D=|J|+ns=n(p-1)-\delta$. The product
$\prod_iL_i^{b_i+s}$ is nonzero in degree $D$. Indeed its coefficient
at $\prod_{j\in J}x_j\prod_i z_i^s$ is the chosen coefficient times
$\prod_i\binom{b_i+s}{s}$, a unit since $b_i+s\le p-1$.

For two-element sets $X_j$ the image $Z$ of
$\prod_{j\in J}X_j\times\prod_i(-T_i)$ under $L=(L_1,\ldots,L_n)$
is the desired set of shifts. Following Keevash \cite[Section~5.3]{K},
take the lexicographically least $\alpha$ of degree $D$ with
$L^\alpha\ne0$ in this algebra. Each $\alpha_i\le p-1$ since $L_i^p=0$.
The monomials $y^\beta$, $0\le\beta\le\alpha$, are linearly independent
on $Z$. Indeed, suppose a nonzero combination $P$ vanishes there.
Take its homogeneous top part $P_e$ and the lexicographically largest
exponent $\beta$ in that part. Corollary~\ref{topform} on the input
grid gives $P_e(L)=0$ in the box algebra. Multiplication by
$L^{\alpha-\beta}$ kills every term except
$([y^\beta]P)L^\alpha$ by minimality of $\alpha$, a contradiction.

\emph{Counting by degree.}
Let $H_j=1+t+\cdots+t^j$. The preceding independence gives at least
$[t^k]\prod_i H_{\alpha_i}/(1-t)$ functions in degree at most $k$.
For $1\le i\le j<p-1$ we have
\[
               H_i H_j-H_{i-1}H_{j+1}=t^i+\cdots+t^j .
\]
Transferring one unit from the smaller to the larger of two entries
strictly between $0$ and $p-1$ therefore never increases a coefficient.
The process terminates, since the sum of squares increases. The total
degree $D$ forces the final entries to be $n-1$ copies of $p-1$ and
one copy of $p-1-\delta$. This proves \eqref{shifthf}. Taking $k=D$ gives \eqref{shiftcount}
since $h_Z(D)\le |Z|$.

\emph{Sharpness.} Take repeated coordinate bases and delete
$p-1+\delta$ columns in the first direction. There remain only
$a-\delta$ copies in that direction. Choose those copies and $a$ in
each other direction. For $X_j=\{0,1\}$ and
$-T_i=\{0,\ldots,s\}$ the shifts form the grid
$\{0,\ldots,p-1-\delta\}\times\F_p^{n-1}$. Even using all remaining
columns gives this same grid. Its monomials with each exponent below
the corresponding side length form a filtered basis by univariate
division and interpolation. Hence both bounds are attained.
\end{proof}

For $\delta=0$ this recovers the box conclusion of Theorem~\ref{C}(i).
For $a=p-1$ the boxes consist of single points, and the count is a
sharp lower bound on the number of distinct subset sums after the
additional deletions. The functions in \eqref{shifthf} live on the set
of attainable shifts, while Theorem~\ref{grid} describes functions on a
set of coefficient vectors.

\subsection{Refinements}\label{refine}
We collect three remarks on the scope of the subspace test.

\smallskip\noindent\textbf{Variables of full capacity.}
Forms that involve a variable of capacity $p-1$ need not be tested.

\begin{cor}\label{freecoords}
In the situation of Theorem~\ref{zhouinput} let $Z$ be the set of
variables of capacity $p-1$, and let $U_0\subseteq U$ consist of the
forms that involve no variable of $Z$. If \eqref{Zcond} holds on all nonzero $W\subseteq U_0$, the
conclusion of Theorem~\ref{zhouinput} holds in degree $k$. For odd $p$
the conclusions of Theorem~\ref{free}\textup{(ii)} then hold with $k$
in place of $k_0$.
\end{cor}
\begin{proof}
Choose a basis of $U$ that consists of a basis of $U_0$ and of forms
$w_1,\ldots,w_s$ whose parts in the variables of $Z$ are independent.
Complete these parts to a system of coordinates on $Z$, and replace the
corresponding coordinates by $w_1,\ldots,w_s$. Since $p$th powers of
linear forms vanish in $A$ and the variables in $Z$ have capacity $p-1$,
this is an automorphism of the graded algebra $A$. It presents $A$ as
the tensor product of $K[w_1,\ldots,w_s]/(w_i^p)$ and a box algebra
$A''$ that contains $U_0$. The first factor is free over itself, and
the norm of $U$ is
$\prod_iw_i^{\,p-1}$ times the norm of $U_0$. So the statements for $A$
and $U$ follow from Theorems~\ref{zhouinput} and~\ref{free} for $A''$
and $U_0$ by tensoring with the first factor.
\end{proof}

\smallskip\noindent\textbf{Combining the two tests.}
The flat condition of Section~\ref{flats} and the subspace test can be
used on different parts of one product.

\begin{prop}[Triangular blocks]\label{tri}
Divide the variables into blocks $X_1,\ldots,X_h$ and the forms into
blocks $I_1,\ldots,I_h$ so that a form in $I_j$ involves only variables
of $X_1\cup\cdots\cup X_j$. For $i\in I_j$ let $\bar u_i$ be the part of
$u_i$ in the variables of $X_j$. Over any field, if
$\prod_{i\in I_j}\bar u_i^{\,b_i}$ is nonzero in the box algebra on $X_j$
for every $j$, then $u^b\ne0$ in $R_c$.
\end{prop}
\begin{proof}
The algebra $R_c$ is graded by the degrees in the blocks. Only the forms
in $I_h$ involve $X_h$, so the degree of $u^b$ in $X_h$ is at most
$b(I_h)$, and the part of this degree is
$\prod_{i\in I_h}\bar u_i^{\,b_i}$ times $\prod_{i\notin I_h}u_i^{b_i}$.
Repeating this for $X_{h-1},\ldots,X_1$ shows that the component of
$u^b$ of degrees $(b(I_1),\ldots,b(I_h))$ is the product over $j$ of
the elements $\prod_{i\in I_j}\bar u_i^{\,b_i}$. These lie in different
tensor factors of $R_c$.
\end{proof}

\begin{ex}[Two tests on one product]\label{mix}
Let $p\ge5$ and let all capacities be one. The first block has four
variables $s_1,\ldots,s_4$ and the forms
\[
            u_1=s_1+s_3+s_4,\qquad u_2=s_2+s_3-s_4
\]
with exponent one. The second block has $3p-5$ new variables. Let $X$ be
the sum of $p-3$ of them and $Y$ the sum of the other $2p-2$, and let
\[
            u_3=X+Y+s_1+s_2,\qquad u_4=X-Y-s_1-s_2
\]
have exponent $p-2$. On the first block the columns form two bases, and
$u_1u_2\ne0$ by Corollary~\ref{fewbases}. On the second block the forms
$X+Y$ and $X-Y$ pass the subspace test. Each private variable has
capacity one. The line spanned by one of the two forms sees all $3p-5$
variables. Every other line sees at least $p-3$ variables and both
private units. The plane sees $3p-5$ variables and both private units. By
Proposition~\ref{tri}, $u_1u_2u_3^{\,p-2}u_4^{\,p-2}\ne0$.

Neither Theorem~\ref{subspace} nor Theorem~\ref{flatbound} applies
directly to the whole product. The subspace spanned by the
first two forms has weight $4+2(p-2)<3(p-1)$. The flat that consists of
$u_3$, $u_4$ and the variables of $X$ is a circuit, because
$u_3+u_4=2X$, and for all capacities $c'\le\one$ its excess is at
least $2(p-1)-(p-3)=p+1$.

One can also rule out Theorem~\ref{omitcert} on the whole product.
Add a third block obtained by repeating the second with fresh variables
in $X,Y$, keeping $s_1,s_2$. The two circuit flats just described are
disjoint as sets of labels. Each is still a flat because the other block
uses fresh variables. The modification in \eqref{omitflat} lowers the
excess of at most one of them, whereas the block argument still works.
\end{ex}

\smallskip\noindent\textbf{Keeping part of a product.}
Let $p$ be odd and let $M$ have rank $n$. Take $a=(p-1)\one$ and
$c=\one$. By \eqref{transpose} the number $\prk M[(p-1)\one,\one]$ is
also the largest number of columns of $M$ for which the product of the
linear forms $(M^{\T}y)_j$ lies outside $(y_1^p,\ldots,y_n^p)$. Let
\[
 \rho=\min_{W\subseteq K^n}\{|J(W)|+2(p-1)(n-\dim W)\}.
\]
By the matroid union theorem \cite{Edmonds}, $\rho$ is the largest size
of a union of $2(p-1)$ independent sets of columns.

\begin{prop}\label{combinedprop}
With this notation,
\begin{equation}\label{combined}
 \prk M[(p-1)\one,\one]\ \ge\ \max\Big\{\ceil{\rho/2},\
 n(p-1)-[\,(2n-1)(p-1)-\rho\,]_+\Big\}.
\end{equation}
\end{prop}
\begin{proof}
Let $b\le(p-1)\one$ be such that $u^b\ne0$ in the square-zero algebra and
$|b|$ is as large as possible. Then $u_i\,u^b=0$ for every $i$, by the
choice of $b$ or because $u_i^p=0$. Proposition~\ref{extline} gives
$2|b|\ge\rho$. The second bound is Theorem~\ref{omitp}: here there are
no private variables, and $d_0=[(2n-1)(p-1)-\rho]_+$.
\end{proof}

For instance, delete $D\ge p-1$ columns from the union of $2p-2$ bases.
Then $\rho\ge2(p-1)n-D$, and the second bound in \eqref{combined}, which
does not need the assumption on the rank, retains at least
$n(p-1)+(p-1)-D$ factors.
\section{Two bases}\label{two}

In this section the forms are a basis. Let $A\in\GL_d(K)$, let
$u_i=(Ax)_i$ for $i=1,\ldots,d$, and
\[
 B_A=u_1\cdots u_d,\qquad \Theta_A=x_1\cdots x_d\,B_A^{\,2}.
\]
The list $\cA=(x_1,\ldots,x_d,u_1,\ldots,u_d)$ is the union of two bases.
For $a\ge1$ every load of $B_A^{\,a}$ has an entry at least $a$, and in
characteristic zero $B_A^{\,a}$ has a nonzero term with all exponents at
most $a+1$ (Corollary~\ref{basis}). We ask when this persists in
characteristic $p$. Throughout the section $\ch K=p$ unless stated
otherwise, and
\[
            R_{p,d}=K[x_1,\ldots,x_d]/(x_1^p,\ldots,x_d^p)
\]
is the box algebra with all capacities $p-1$.

\subsection{The flat condition for two bases}
For a flat $F$ of $\cA$ let $t(F)$ be the number of forms $u_i$ in $F$
and $b(F)$ the number of coordinates in $F$. Let $\tau^+$ be the largest
value of $t(F)-b(F)$ and $\tau^-$ the largest value of $b(F)-t(F)$ over
the proper connected flats $F$; if there is no such flat, or if these
values are negative, put $\tau^\pm=0$.

\begin{lem}\label{taubound}
$\tau^+\le\max\{1,d-2\}$ and $\tau^-\le\max\{1,d-2\}$.
\end{lem}
\begin{proof}
Let $F$ be a proper connected flat. If it contains labels of one basis
only, it is independent, hence a single label, and $|t-b|=1$. Otherwise
$t$ and $b$ are at least $1$. They are at most $d-1$ because $F$ is
proper. So $|t-b|\le d-2$.
\end{proof}

\begin{prop}\label{powerp}
Let $1\le a\le p-1$. If $(a+1)\,\tau^+\le p$, then $B_A^{\,a}$ has a
nonzero term with all exponents at most $a+1$.
\end{prop}
\begin{proof}
Let $c=(a+1)\one$. Any set $I$ of the forms involves at least $|I|$
variables, because the forms are independent. So
$c(J(I))\ge(a+1)|I|$, with equality for the whole set, and $c$ is a load
of $B_A^{\,a}E$. The excess of a flat is $(a+1)(t(F)-b(F))$. Apply
Theorem~\ref{flatbound}.
\end{proof}

\subsection{Exchanging the two bases}
Since $(\sum_j\mu_jx_j)^p=\sum_j\mu_j^px_j^p$, an invertible linear
substitution preserves the ideal $(x_1^p,\ldots,x_d^p)$. This relates
two different exponent bounds.

\begin{prop}[Duality]\label{inverse}
For $A\in\GL_d(K)$ and $0\le a,c\le p-1$,
\begin{equation}\label{inv}
 \bx(B_A^{\,a})\le c\quad\Longleftrightarrow\quad
 \bx\big(B_{A^{-1}}^{\,p-1-c}\big)\le p-1-a .
\end{equation}
\end{prop}
\begin{proof}
The left side holds if and only if
$(x_1\cdots x_d)^{p-1-c}B_A^{\,a}$ is nonzero in $R_{p,d}$. In the
variables $y=Ax$ we have $B_A=y_1\cdots y_d$ and
$x_1\cdots x_d=B_{A^{-1}}(y)$, so the same element is
$(y_1\cdots y_d)^{a}\,B_{A^{-1}}(y)^{p-1-c}$. It is nonzero in
$K[y]/(y_i^p)=R_{p,d}$ if and only if the right side holds.
\end{proof}

\begin{cor}\label{taus}
Let $0\le a\le p-2$. Then $\bx(B_A^{\,a})\le a+1$ if one of the following
holds:
\[
 a\in\{0,\,p-2\},\qquad (a+1)\,\tau^+\le p,\qquad (p-1-a)\,\tau^-\le p .
\]
\end{cor}
\begin{proof}
For $a=0$ there is nothing to prove, and the second condition is
Proposition~\ref{powerp}. Take $c=a+1$ in \eqref{inv}. Then
$\bx(B_A^{\,a})\le a+1$ if and only if
$\bx(B_{A^{-1}}^{\,a'})\le a'+1$ with $a'=p-2-a$. For $a'=0$ this holds.
For $a'\ge1$ apply Proposition~\ref{powerp} to $A^{-1}$ in the variables
$y$. The list of $A^{-1}$ consists of the same $2d$ forms as $\cA$, with
the two bases exchanged. So its flats are the same, $t$ and $b$ are
exchanged, and the condition becomes $(a'+1)\,\tau^-\le p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D}]
By Lemma~\ref{taubound} and Corollary~\ref{taus},
$\bx(B_A^{\,a})\le a+1$ if $a_*=0$ or $(a_*+1)\max\{1,d-2\}\le p$,
where $a_*+1=\min\{a+1,p-1-a\}$.

(i) Let $a=1$. For $p=3$ we have $a_*=0$, and for $p\ge5$ we have
$a_*=1$ and the condition is $2(d-2)\le p$. A term of $B_A$ with
exponents $\alpha\le2\cdot\one$ gives $\per A[\one,\alpha]\ne0$ by
\eqref{rep}, since $\alpha!$ is a power of $2$.

(ii) Let $a=2$. For $p=5$ we have $a_*=1$ and the condition is
$d\le4$. For $p\ge7$ we have $a_*=2$ and the condition is
$3(d-2)\le p$, which holds for $d\le4$. Multiplying a term of
$B_A^{\,2}$ with exponents at most $3$ by $x_1\cdots x_d$ gives a term of
$\Theta_A$ with exponents at most $4$.
\end{proof}

By Corollary~\ref{forbidden}, Theorem~\ref{D}(ii) has the following
meaning. For all five-element subsets $X_1,\ldots,X_d$ of $K$ there is a
point $x\in\prod_jX_j$ such that each $x_j$ avoids one prescribed value
and each $(Ax)_i$ avoids two prescribed values. For $K=\F_5$ the sets
$X_j$ are the whole field.

\begin{rem}\label{char5}
In characteristic five, \eqref{inv} with $a=2$ and $c=3$ shows that
$\bx(\Theta_A)\le4$ if and only if $\bx(B_{A^{-1}})\le2$. So over a field
of characteristic five the bound $4$ for all $A\in\GL_d$ is equivalent to
the conjecture of Kahn and Tarsi for all matrices of order $d$. For
$p>5$ the bound $4$ is stronger than $\Theta_A\ne0$ in $R_{p,d}$.
\end{rem}

\subsection{Transposition}
There is a second symmetry, which exchanges $A$ with its transpose and
upper bounds with lower bounds. For a polynomial $f$ let
$\cobx(f)=\max_{\alpha\in T(f)}\min_j\alpha_j$, and write
$(c)_s=c(c-1)\cdots(c-s+1)$.

\begin{prop}[Transposition]\label{dual}
Let $A$ be a square matrix of order $d$ over a commutative ring and
$a,c\ge0$. Then
\begin{equation}\label{deriv}
 \Big(\prod_i\frac{\partial^a}{\partial w_i^a}\Big)B_{A^{\T}}(w)^c
 =\sum_{\substack{\alpha\le c\one\\|\alpha|=da}}
 \Big(\prod_j(c)_{\alpha_j}\Big)\,[x^\alpha]B_A^{\,a}\
 \prod_j\big((A^{\T}w)_j\big)^{c-\alpha_j}.
\end{equation}
Let $A$ be invertible over a field of characteristic zero or of
characteristic $p>c$. Then $\bx(B_A^{\,a})\le c$ if and only if
$B_{A^{\T}}^{\,c}$ has a nonzero term $w^e$ with $(e_i)_a\ne0$ in $K$ for
all $i$. In characteristic zero this means that
$\cobx(B_{A^{\T}}^{\,c})\ge a$.
\end{prop}
\begin{proof}
Put $z=A^{\T}w$, so that $B_{A^{\T}}(w)=z_1\cdots z_d$ and
$\partial/\partial w_i=(A\,\partial_z)_i$. The operator on the left is
therefore $B_A(\partial_z)^a$, and applying it to $(z_1\cdots z_d)^c$
gives \eqref{deriv}. If $A$ is invertible, the terms on the right are
distinct monomials in the coordinates $z$, and the factors
$(c)_{\alpha_j}$ are nonzero. So the right side is nonzero exactly when
$\bx(B_A^{\,a})\le c$. The left side is nonzero exactly when some term
$w^e$ of $B_{A^{\T}}^{\,c}$ survives the derivative, that is, when
$\prod_i(e_i)_a\ne0$.
\end{proof}

\begin{cor}\label{co}
Let $A$ be invertible over a field of characteristic zero and $s\ge1$.
Then $B_A^{\,s}$ has a nonzero term with all exponents at most $s+1$ and
a nonzero term with all exponents at least $s-1$.
\end{cor}
\begin{proof}
The first assertion is Corollary~\ref{basis}(iii). For the second apply
Proposition~\ref{dual} to $A^{\T}$ with $(a,c)=(s-1,s)$, and use
$\bx(B_{A^{\T}}^{\,s-1})\le s$.
\end{proof}

The two terms in Corollary~\ref{co} can be different.
Corollary~\ref{sparsehole}(iii) gives a single term with all exponents in
$\{s-1,s,s+1\}$ when every column of $A$ has at most two nonzero entries.
In characteristic $p$ the same argument gives the second assertion, for
least residues modulo $p$, whenever Corollary~\ref{taus} applies to
$A^{\T}$ with exponent $s-1$.

\subsection{Small dimensions over every field}
The next lemma is independent of the logarithmic method. It includes
characteristic two, where permanents are determinants but the question
about exponents remains.

\begin{lem}\label{hess}
For every field $K$ and every $A\in\GL_d(K)$ with $d\le4$, the product
$B_A$ has a nonzero term with all exponents at most $2$.
\end{lem}
\begin{proof}
Write $f=B_A$. For $d\le2$ the degree is at most $2$. In characteristic
three the ideal $(x_j^3)$ is invariant under linear substitutions, and
$y_1\cdots y_d\notin(y_j^3)$. So let $d\in\{3,4\}$ and $\ch K\ne3$. We
use two facts. First,
\begin{equation}\label{hessian}
 \det\operatorname{Hess}(f)=(-1)^{d-1}(d-1)\,\det(A)^2\,f^{\,d-2}.
\end{equation}
Indeed, in the coordinates $y=Ax$ the Hessian of $g=y_1\cdots y_d$ is
$g\,D^{-1}(J-I)D^{-1}$, where $D$ is the diagonal matrix of the $y_i$ and
$J$ is the matrix of ones, and $\det(J-I)=(-1)^{d-1}(d-1)$. Secondly, no
nonzero constant vector field annihilates $f$: the derivatives
$\partial g/\partial y_i$ are distinct monomials.

Let $d=3$. If the lemma fails, $f=\sum_ia_ix_i^3$. No $a_i$ is zero, by
the second fact. Then the gradient of $f$ vanishes only at the origin.
But the gradient of $y_1y_2y_3$ vanishes at every point with $y_1=y_2=0$.

Let $d=4$. If the lemma fails,
$f=\sum_ia_ix_i^4+\sum_{i\ne j}b_{ij}x_i^3x_j$. At a point of the $i$th
coordinate axis, the Hessian of $f$ is zero outside its $i$th row and
column, so its determinant vanishes. By \eqref{hessian} $f$ vanishes
on the axis, and $a_i=0$. At a point of the plane spanned by the $i$th
and $j$th axes, with complementary indices $k,l$, the Hessian has the
block form
\[
 \begin{pmatrix}P&Q\\ Q^{\T}&0\end{pmatrix},\qquad
 Q=3\begin{pmatrix}b_{ik}x_i^2&b_{il}x_i^2\\ b_{jk}x_j^2&b_{jl}x_j^2
 \end{pmatrix},
\]
and its determinant $\det(Q)^2$ is a multiple of $x_i^4x_j^4$. On this
plane $f=b_{ij}x_i^3x_j+b_{ji}x_ix_j^3$. Comparing the coefficients of
$x_i^6x_j^2$ in \eqref{hessian} gives $b_{ij}=0$. Hence $f=0$, a
contradiction.
\end{proof}

By Remark~\ref{char5}, Lemma~\ref{hess} gives a second proof of
Theorem~\ref{D}(ii) for $p=5$ and $d\le4$.

\subsection{Which coefficients certify the bound?}\label{certify}
Theorem~\ref{D}(ii) asserts that one of the coefficients of $\Theta_A$
at the exponents in
\[
 \cE_d=\{\alpha\in\{1,2,3,4\}^d:\ |\alpha|=3d\}
\]
is nonzero. One may ask for a smaller set of exponents that works for
all $A$. Call a set of exponents \emph{universal} for $(p,d)$ if for
every $A\in\GL_d(\F_p)$ the product $\Theta_A$ has a nonzero coefficient
at one of them, and let $\kappa(p,d)$ be the least size of a universal
set of exponents in $[0,p-1]^d$.

\begin{prop}[Two variables]\label{binarytest}
Let $p\ge5$. Then $\kappa(p,2)=1$ if $p\equiv5,7\pmod{12}$, and
$\kappa(p,2)=2$ if $p\equiv1,11\pmod{12}$. In the second case
$\{(3,3),(4,2)\}$ is universal.
\end{prop}
\begin{proof}
Let $A$ have rows $(\mathsf a,\mathsf b)$ and $(\mathsf c,\mathsf d)$,
and put $u=\mathsf a\mathsf c$,
$v=\mathsf a\mathsf d+\mathsf b\mathsf c$, $w=\mathsf b\mathsf d$, so
that $B_A=ux_1^2+vx_1x_2+wx_2^2$. The coefficients of $\Theta_A$ at
$(4,2)$, $(3,3)$, $(2,4)$ are
\[
 2uv,\qquad v^2+2uw=\tfrac12\big(3\per(A)^2-\det(A)^2\big),\qquad 2vw .
\]
Suppose the middle one is zero. Then $v\ne0$, since $v=0$ would give
$uw=0$ and $\det(A)^2=v^2-4uw=0$. Hence $uw\ne0$, and both neighbours
are nonzero. This shows that $\{(3,3),(4,2)\}$ is universal. For the
identity matrix only $(3,3)$ carries a nonzero coefficient, so a
universal set with one element is $\{(3,3)\}$. The middle coefficient
vanishes for some $A$ exactly when $3$ is a square in $\F_p$: if
$\lambda^2=3$, the matrix with
$\mathsf a=\mathsf b=\mathsf c=1$ and
$\mathsf d=(1+\lambda)/(1-\lambda)$ has $\det A=\lambda\per A\ne0$. By
quadratic reciprocity $3$ is a square modulo $p$ exactly when
$p\equiv\pm1\pmod{12}$.
\end{proof}

The bound $4$ in Theorem~\ref{D}(ii) is attained. In two variables this
happens when $3$ is a square, by the proof above. For $p=5$ and $d=3$ let
\[
 A=\begin{pmatrix}2&4&3\\4&2&1\\4&2&4\end{pmatrix}.
\]
Then $\det A=4$, the coefficient of $x_1^3x_2^3x_3^3$ in $\Theta_A$ is
zero, and the coefficient of $x_1x_2^4x_3^4$ is $3$. Adding an identity
block gives examples in every dimension $d\ge3$. An exhaustive
computation for $d=4$ and $p\in\{5,7\}$ is reported in
Appendix~\ref{compapp}. It confirms Theorem~\ref{D}(ii) independently and
shows how often the central coefficient alone fails.
\section{Rooted squares}\label{rooted}

Let $r\ge2$. Let $Y_1$ be a set of coordinates among $x_1,\ldots,x_d$,
called the \emph{root}, and let $Y_2,\ldots,Y_r$ be independent sets of
linear forms. As in the introduction,
\[
 \Theta_Y=A_Y\,B_Y^{\,2},\qquad A_Y=\prod_{L\in Y_1}L,\qquad
 B_Y=\prod_{i=2}^r\ \prod_{L\in Y_i}L .
\]
The forms in $Y_2,\ldots,Y_r$ are treated as different labels even if
some of them are proportional. For $r=2$ and bases $Y_1,Y_2$ this is the
product $\Theta_A$ of Section~\ref{two}.

\subsection{Motivation: points outside hyperplanes}
Let $V=\F_p^d$ with a basis $b_1,\ldots,b_d$, and let each label $e$ of
$Y_1,\ldots,Y_r$ be given by a vector $v_e\in V$: the linear form $L_e$
has the coordinates of $v_e$ as its coefficients. In
the integral group ring $\Z[V]$, with basis $X^v$, $v\in V$, put
\[
 P_i=\prod_{e\in Y_i}(1-X^{v_e}),\qquad
 Q_Y=P_1\,\prod_{i=2}^rP_iP_i^\dagger,\qquad (X^v)^\dagger=X^{-v}.
\]
The elements $x_j=1-X^{b_j}$ of
$\F_p[V]$ satisfy $x_j^p=0$ and generate this algebra. Comparing
dimensions, $\F_p[V]\cong R_{p,d}=\F_p[x]/(x_j^p)$. We choose the basis
so that it contains the vectors of the root.

\Needspace{7\baselineskip}
\begin{prop}\label{compression}
Let $\mathcal U$ be the set of linear functionals $z$ on $V$ with
$z(v_e)\ne0$ for all labels $e$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\dim_\C\C[V]\,Q_Y=|\mathcal U|$.
\item The image of $Q_Y$ in $\F_p[V]=R_{p,d}$ has no terms of degree
less than $\deg\Theta_Y$, and its part of this degree is
$\pm\Theta_Y$.
\item If $\Theta_Y\ne0$ in $R_{p,d}$, then $\mathcal U$ is not empty:
some point lies outside all the hyperplanes $L_e=0$.
\end{enumerate}
\end{prop}
\begin{proof}
(i) Let $\zeta$ be a primitive complex $p$th root of unity. The
characters of $V$ are $X^v\mapsto\zeta^{z(v)}$, for functionals $z$. Such
a character sends $P_i^\dagger$ to the complex conjugate of the image of
$P_i$, so it sends $Q_Y$ to a nonzero number exactly when
$z\in\mathcal U$. Hence the ideal generated by $Q_Y$ corresponds to the
functions supported on $\mathcal U$.

(ii) For $v=\sum_j\mu_jb_j$ we have
$1-X^{v}=1-\prod_j(1-x_j)^{\mu_j}$, whose term of lowest degree is the
linear form $\sum_j\mu_jx_j$. So $1-X^{v_e}$ begins with $L_e$ and
$1-X^{-v_e}$ begins with $-L_e$. Multiply.

(iii) If $\Theta_Y\ne0$ in $R_{p,d}$, then $Q_Y\ne0$ by (ii), and
$\mathcal U\ne\varnothing$ by (i).
\end{proof}

Part (iii) also follows from Corollary~\ref{forbidden}. The interest of
the proposition is that $\Theta_Y$ is the first term of an element
$Q_Y$ that detects $\mathcal U$ exactly. The existence of points outside
the hyperplanes of several bases is the subject of the problem of Alon,
Jaeger and Tarsi \cite{AT}. When the $Y_i$ are bases, the
degree of $\Theta_Y$ is $(2r-1)d$, and $R_{p,d}$ is zero in degrees above
$(p-1)d$. So $\Theta_Y\ne0$ is conceivable for $p\ge2r$. Theorem~\ref{E}
gives the sharp uniform bound $p\ge3r-1$ under its flat hypothesis.
The case without this hypothesis is posed below
(Question~\ref{qroot}).

\subsection{The upper bound}
Let $\cA_Y$ be the list of the coordinates $x_1,\ldots,x_d$ and of the
forms in $Y_2,\ldots,Y_r$. For a flat $F$ of $\cA_Y$ let $\nu(F)$ be the
number of forms in $F$ and $b(F)$ the number of coordinates in $F$.

\begin{proof}[Proof of Theorem~\ref{E}\textup{(i)} and \textup{(ii)}]
It suffices to show that $B_Y^{\,2}$ has a nonzero term with all
exponents at most $3(r-1)$, because $A_Y$ is a squarefree monomial. We
give each form of $Y_2,\ldots,Y_r$ the exponent $2$ and each coordinate
the capacity $3(r-1)$. A set $I$ of forms contains at most $|J(I)|$
members of each independent set $Y_i$. So $|I|\le(r-1)|J(I)|$ and
\begin{equation}\label{rootedhall}
 c(J(I))=3(r-1)\,|J(I)|\ \ge\ 3|I|=a(I)+|I| .
\end{equation}

(i) In characteristic zero \eqref{rootedhall} implies \eqref{W}, and
Corollary~\ref{wycor} applies.

(ii) Let $\ch K=p\ge3$. We may extend $K$ and assume that it is
infinite. Complete each $Y_i$, $i\ge2$, to a basis by new forms, chosen
one after the other outside all proper subspaces spanned by the labels
already present. As in the proof of Corollary~\ref{intrinsic}, a new
label is a coloop of every proper flat that contains it. So the proper
connected flats of the enlarged list are the single new labels, of
excess $3\le p$, and the proper connected flats $F$ of $\cA_Y$, of
excess $3\nu(F)-3(r-1)b(F)\le p$. In the enlarged list there are
$(r-1)d$ forms, the total capacity $3(r-1)d$ equals the number of
factors, and \eqref{rootedhall} still holds. So $c=3(r-1)\one$ is a load
of the enlarged product times its $E$. By Theorem~\ref{flatbound} the
enlarged product, which is $B_Y^{\,2}$ times the squares of the new
forms, has a nonzero term with exponents at most $3(r-1)$. Then so does
$B_Y^{\,2}$. Finally $3r-2\le p-1$ if $p\ge3r-1$.
\end{proof}

In two variables every proper connected flat is a class of proportional
labels and contains at most one form of each $Y_i$. So the condition in
Theorem~\ref{E}(ii) holds for $d=2$ as soon as $p\ge3(r-1)$. For $d=3$ a
flat of rank two that contains a coordinate has excess at most
$6(r-1)-3(r-1)$. So for $p\ge3r-1$ only the flats of rank two without a
coordinate have to be checked.

\subsection{Sharpness in two variables}
\Needspace{11\baselineskip}
\begin{prop}\label{Ct}
Let $t=r-1\ge1$ and
\[
 C_t=y^{2t}+x^ty^t-\tfrac12x^{2t},\qquad\text{so that}\qquad
 C_t^{\,2}=y^{4t}+2x^ty^{3t}-x^{3t}y^t+\tfrac14x^{4t}.
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item Over $\C$ the form $C_t$ is a product of $2t$ pairwise
nonproportional linear forms, none of them a coordinate. Grouped into
$t$ bases $Y_2,\ldots,Y_r$, with root $Y_1=(x,y)$, they give
$\Theta_Y=xy\,C_t^{\,2}$ with $\bxo(\Theta_Y)=2r-1$ and
$\bx(\Theta_Y)=3r-2$.
\item Let $p\equiv1\pmod3$ and $t=(p-1)/3$. Over a finite extension of
$\F_p$ the same construction satisfies the condition of
Theorem~\ref{E}\textup{(ii)}, and $\Theta_Y\in(x^p,y^p)$ with
$p=3r-2$.
\end{enumerate}
\end{prop}
\begin{proof}
With $w=(y/x)^t$ we have $C_t=x^{2t}(w^2+w-\tfrac12)$. The quadratic
polynomial has discriminant $3$ and two distinct nonzero roots, in $\C$
or in a quadratic extension of $\F_p$ for $p>3$. So $C_t$ is a product of
two forms $y^t-w_\pm x^t$, each of which splits into $t$ distinct linear
factors when $t$ is prime to the characteristic. The term
$x^{2t}y^{2t}$ cancels in the square. The four terms of $xy\,C_t^{\,2}$
have the exponents $(1,4t+1)$, $(t+1,3t+1)$, $(3t+1,t+1)$, $(4t+1,1)$.
This gives $\bx=3t+1$. The load $(2t+1,2t+1)$ gives $\bxo=2t+1$. In (ii)
we have $3t+1=p$, and the condition on flats holds because
$p\ge3(r-1)$.
\end{proof}

\subsection{Sharpness over the prime field: two pencils}
\begin{prop}\label{pencilprop}
Let $p=2s+1\ge7$ be prime and let $\mathsf D$ be the subgroup of order
$s$ of $\F_p^\times$. In three variables take the root $(x,y,z)$ and the
$2s$ forms
\[
 x-\mathsf ay\quad(\mathsf a\in\mathsf D),\qquad
 y-\mathsf bz\quad(\mathsf b\in\mathsf D).
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item These $2s+3$ forms are pairwise nonproportional. The $2s$ forms
can be divided into $r-1=\ceil{2s/3}$ independent sets, and
$2r-1<p$.
\item $\Theta_Y=xyz\,(x^s-y^s)^2(y^s-z^s)^2$ lies in
$(x^p,y^p,z^p)$, and $\bx(\Theta_Y)=p$.
\item The point $(\mathsf c,1,\mathsf c^{-1})$ with
$\mathsf c\in\F_p^\times\setminus\mathsf D$ lies outside all the
$2s+3$ hyperplanes.
\item If $p\equiv1\pmod3$, the sets $Y_i$ can be taken to be bases,
$p=3r-2$, and the condition of Theorem~\ref{E}\textup{(ii)} holds.
\end{enumerate}
\end{prop}
\begin{proof}
(i) Two forms of one pencil and one form of the other are independent,
and so are one form of each. Let $k=\ceil{2s/3}$. Take $s-k$ sets with two
forms of the first pencil and one of the second, $s-k$ sets with the
roles exchanged, and $3k-2s$ sets with one form of each pencil. This
uses each form exactly once, and $r=k+1\le s$.

(ii) The product of the forms of the first pencil is $x^s-y^s$, since
$\mathsf D$ is the set of roots of $T^s-1$. Expand the two squares. Every
term of $(x^s-y^s)^2(y^s-z^s)^2$ contains $x^{2s}$, or $z^{2s}$, or a
power of $y$ with exponent at least $2s$. After multiplication by $xyz$
every term has an exponent at least $2s+1=p$. The term
$4\,x^{s+1}y^{2s+1}z^{s+1}$ has largest exponent exactly $p$.

(iii) is clear. (iv) Here $3$ divides $s$, all sets have three members,
and $r=1+2s/3$. A connected flat of rank two contains three labels on a
line of the projective plane. The labels lie on the two lines that carry
the pencils, and any other line contains at most two of them. So the
connected flats of rank two are the two pencils with their two
coordinates. Their excess is $3s-6(r-1)=-s$. A single label has excess
at most $3$.
\end{proof}

Propositions~\ref{Ct} and~\ref{pencilprop} prove
Theorem~\ref{E}(i) and~(iii).

\begin{ex}[Three bases of $\F_7^3$]\label{seven}
For $p=7$ we have $\mathsf D=\{1,2,4\}$. Let
\[
 Y_1=(x,\ y,\ z),\qquad Y_2=(x-y,\ x-2y,\ y-z),\qquad
 Y_3=(x-4y,\ y-2z,\ y-4z).
\]
These are three bases, with determinants $1,1,5$. The product
$\Theta_Y=xyz\,(x^3-y^3)^2(y^3-z^3)^2$ has degree $15$, less than the top
degree $18$ of $R_{7,3}$, and $\bxo(\Theta_Y)=5$. Nevertheless
$\Theta_Y=0$ in $R_{7,3}$. The point $(2,3,1)$ lies outside the nine
planes.
\end{ex}

The example shows that the converse of
Proposition~\ref{compression}(iii) fails. The nonvanishing of $\Theta_Y$
is a sufficient condition for a point outside the hyperplanes, and it can
fail when such a point exists, even for a union of three bases without
proportional members. For $p=5$ the inequality $2r-1<p$ allows only two
sets, and Theorem~\ref{D} excludes such a failure in three variables.

\subsection{Two variables over the prime field}
In two variables over $\F_p$ no such example exists, as long as the
forms are pairwise nonproportional.

\begin{lem}\label{split}
Let $f$ be a nonzero product of linear forms in $x,y$ over $\F_p$. Suppose
that the factors lie in at most $p-1$ classes of proportional forms, that
each class occurs at most twice, and that $\deg f\le2p-3$. Then
$f\notin(x^p,y^p)$.
\end{lem}
\begin{proof}
If $\deg f<p$ there is nothing to prove. Let $n=\deg f\ge p$. One of the
$p+1$ directions over $\F_p$ is not used. As the ideal is invariant under
linear substitutions, we may assume that $y$ does not divide $f$. Suppose
$f=x^pA+y^pB$ with forms $A,B$ of degree $n-p$. Setting $y=1$ gives a
polynomial $F(T)=T^p\,\mathsf a(T)+\mathsf b(T)$ of degree $n$ with
$\deg\mathsf a,\deg\mathsf b\le n-p$. It has $h\le p-1$ distinct roots,
all in $\F_p$, and $n\le2h$. A root $\tau\in\F_p$ satisfies
$\tau^p=\tau$, so it is a root of $T\mathsf a+\mathsf b$. This polynomial
is not zero: otherwise $F=(T^p-T)\,\mathsf a$ would have $p$ distinct
roots. Hence $h\le n-p+1$, and $n\le2h$ gives $n\ge2p-2$.
\end{proof}

\begin{cor}\label{simple}
Let $d\le2$ and $K=\F_p$ with $p>2r-1$. If the members of
$Y_1,\ldots,Y_r$ are pairwise nonproportional, then $\Theta_Y\ne0$ in
$R_{p,d}$.
\end{cor}
\begin{proof}
For $d=1$ there is at most one label and $\deg\Theta_Y\le2<p$. Let
$d=2$. Then $2r\le p-1$,
there are at most $2r$ classes, each occurs at most twice in $\Theta_Y$,
and the degree is at most $4r-2\le2p-4$. Apply Lemma~\ref{split}.
\end{proof}

\begin{rem}\label{repeated}
The corollary fails if proportional forms are allowed. For
$p=2s+1\ge11$ take the root $(x,y)$ and the $2s-2$ factors of
$C=x^{s-2}(x^s-y^s)$. They can be divided into $s-1$ bases: pair each of
the $s-2$ copies of $x$ with a factor of $x^s-y^s$, and pair the last two
factors. With $r=s$ we have $2r-1<p$ and
\[
 xy\,C^2=x^{4s-3}y-2x^{3s-3}y^{s+1}+x^{2s-3}y^{2s+1},
\]
which is zero modulo $(x^p,y^p)$ because $3s-3\ge2s+1$. Here
$\bx(xy\,C^2)=2s+1=p$.

The forms $C_t$ of Proposition~\ref{Ct} also split over some prime
fields, for instance for $t=3$ over $\F_{277}$, where
$C_3=138\prod_\varrho(x-\varrho y)$ with
$\varrho\in\{30,91,156,114,205,235\}$. This gives pairwise
nonproportional forms over a prime field with $\bxo(\Theta_Y)=7$ and
$\bx(\Theta_Y)=10$.
\end{rem}

\subsection{Further remarks}
We end this section with two remarks.

\smallskip\noindent\textbf{Contraction to a flat.} Proposition~\ref{tri} has the
following variant. Let $F$ be a flat of the list of all factors of
$\Theta_Y$, with span $W$, and choose a complement $V'$ of $W$ in the
space of linear forms. Let $P_F$ be the product of the factors in $F$,
with their multiplicities, and let $\bar P$ be the product of the images
in $V'$ of the other factors. The component of $\Theta_Y$ of degree
$\deg P_F$ in the variables of $W$ is $P_F\otimes\bar P$, and all
components of lower degree in these variables vanish. So if $P_F$ and
$\bar P$ are nonzero modulo $p$th powers, then so is $\Theta_Y$. The
converse fails. For $p=5$ take the root $(x_1,x_2,x_3)$, the second
basis $(x_1+x_3,\ x_2+x_3,\ x_1+x_2+x_3)$ and the flat spanned by
$x_1,x_2$. Then $\bar P$ is a multiple of $\bar x_3^{\,7}$, which is
zero, although $\Theta_Y\ne0$ by Theorem~\ref{D}.

\smallskip\noindent\textbf{Keeping half of the factors.} Let $p$ be odd
and $p\ge2r$, and suppose that the forms of $Y_1,\ldots,Y_r$ span. The
$m$ factors of $\Theta_Y$, counted with multiplicity, are a union of
$2r-1\le2(p-1)$ independent sets. So $\rho=m$ in
Proposition~\ref{combinedprop}, and at least half of the $m$ factors
have a product outside $(x_1^p,\ldots,x_d^p)$. In Example~\ref{seven} we
have $m=15$, and the full product vanishes.
\section{Proof of the certificate theorem}\label{logproof}

This section proves Theorem~\ref{flatbound}, and with it
Theorem~\ref{cert0}. It does not use the results of the other sections.
The method is that of Wu and Yang \cite[Sections~2--4]{WY}. We give
complete proofs, arranged so that they work in every characteristic.

For comparison with \cite{WY}: Lemma~\ref{Vspace} is their
Proposition~2.2, and Lemma~\ref{CT} is their Lemma~2.3 with an addition
for characteristic $p$. Lemmas~\ref{wedgelem} and~\ref{step} refine
their Lemma~3.2 and Proposition~4.1, and Proposition~\ref{chain} is
their identity~(14). Lemmas~\ref{koszul}, \ref{injpi} and~\ref{sat} are
their statements (12) and (10) and their Lemma~3.4, with the same
proofs. Proposition~\ref{unique} is the uniqueness statement of their
Section~4.1. Three points are different. First, the denominators that
arise are attached to \emph{connected} flats, not to all flats
(Lemmas~\ref{wedgelem} and~\ref{step}). Secondly, the steps are
interleaved so that the integers in the denominators stay prime to $p$
(Section~\ref{levels}); the order used in \cite[Lemma~4.2]{WY} keeps
them positive, which suffices in characteristic zero. Thirdly, no step
uses the fact that a rational function with zero derivative is constant,
which fails in characteristic $p$.

\subsection{Overview}\label{overview}
Let $a\in\N^n$ and $c\in\Lambda(u^aE)$, and put $N=|a|+n=|c|$.
The argument only needs $a_i+1\ge1$ for each label, so it includes the
case $a_i=0$ needed before applying Lemma~\ref{remove}. We use
rational differential forms in $x_1,\ldots,x_m$. There is a distinguished
$(m-1)$-form $\omega$, defined in \eqref{omegadef} below, such that the
forms $(H/E)\,\omega$ with $H\in\cH$ make up a finite-dimensional space
$\cV$. The proof has three parts.

\smallskip\noindent\emph{Part 1: it suffices to find an exact form.}
Suppose $H\in\cH$ and a rational $(m-2)$-form $\zeta$ satisfy
\begin{equation}\label{goal}
 \Big(1-\frac{u^aH}{x^c}\Big)\,\omega=\diff\zeta .
\end{equation}
The coefficients of an exact form have no constant term, and in
characteristic $p$ they have no term $x^{p\beta}$ either
(Lemma~\ref{CT}). Reading \eqref{goal} at the monomial $x^0$ gives
$[x^c](u^aH)=1$. Reading it at $x^{p\beta}$ gives the remaining
assertion of Theorem~\ref{flatbound}.

\smallskip\noindent\emph{Part 2: exchanges with parameters.}
The function $u^{a+\one}/x^c=u^aE/x^c$ is a product of $N$ ratios $h/b$,
where $h$ is a form and $b$ is a coordinate that occurs in $h$. Starting
from $\omega$ we move these ratios to the right one at a time. One
cannot do this with the exterior derivative alone. Following Wu and Yang
we replace $\diff$ by a differential $D_\lambda=\diff+w\wedge$ that
depends on parameters $\lambda$, one for each label. For $D_\lambda$ a
single exchange is possible (Lemma~\ref{step}). It costs denominators of
the form $\lambda_G+k$, where $\lambda_G$ is the sum of the parameters of
a connected flat $G$ and $k$ is an integer. After $N$ exchanges we reach
\begin{equation}\label{goal2}
 \omega-\frac{u^aE}{x^c}\,\theta=D_\lambda\Xi ,\qquad
 \theta\in\cV\otimes K(\lambda).
\end{equation}

\smallskip\noindent\emph{Part 3: setting the parameters to zero.}
At $\lambda=0$ the operator $D_\lambda$ becomes $\diff$, and
\eqref{goal2} becomes \eqref{goal}. Two things are needed for this.
First, $\theta$ must have no pole at $\lambda=0$. The integers $k$ above
depend on the order of the exchanges. We show that $\theta$ does not
depend on this order (Proposition~\ref{unique}), and for each flat we
choose an order in which its integers $k$ are not divisible by $p$. This
is where the hypothesis $\Delta(F)\le p$ is used. Secondly, the form
$\Xi$ must be replaced by one that is polynomial in $\lambda$
(Lemma~\ref{sat}).

\begin{ex}\label{toylog}
Let $m=2$, $u_1=x_1+x_2$, $a_1=1$ and $c=(1,1)$, as in
Example~\ref{toycert}. Here $\omega=\diff x_2/x_2-\diff x_1/x_1$, and
for $H=x_1$ the identity \eqref{goal} reads
\[
 \Big(1-\frac{(x_1+x_2)\,x_1}{x_1x_2}\Big)\,\omega
 =-\frac{x_1}{x_2}\,\omega=\diff\Big(\frac{x_1}{x_2}\Big).
\]
\end{ex}

For $m=1$ the theorem is immediate: every $u_i$ is a multiple of $x_1$,
the space $\cH$ is spanned by $x_1^n$, and $u^ax_1^n$ is a nonzero
multiple of $x_1^{N}=x^c$. From now on $m\ge2$.

\subsection{Logarithmic forms}
Let $\Omega^k$ be the space of rational differential $k$-forms in
$x_1,\ldots,x_m$, a vector space over $K(x)=K(x_1,\ldots,x_m)$ with
basis the products $\diff x_{j_1}\wedge\cdots\wedge\diff x_{j_k}$,
$j_1<\cdots<j_k$. Let $\diff$ be the exterior derivative and let $\iota$
be the contraction with the Euler vector field
$\sum_jx_j\,\partial/\partial x_j$. Thus $\iota$ is $K(x)$-linear,
$\iota(\diff x_j)=x_j$, and
\[
 \iota(\alpha\wedge\beta)=\iota\alpha\wedge\beta
 +(-1)^k\alpha\wedge\iota\beta\quad(\alpha\in\Omega^k),\qquad
 \iota^2=0 .
\]
For a nonzero linear form $\ell$ put $e_\ell=\diff\ell/\ell$. Then
\[
 \diff e_\ell=0,\qquad\iota e_\ell=1,\qquad
 e_\ell-e_{\ell'}=\frac{\diff(\ell/\ell')}{\ell/\ell'} .
\]
For a nonzero linear form $b$ and an ordered list $I=(\ell_1,\ldots,\ell_k)$
of nonzero linear forms put
\[
 v_b(I)=(e_{\ell_1}-e_b)\wedge\cdots\wedge(e_{\ell_k}-e_b).
\]
Expanding the product and using $\iota e_\ell=1$ one finds
\begin{equation}\label{vb}
 v_b(I)=\iota\big(e_b\wedge e_{\ell_1}\wedge\cdots\wedge e_{\ell_k}\big).
\end{equation}
The form $e_b\wedge e_{\ell_1}\wedge\cdots\wedge e_{\ell_k}$ is
$\diff b\wedge\diff\ell_1\wedge\cdots\wedge\diff\ell_k$ divided by
$b\,\ell_1\cdots\ell_k$. It vanishes when $b,\ell_1,\ldots,\ell_k$ are
linearly dependent. Hence
\begin{equation}\label{dependent}
 v_b(I)=0\qquad\text{if $(b,I)$ is linearly dependent.}
\end{equation}
Put
\begin{equation}\label{omegadef}
 \omega=\iota\big(e_{x_1}\wedge\cdots\wedge e_{x_m}\big)
 =\sum_{j=1}^m(-1)^{j-1}\,e_{x_1}\wedge\cdots\widehat{e_{x_j}}\cdots
 \wedge e_{x_m}.
\end{equation}
If $|I|=m-1$, let $\det(b,I)$ be the determinant of the coefficients of
$b,\ell_1,\ldots,\ell_{m-1}$. Then
$\diff b\wedge\diff\ell_1\wedge\cdots\wedge\diff\ell_{m-1}
=\det(b,I)\,\diff x_1\wedge\cdots\wedge\diff x_m$, and \eqref{vb} gives
\begin{equation}\label{logdet}
 v_b(I)=\det(b,I)\,\frac{x_1\cdots x_m}{b\,\ell_1\cdots\ell_{m-1}}\,
 \omega\qquad(|I|=m-1).
\end{equation}

\begin{lem}[The space $\cV$]\label{Vspace}
Let $\cV$ be the $K$-span of the forms
$\iota(\bigwedge_{\ell\in B}e_\ell)$, where $B$ runs over the bases of
$\cA$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\cV=\{(H/E)\,\omega:\ H\in\cH\}$. In particular $\omega\in\cV$.
\item For every label $b$, the space $\cV$ is spanned by the forms
$v_b(I)$ such that $(b,I)$ is a basis of $\cA$.
\item Every $\eta\in\cV$ satisfies $\diff\eta=0$ and $\iota\eta=0$.
\end{enumerate}
\end{lem}
\begin{proof}
(i) Let $B=(b,I)$ be a basis. By \eqref{vb} and \eqref{logdet}, the
generator of $\cV$ belonging to $B$ is $\det(B)\,(x_1\cdots x_m/P_B)\,
\omega$. Since $P_B\,P_{\cA\setminus B}=x_1\cdots x_m\,E$, this is
$\det(B)\,(P_{\cA\setminus B}/E)\,\omega$. The coordinate basis gives
$\omega$.

(iii) The generators are images of $\iota$ and $\iota^2=0$. They are
closed because, by \eqref{vb}, each is a product of closed one-forms.

(ii) By \eqref{vb} the forms $v_b(I)$ with $(b,I)$ a basis are among the
generators. Conversely let $\eta=\iota(\bigwedge_{\ell\in B}e_\ell)$ for a
basis $B=(\ell_1,\ldots,\ell_m)$. Since $\iota\eta=0$ and $\iota e_b=1$,
we have $\eta=\iota(e_b\wedge\eta)$. Expanding $\eta$ as in
\eqref{omegadef} gives
$\eta=\sum_j(-1)^{j-1}v_b(B\setminus\{\ell_j\})$, and by
\eqref{dependent} only the terms with $(b,B\setminus\{\ell_j\})$ a basis
remain.
\end{proof}

\subsection{Exact forms have no constant term}
Embed $K(x)$ in the field $K((x_1))((x_2))\cdots((x_m))$ of iterated
Laurent series. Each element of this field is a formal sum of monomials
$x^\beta$, $\beta\in\Z^m$, and a Laurent polynomial is its own
expansion. Write $[x^\beta]f$ for the coefficient of $x^\beta$ in the
expansion of $f$.

\begin{lem}\label{CT}
Let $f\in K(x)$ and $\zeta\in\Omega^{m-2}$ satisfy $f\omega=\diff\zeta$.
Then $[x^0]f=0$. If $\ch K=p$, then $[x^{p\beta}]f=0$ for every
$\beta\in\Z^m$.
\end{lem}
\begin{proof}
The derivations $x_j\,\partial/\partial x_j$ extend to the field of
iterated Laurent series, where they act termwise and multiply $x^\beta$
by $\beta_j$. So for every $r\in K(x)$ the function
$x_j\,\partial r/\partial x_j$ has zero coefficient at $x^0$, and at
every $x^{p\beta}$ if $\ch K=p$. Write $\zeta=\sum_Sr_S\,e_S$, where $S$
runs over the sets of $m-2$ coordinates, $e_S$ is the product of the
corresponding forms $e_{x_j}$, and $r_S\in K(x)$. Since $\diff e_S=0$,
\[
 \diff\zeta=\sum_S\sum_{j}x_j\frac{\partial r_S}{\partial x_j}\,
 e_{x_j}\wedge e_S .
\]
So every coefficient of $\diff\zeta$ in the basis of products of the
$e_{x_j}$ is a sum of functions $\pm x_j\,\partial r/\partial x_j$. By
\eqref{omegadef} the coefficient of $e_{x_2}\wedge\cdots\wedge e_{x_m}$
in $f\omega$ is $f$.
\end{proof}

\subsection{Parameters}\label{params}
Extending $K$ if necessary, we fix a linear form $q$ that lies outside
every proper subspace spanned by labels of $\cA$. The extension is
harmless: if some $H$ in $\cH\otimes K'$ has $[x^c](u^aH)=1$ and
$[x^{c+p\beta}](u^aH)=0$ for $\beta\ne0$, then the corresponding
linear equations over $K$ have a solution in $\cH$.

Give each label $\ell$ of $\cA$ an indeterminate $\lambda_\ell$. For a
$K$-vector space $X$ of forms write $X[\lambda]=X\otimes_KK[\lambda]$ and
$X(\lambda)=X\otimes_KK(\lambda)$. The elements of $X(\lambda)$ are
quotients $\xi/C$ with $\xi\in X[\lambda]$ and $0\ne C\in K[\lambda]$.
Thus denominators in the parameters do not involve $x$. The operators
$\diff$ and $\iota$ are extended $K(\lambda)$-linearly. Put
\[
 f_\ell=e_\ell-e_q,\qquad w=\sum_{\ell\in\cA}\lambda_\ell f_\ell,\qquad
 \lambda_G=\sum_{\ell\in G}\lambda_\ell\quad(G\subseteq\cA).
\]
For $\mu\in\Z^{\cA}$ write $\mu(G)=\sum_{\ell\in G}\mu_\ell$ and define
\[
 D_{\lambda+\mu}\,\xi=\diff\xi+\Big(w+\sum_{\ell}\mu_\ell f_\ell\Big)
 \wedge\xi .
\]
Since $w$ and the $f_\ell$ are closed, $D_{\lambda+\mu}^2=0$. The
operator $D_{\lambda+\mu}$ is obtained from $D_\lambda$ by the
substitution $\lambda\mapsto\lambda+\mu$, which is an automorphism of
$K[\lambda]$ and of $K(\lambda)$. For labels $h,b$ we have
$\diff(h/b)=(h/b)(f_h-f_b)$, and the product rule gives
\begin{equation}\label{translate}
 D_{\lambda+\mu}\Big(\frac hb\,\xi\Big)
 =\frac hb\,D_{\lambda+\mu+\mathbf e_h-\mathbf e_b}\,\xi .
\end{equation}
Here $\mathbf e_h$ is the unit vector of the label $h$. Note that
$v_q(I)=\bigwedge_{\ell\in I}f_\ell$ and that $\iota f_\ell=0$.
\subsection{One exchange}\label{exchangesec}
The basic step replaces a form $\eta\in\cV(\lambda)$ by $(h/b)\,\eta'$
with $\eta'\in\cV(\lambda)$, up to a form in the image of the
differential. It rests on an identity for the wedge product with $w$.
For a set $G$ of labels write $w_G=\sum_{\ell\in G}\lambda_\ell f_\ell$.
A \emph{basis of a flat} $G$ is a list of independent labels of $G$
with the same span as $G$.

\begin{lem}[Dividing by $w$ on a flat]\label{wedgelem}
Let $G$ be a flat that contains the label $h$, and let $L$ be a basis of
$G$ with $r$ members. Then
\begin{equation}\label{wedge}
 v_q(L)=w_G\wedge\sum_Jc_J\,v_q(J),
\end{equation}
where $J$ runs over the lists of $r-1$ labels such that $(h,J)$ is a
basis of $G$, and each coefficient $c_J\in K(\lambda)$ is a polynomial
divided by a product of sums $\lambda_{G'}$, where $G'$ is a connected
flat with $h\in G'\subseteq G$.
\end{lem}
\begin{proof}
We use induction on $r$. Let $L=(\ell_1,\ldots,\ell_r)$ and let $L^j$ be
the list $L$ without $\ell_j$.

\smallskip\noindent\emph{A general identity.} Let $s\in G$. Then $(s,L)$
is dependent, so $v_s(L)=0$ by \eqref{dependent}. Since
$e_\ell-e_s=f_\ell-f_s$, this says
$\bigwedge_j(f_{\ell_j}-f_s)=0$. Expanding the product,
\[
 v_q(L)=f_s\wedge\sum_{j=1}^r(-1)^{j-1}v_q(L^j).
\]
Multiply by $\lambda_s$ and sum over $s\in G$:
\begin{equation}\label{lambdaG}
 \lambda_G\,v_q(L)=w_G\wedge\sum_{j=1}^r(-1)^{j-1}v_q(L^j).
\end{equation}

\smallskip\noindent\emph{$G$ connected.} We rewrite each product
$w_G\wedge v_q(L^j)$ in \eqref{lambdaG}. If $h$ is not in the span of
$L^j$, then $(h,L^j)$ is a basis of $G$ and the term is already of the
required form. This includes the case $r=1$. Otherwise let $S$ be the
flat spanned by $L^j$. It contains $h$ and has rank $r-1$. By induction
$v_q(L^j)=w_S\wedge\sum_{J'}c_{J'}v_q(J')$ with $(h,J')$ a basis of $S$.
As $w_G\wedge w_G=0$,
\[
 w_G\wedge v_q(L^j)=w_G\wedge(w_S-w_G)\wedge\sum_{J'}c_{J'}\,v_q(J')
 =-\,w_G\wedge\sum_{s\in G\setminus S}\ \sum_{J'}\lambda_s\,c_{J'}\,
 v_q(s,J').
\]
For $s\in G\setminus S$ the list $(h,s,J')$ is a basis of $G$. Dividing
\eqref{lambdaG} by $\lambda_G$ gives \eqref{wedge}. The new denominator
is $\lambda_G$, and $G$ is a connected flat containing $h$.

\smallskip\noindent\emph{$G$ not connected.} Divide $G$ into nonempty
parts $G_1\ni h$ and $G_2$ whose spans meet in zero. Each part is a
flat: a label in the span of $G_1$ belongs to $G$, and it cannot belong
to $G_2$. The members of $L$ in $G_1$ and in $G_2$ form bases $L_1$ and
$L_2$ of these flats, and $v_q(L)=\pm v_q(L_1)\wedge v_q(L_2)$. By
induction $v_q(L_1)=w_{G_1}\wedge\sum_Jc_Jv_q(J)$ with $(h,J)$ a basis of
$G_1$. Every $s\in G_2$ is in the span of $L_2$, so
$f_s\wedge v_q(L_2)=v_q(s,L_2)=0$ by \eqref{dependent}, and therefore
$w_{G_2}\wedge v_q(L_2)=0$. Hence
\[
 v_q(L)=\pm\,w_G\wedge\sum_Jc_J\,v_q(J)\wedge v_q(L_2)
 =\pm\,w_G\wedge\sum_Jc_J\,v_q(J,L_2),
\]
and $(h,J,L_2)$ is a basis of $G$. The denominators come from connected
flats inside $G_1$ that contain $h$.
\end{proof}

\begin{lem}[One exchange]\label{step}
Let $h$ and $b$ be labels, $\mu\in\Z^{\cA}$ and $\eta\in\cV(\lambda)$.
There are $\eta'\in\cV(\lambda)$ and $\xi\in\Omega^{m-2}(\lambda)$ with
\begin{equation}\label{stepeq}
 \eta-\frac hb\,\eta'=D_{\lambda+\mu}\,\xi .
\end{equation}
If $C\eta\in\cV[\lambda]$ for some $C\in K[\lambda]$, then $\eta'$ can
be chosen with $C\,C'\,\eta'\in\cV[\lambda]$, where $C'$ is a product of
factors $\lambda_G+\mu(G)$ and $G$ runs over proper connected flats that
contain $h$ and do not contain $b$.
\end{lem}
\begin{proof}
It suffices to treat $\mu=0$. The general case follows by applying the
substitution $\lambda\mapsto\lambda+\mu$ to the identity for the form
obtained from $\eta$ by the inverse substitution. It turns $D_\lambda$
into $D_{\lambda+\mu}$ and $\lambda_G$ into $\lambda_G+\mu(G)$.

By Lemma~\ref{Vspace}(ii) and linearity over $K[\lambda]$ we may also
assume that $\eta=v_b(I)$, where $(b,I)$ is a basis of $\cA$.

\smallskip\noindent\emph{Case 1: $h$ is not in the span of $I$.} Then
$(h,I)$ is a basis, and \eqref{logdet} for $b$ and for $h$ gives
\[
 v_b(I)=\frac hb\cdot\frac{\det(b,I)}{\det(h,I)}\,v_h(I).
\]
Take $\eta'$ to be the constant multiple of $v_h(I)$ on the right and
$\xi=0$. No denominator is needed.

\smallskip\noindent\emph{Case 2: $h$ is in the span of $I$.} Let $G$ be
the flat spanned by $I$. It is proper, it contains $h$, and it does not
contain $b$. By Lemma~\ref{wedgelem},
$v_q(I)=w_G\wedge\rho_0$ with $\rho_0=\sum_Jc_Jv_q(J)$, where $(h,J)$ is
a basis of $G$. Substituting $w_G=w-\sum_{s\notin G}\lambda_sf_s$,
\[
 v_q(I)=w\wedge\rho_0-\sum_{s\notin G}\sum_J\lambda_s\,c_J\,v_q(s,J).
\]
For $s\notin G$ the list $(h,s,J)$ is a basis of $\cA$. By
\eqref{logdet}, $v_q(s,J)$ is a constant multiple of $(h/q)\,v_h(s,J)$,
and $v_b(I)$ is a constant multiple of $(q/b)\,v_q(I)$; the constants
are ratios of nonzero determinants. Multiplying by $q/b$ we obtain
\begin{equation}\label{prestep}
 v_b(I)-\frac hb\,\eta'_0=\frac qb\;w\wedge\rho ,
\end{equation}
where $\rho$ is a constant multiple of $\rho_0$ and $\eta'_0$ is a
combination of the forms $v_h(s,J)\in\cV$ with coefficients
$\lambda_sc_J$ times constants. The denominators of $\rho$ and $\eta'_0$
are products of sums $\lambda_{G'}$ with $G'$ connected and
$h\in G'\subseteq G$. In particular $b\notin G'$.

The identity \eqref{prestep} holds identically in $\lambda$. Replace
$\lambda_b$ by $\lambda_b-1$ in it. The left term $v_b(I)$ and the
denominators do not change, $w$ becomes $w-f_b$, and $\rho,\eta'_0$
become forms $\rho^*,\eta'$ of the same kind. Since $\rho^*$ is closed
and $\diff(q/b)=-(q/b)f_b$,
\[
 D_\lambda\Big(\frac qb\,\rho^*\Big)=\frac qb\,(w-f_b)\wedge\rho^*
 =v_b(I)-\frac hb\,\eta' .
\]
This is \eqref{stepeq} with $\xi=(q/b)\rho^*$.
\end{proof}

\subsection{The chain of exchanges}\label{chainsec}
Since $c$ is a load of $u^aE=\prod_iu_i^{a_i+1}$, there is a selection
of load $c$ for this product. It consists of $N$ pairs $(h,b)$, where $h$
is the label of a form and $b$ is the label of a coordinate that occurs
in this form. Each $u_i$ occurs in exactly $a_i+1$ pairs and each $x_j$
in exactly $c_j$ pairs. Fix an order
$(h_1,b_1),\ldots,(h_N,b_N)$ of the pairs. Then
\[
 \prod_{t=1}^N\frac{h_t}{b_t}=\frac{u^aE}{x^c}.
\]
For a set $G$ of labels define its \emph{level before step $t$} by
\[
 k_t(G)=\#\{s<t:\ h_s\in G\}-\#\{s<t:\ b_s\in G\}.
\]

\begin{prop}[The chain]\label{chain}
For every order of the pairs there are $\theta\in\cV(\lambda)$ and
$\Xi\in\Omega^{m-2}(\lambda)$ with
\begin{equation}\label{finalexchange}
 \omega-\frac{u^aE}{x^c}\,\theta=D_\lambda\Xi ,
\end{equation}
and such that $C\theta\in\cV[\lambda]$ for a product $C$ of factors
$\lambda_G+k_t(G)$, where $2\le t\le N$ and $G$ is a proper connected
flat with $h_t\in G$ and $b_t\notin G$.
\end{prop}
\begin{proof}
Put $\mu^{(t)}=\sum_{s\le t}(\mathbf e_{h_s}-\mathbf e_{b_s})$ and
$r_t=\prod_{s\le t}h_s/b_s$. Thus $k_t(G)=\mu^{(t-1)}(G)$, and repeated
use of \eqref{translate} gives
$D_\lambda(r_t\,\xi)=r_t\,D_{\lambda+\mu^{(t)}}\xi$.

Let $\theta_0=\omega$. The first step needs no denominator: the
coordinate $b_1$ occurs in the form $h_1$, so replacing $b_1$ by $h_1$ in
the coordinate basis gives a basis, and by Lemma~\ref{Vspace}(i) the form
$\theta_1=(b_1/h_1)\,\omega$ belongs to $\cV$. Then
$\theta_0-(h_1/b_1)\theta_1=0$. For $t\ge2$ apply Lemma~\ref{step} to
$\theta_{t-1}$, the pair $(h_t,b_t)$ and $\mu=\mu^{(t-1)}$. This gives
$\theta_t\in\cV(\lambda)$ and $\xi_t$ with
\[
 \theta_{t-1}-\frac{h_t}{b_t}\,\theta_t=D_{\lambda+\mu^{(t-1)}}\,\xi_t,
 \qquad\text{hence}\qquad
 r_{t-1}\theta_{t-1}-r_t\theta_t=D_\lambda(r_{t-1}\xi_t).
\]
Adding these identities for $t=1,\ldots,N$ gives \eqref{finalexchange}
with $\theta=\theta_N$ and $\Xi=\sum_{t\ge2}r_{t-1}\xi_t$. The statement
on denominators is the one in Lemma~\ref{step}.
\end{proof}
\subsection{Elimination}\label{elim}
To set $\lambda=0$ in \eqref{finalexchange} we need to know that
$\theta$ is determined by this identity, and that $\Xi$ can be chosen
polynomial in $\lambda$. Both facts come from the study of an ideal.

Let $I$ be a set of $m-1$ independent labels. Since $q$ is not in the
span of $I$, the forms $e_q$ and $f_b$, $b\in I$, are a basis of
$\Omega^1$ over $K(x)$. Every label has an expression
$\ell=\kappa_\ell\,q+\sum_{b\in I}\kappa_{\ell b}\,b$ with constants
$\kappa$. Dividing $\diff\ell$ by $\ell$ gives
$f_\ell=\sum_{b\in I}\kappa_{\ell b}\,(b/\ell)\,f_b$. Hence
\begin{equation}\label{zb}
 w=\sum_{b\in I}z_b\,f_b,\qquad
 z_b=\lambda_b+\sum_{\ell\notin I}\kappa_{\ell b}\,\frac b\ell\,
 \lambda_\ell .
\end{equation}
Let $\mathfrak z$ be the ideal of $K(x)[\lambda]$ generated by the
$z_b$, $b\in I$. It is the ideal generated by the coefficients of $w$ in
any basis of $\Omega^1$, so it does not depend on $I$. The elements
$z_b$ $(b\in I)$ and $\lambda_\ell$ $(\ell\notin I)$ are a system of
coordinates of the polynomial ring $K(x)[\lambda]$. Therefore
$\mathfrak z$ is a prime ideal, and a polynomial lies in $\mathfrak z$
exactly when it becomes zero under the substitution
\begin{equation}\label{subst}
 \lambda_b\ \longmapsto\ -\sum_{\ell\notin I}\kappa_{\ell b}\,
 \frac b\ell\,\lambda_\ell\qquad(b\in I).
\end{equation}
We say that a form in $\Omega^k[\lambda]$ \emph{vanishes modulo
$\mathfrak z$} if all its coefficients lie in $\mathfrak z$.

\begin{lem}[Division by $w$]\label{koszul}
Let $0\le k\le m-1$ and let $\rho\in\Omega^k[\lambda]$ satisfy
$w\wedge\rho=0$. If $k=m-1$, assume in addition that $\rho$ vanishes
modulo $\mathfrak z$. Then $\rho=w\wedge\sigma$ for some
$\sigma\in\Omega^{k-1}[\lambda]$. If $\rho$ is homogeneous of degree $r$
in $\lambda$, then $\sigma$ can be taken homogeneous of degree $r-1$; in
particular $\rho=0$ if $r=0$.
\end{lem}
\begin{proof}
This is the exactness of the Koszul complex of the variables $z_b$. We
include the short argument. Let $\Phi$ be the exterior algebra generated
by the $f_b$, $b\in I$, over $K(x)[\lambda]$. Every form is uniquely
$\rho'+e_q\wedge\rho''$ with $\rho',\rho''\in\Phi$, and
$w\wedge\rho=w\wedge\rho'-e_q\wedge(w\wedge\rho'')$. So it suffices to
prove the lemma for $\rho\in\Phi$.

We first show that the additional assumption is automatic for a form
$\rho\in\Phi$ of degree less than $m-1$. Write $\rho=\rho_0+\rho_1$,
where $\rho_0$ does not involve the coordinates $z_b$ and $\rho_1$
vanishes modulo $\mathfrak z$. The part of $w\wedge\rho$ that is linear
in the $z_b$ is $\sum_bz_b\,f_b\wedge\rho_0$. So $f_b\wedge\rho_0=0$ for
all $b\in I$, which makes $\rho_0$ a multiple of the product of all the
$f_b$. This product has degree $m-1$. Hence $\rho_0=0$.

Now we prove, by induction on the number of variables $z_b$, that a
form $\rho\in\Phi$ with $w\wedge\rho=0$ which vanishes modulo
$\mathfrak z$ is of the form $w\wedge\sigma$. With no variables,
$\rho=0$. Otherwise single out one variable $z$ with its form $f$, and
write $w=w'+zf$ and $\rho=\rho_1+f\wedge\rho_2$, where $\rho_1,\rho_2$
do not involve $f$. Then
\[
 0=w\wedge\rho=w'\wedge\rho_1+f\wedge(z\rho_1-w'\wedge\rho_2),
 \qquad\text{so}\qquad z\rho_1=w'\wedge\rho_2 .
\]
Setting $z=0$ we see that $\rho_2|_{z=0}$ is annihilated by $w'$, and it
vanishes modulo the remaining variables. By induction
$\rho_2|_{z=0}=w'\wedge\tau$, that is, $\rho_2=w'\wedge\tau+z\sigma$.
Then $z\rho_1=z\,w'\wedge\sigma$, so $\rho_1=w'\wedge\sigma$, and
$\rho=w\wedge(\sigma-f\wedge\tau)$.

The statement on degrees holds because $w$ is homogeneous of degree one
in $\lambda$: replace $\sigma$ by its component of degree $r-1$.
\end{proof}

The next lemma is the key to uniqueness. Its proof is an induction over
\emph{all} lists of forms, so we formulate it in that generality. Let
$\mathcal L$ be a finite list of nonzero linear forms that spans the
space $V$ of linear forms in $m\ge1$ variables, and let $q$ be a form
outside every proper subspace spanned by members of $\mathcal L$. The
parameters $\lambda_\ell$, $\ell\in\mathcal L$, and the ideal
$\mathfrak z=\mathfrak z(\mathcal L,q)$ are defined as above; for $m=1$
all $f_\ell$ vanish and $\mathfrak z=0$. For a subspace $W\subseteq V$
of codimension $k$ choose coordinates $y_1,\ldots,y_m$ of $V$ with
$W=\Span(y_{k+1},\ldots,y_m)$, and let $\deg_WH$ be the degree of a
polynomial $H$ in the variables $y_1,\ldots,y_k$. It depends only on
$W$. For example $\deg_W$ of a product of linear forms is the number of
factors outside $W$. Let $\mathcal C(\mathcal L)$ be the set of all
$H\in K[x][\lambda]$ that are homogeneous of degree $|\mathcal L|-m$ in
$x$ and satisfy
\begin{equation}\label{partial}
 \deg_WH\ \le\ \#\{\ell\in\mathcal L:\ \ell\notin W\}-\operatorname{codim}W
 \qquad\text{for every subspace }W\subseteq V .
\end{equation}

\begin{lem}[Injectivity]\label{injpi}
With the notation above, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\cH[\lambda]\subseteq\mathcal C(\cA)$.
\item $\mathcal C(\mathcal L)\cap\mathfrak z(\mathcal L,q)=0$ for every
$\mathcal L$ and $q$ as above.
\item A form $\eta\in\cV[\lambda]$ that vanishes modulo $\mathfrak z$ is
zero. In particular $K[\lambda]\cap\mathfrak z=0$.
\end{enumerate}
\end{lem}
\begin{proof}
(i) The set $\mathcal C(\cA)$ is closed under linear combinations with
coefficients in $K[\lambda]$. Let $B$ be a basis of $\cA$ and $W$ a
subspace of codimension $k$. At most $m-k$ members of $B$ lie in $W$, so
at least $k$ members lie outside. Hence the number of factors of
$P_{\cA\setminus B}$ outside $W$ is at most the right side of
\eqref{partial}.

(iii) Write $\eta=(H/E)\,\omega$ with $H\in\cH[\lambda]$. If $\eta$
vanishes modulo $\mathfrak z$, then $H\in\mathfrak z$, and $H=0$ by (i)
and (ii). For $C\in K[\lambda]\cap\mathfrak z$ apply this to $C\omega$.

(ii) We use induction on $|\mathcal L|$. For $m=1$ there is nothing to
prove. Let $m\ge2$ and suppose that
$0\ne H\in\mathcal C(\mathcal L)\cap\mathfrak z$. Fix $h\in\mathcal L$.

\smallskip\noindent\emph{Step 1: we may assume that
$H_0=H|_{\lambda_h=0}$ is nonzero.} The list $\mathcal L$ without $h$
has rank at least $m-1$, so we can choose $I$ not containing $h$. Then
$\lambda_h$ is one of the coordinates complementary to the $z_b$, and
$\lambda_hH'\in\mathfrak z$ implies $H'\in\mathfrak z$. Dividing $H$ by a
power of $\lambda_h$ does not affect \eqref{partial}.

\smallskip\noindent\emph{Step 2: $h$ divides $H_0$.} Suppose first that
another member of $\mathcal L$ is proportional to $h$. Apply
\eqref{partial} to $W=\Span(h)$, of codimension $m-1$. At most
$|\mathcal L|-2$ members lie outside $W$, so
$\deg_WH\le|\mathcal L|-m-1$, which is less than the degree of $H$ in
$x$. In coordinates with $y_m=h$ every monomial of $H$ therefore
contains $y_m$.

Suppose now that no other member is proportional to $h$. Choose $I$
containing $h$. The denominators in \eqref{subst} are the members
$\ell\notin I$, and none of them is divisible by $h$. So the identity
that expresses that $H$ becomes zero under \eqref{subst} can be
restricted to the hyperplane $h=0$. Denote restriction by a bar and let
$\bar{\mathcal L}$ consist of the forms $\bar\ell$, $\ell\ne h$. They
are nonzero and span the space $V/Kh$ of dimension $m-1$. The form
$\bar q$ lies outside every proper subspace spanned by members of
$\bar{\mathcal L}$: otherwise $q$ would lie in the proper subspace
spanned by the corresponding members of $\mathcal L$ and $h$. From
$\bar\ell=\kappa_\ell\bar q+\sum_{b\in I\setminus\{h\}}\kappa_{\ell b}
\bar b$ we see that the restriction of \eqref{subst} sends $\lambda_h$
to zero and is the substitution \eqref{subst} of
$(\bar{\mathcal L},\bar q)$ on the other parameters. Consequently
$\bar H_0\in\mathfrak z(\bar{\mathcal L},\bar q)$. Moreover
$\bar H_0\in\mathcal C(\bar{\mathcal L})$: its degree is
$|\mathcal L|-m=|\bar{\mathcal L}|-(m-1)$, and for a subspace
$W\ni h$ of $V$ with image $\bar W$ we have
$\deg_{\bar W}\bar H_0\le\deg_WH$, while the right side of
\eqref{partial} is the same for $(\mathcal L,W)$ and
$(\bar{\mathcal L},\bar W)$. By induction $\bar H_0=0$.

\smallskip\noindent\emph{Step 3: conclusion.} Write $H_0=h\,G$ with
$G\ne0$. For every $W$ we have $\deg_WG=\deg_WH_0-\deg_Wh$, so $G$
satisfies \eqref{partial} for the list $\mathcal L'$ obtained by
removing $h$. This list spans $V$: if it were contained in a hyperplane
$W$, then \eqref{partial} would give $\deg_WG\le-1$. So
$G\in\mathcal C(\mathcal L')$. Choose $I$ not containing $h$. The
substitution \eqref{subst} followed by $\lambda_h\mapsto0$ is the
substitution \eqref{subst} of $(\mathcal L',q)$. It annihilates $H$,
hence $H_0=hG$, hence $G$. By induction $G=0$, a contradiction.
\end{proof}
\begin{lem}[Polynomial primitives]\label{sat}
Let $1\le k\le m-1$ and let $\eta\in\Omega^k[\lambda]$ be nonzero. If
$\eta=D_\lambda\xi$ for some $\xi\in\Omega^{k-1}(\lambda)$, then
$\eta=D_\lambda\xi'$ for some $\xi'\in\Omega^{k-1}[\lambda]$ whose degree
in $\lambda$ is less than that of $\eta$. In particular $\eta$ has
positive degree in $\lambda$.
\end{lem}
\begin{proof}
We use induction on the degree $r$ of $\eta$ in $\lambda$. Clearing the
denominator, $C\eta=D_\lambda\xi$ with $0\ne C\in K[\lambda]$ and $\xi$
polynomial. Choose $\xi$ of least degree for this $C$. Denote the parts
of highest degree by $C^{\rm top}$, $\eta^{\rm top}$ and $\xi^{\rm top}$.

Note that $\xi\ne0$. We claim that $w\wedge\xi^{\rm top}\ne0$.
Otherwise Lemma~\ref{koszul}, applied in degree $k-1\le m-2$, gives
$\xi^{\rm top}=w\wedge\tau$ with $\tau$ homogeneous of one degree less.
This is absurd if $\xi$ has degree zero. In general
$\xi-D_\lambda\tau$ has smaller degree than $\xi$ and the same image
under $D_\lambda$, because $D_\lambda^2=0$. This contradicts the choice
of $\xi$.

So the part of highest degree of $D_\lambda\xi=\diff\xi+w\wedge\xi$ is
$w\wedge\xi^{\rm top}$, and
\[
            C^{\rm top}\,\eta^{\rm top}=w\wedge\xi^{\rm top}.
\]
Hence $C^{\rm top}\eta^{\rm top}$ vanishes modulo $\mathfrak z$. By
Lemma~\ref{injpi}(iii) the polynomial $C^{\rm top}$ is not in the prime
ideal $\mathfrak z$. So $\eta^{\rm top}$ vanishes modulo $\mathfrak z$.
Also $w\wedge\eta^{\rm top}=0$. Lemma~\ref{koszul} gives
$\eta^{\rm top}=w\wedge\sigma$ with $\sigma$ homogeneous of degree
$r-1$. Thus $r\ge1$, and $\eta-D_\lambda\sigma$ is zero or has degree
less than $r$. It still lies in the image of $D_\lambda$. By induction
it equals $D_\lambda\xi''$ with $\xi''$ of degree less than $r-1$, or
it is zero. Take $\xi'=\sigma+\xi''$.
\end{proof}

\begin{prop}[Uniqueness]\label{unique}
Let $r\in K(x)$ be nonzero and $\rho\in\cV(\lambda)$. If $r\rho$ lies in
$D_\lambda\Omega^{m-2}(\lambda)$, then $\rho=0$. Consequently the form
$\theta$ in \eqref{finalexchange} is the same for all orders of the
pairs and all choices made in Proposition~\ref{chain}.
\end{prop}
\begin{proof}
Multiplying by a polynomial in $\lambda$ we may assume that
$\rho\in\cV[\lambda]$. Suppose $\rho\ne0$, of degree $s$ in $\lambda$,
with part $\rho^{\rm top}$ of highest degree. By Lemma~\ref{sat},
$r\rho=\diff\xi+w\wedge\xi$ with $\xi$ polynomial of degree less than
$s$. Comparing the parts of degree $s$ shows that $r\rho^{\rm top}$
is $w\wedge\xi^{\rm top}$ or zero. So $\rho^{\rm top}$ vanishes modulo
$\mathfrak z$, and $\rho^{\rm top}=0$ by Lemma~\ref{injpi}(iii). This is
a contradiction. For the last assertion, subtract two identities
\eqref{finalexchange} and take $r=u^aE/x^c$.
\end{proof}

\subsection{Levels and the end of the proof}\label{levels}
By Proposition~\ref{unique} the least denominator of $\theta$ divides
the polynomial $C$ of Proposition~\ref{chain} for \emph{every} order of
the pairs. We now choose the order to suit a given flat.

Fix a proper connected flat $F$. Call a pair $(h_t,b_t)$
\emph{positive} if $h_t\in F$ and $b_t\notin F$, \emph{negative} if
$h_t\notin F$ and $b_t\in F$, and \emph{neutral} otherwise. A positive
pair raises the level of $F$ by one, a negative pair lowers it by one,
and a neutral pair does not change it. Let $P_+$ and $P_-$ be the
numbers of positive and negative pairs. Since $u_i$ occurs in $a_i+1$
pairs and $x_j$ in $c_j$ pairs,
\begin{equation}\label{PN}
                    P_+-P_-=\Delta(F).
\end{equation}
A factor $\lambda_F+k$ can enter the denominator only at a positive
step $t\ge2$, and then $k=k_t(F)$ is the level before that step. If all
positive pairs are placed first, as in \cite[Lemma~4.2]{WY}, these
levels are $1,2,\ldots,P_+-1$. They are nonzero in characteristic zero,
but $P_+$ can exceed $p$. The negative pairs can be used to keep the
levels low.

\begin{lem}[An order adapted to $F$]\label{order}
There is an order of the pairs in which every positive step $t\ge2$
starts at a level $k_t(F)$ with
\[
          1\ \le\ k_t(F)\ \le\ \max\{1,\Delta(F)-1\}.
\]
\end{lem}
\begin{proof}
If $P_+=0$ there is nothing to prove. Otherwise take the pairs in the
following order: one positive pair; then $\min\{P_+-1,P_-\}$ times a
positive pair followed by a negative pair; then the remaining positive
pairs; then all other pairs. After the first step the level is $1$. It
is $1$ again before each of the alternating positive pairs. If
$P_+-1>P_-$, the remaining $P_+-1-P_-$ positive pairs start at the levels
$1,2,\ldots,P_+-P_--1$. See Figure~\ref{levelfig}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.95cm,y=.62cm,font=\small]
 \draw[->,ink!60] (-.3,0)--(8.9,0) node[right,black] {step};
 \draw[->,ink!60] (0,-.3)--(0,3.9) node[above,black] {level of $F$};
 \foreach \y in {1,2,3}{\draw[ink!25] (0,\y)--(8.6,\y);
   \node[left] at (0,\y) {$\y$};}
 \draw[ink,very thick] (0,0)--(1,1)--(2,2)--(3,1)--(4,2)--(5,1)--(6,2)--(7,3);
 \draw[ink,very thick,dashed] (7,3)--(8.4,3);
 \foreach \p/\q in {1/1,3/1,5/1,6/2}{\fill[sea] (\p,\q) circle (3pt);}
 \foreach \x/\s in {.5/$+$,1.5/$+$,2.5/$-$,3.5/$+$,4.5/$-$,5.5/$+$,6.5/$+$}{
   \node at (\x,-.55) {\s};}
 \node at (7.8,-.55) {others};
\end{tikzpicture}
\caption{The order of Lemma~\ref{order} for $P_+=5$ and $P_-=2$, so
that $\Delta(F)=3$. The dots mark the levels at which the positive steps
after the first one start. They lie between $1$ and
$\Delta(F)-1$.}\label{levelfig}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{flatbound}]
Let $\theta$ be the form of Proposition~\ref{chain}. It does not depend
on the order, by Proposition~\ref{unique}. Let $C_0\in K[\lambda]$ be
the least common denominator of the coordinates of $\theta$ in a basis
of $\cV$. It divides every polynomial $C$ with $C\theta\in\cV[\lambda]$.

\smallskip\noindent\emph{The denominator does not vanish at
$\lambda=0$.} By Proposition~\ref{chain} every irreducible factor of
$C_0$ is of the form $\lambda_G+k$ with $G$ a proper connected flat and
$k$ an integer. Such a factor vanishes at $\lambda=0$ only if it is
proportional to $\lambda_G$. Suppose $\lambda_F$ divides $C_0$ for some
proper connected flat $F$. Use the order of Lemma~\ref{order} for this
$F$. Then $C_0$ divides a product of factors $\lambda_G+k_t(G)$. Those
with $G\ne F$ are not proportional to $\lambda_F$, because different
sets of labels have different sums of parameters. Those with $G=F$ have
$1\le k_t(F)\le\max\{1,\Delta(F)-1\}$. In characteristic zero such an
integer is nonzero. In characteristic $p$ it is nonzero in $K$ because
$\Delta(F)\le p$ by \eqref{flatcond}. This contradicts the assumption
that $\lambda_F$ divides $C_0$. Hence $C_0(0)\ne0$.

\smallskip\noindent\emph{Specialization.} Multiply
\eqref{finalexchange} by $C_0$. The left side
$C_0\,\omega-(u^aE/x^c)\,C_0\theta$ is polynomial in $\lambda$ and lies
in the image of $D_\lambda$. By Lemma~\ref{sat} it equals
$D_\lambda\Xi'=\diff\Xi'+w\wedge\Xi'$ with $\Xi'$ polynomial in
$\lambda$; if the left side is zero take $\Xi'=0$. Now set $\lambda=0$.
Then $w$ becomes zero, and $(C_0\theta)|_{\lambda=0}$ is an element
$(H_0/E)\,\omega$ of $\cV$ with $H_0\in\cH$. With $H=H_0/C_0(0)$ and
$\zeta=\Xi'|_{\lambda=0}/C_0(0)$ we obtain
\[
 \Big(1-\frac{u^aH}{x^c}\Big)\,\omega=\diff\zeta ,
\]
which is \eqref{goal}.

\smallskip\noindent\emph{Coefficients.} By Lemma~\ref{CT} the Laurent
polynomial $1-u^aH/x^c$ has zero coefficient at $x^0$, and at every
$x^{p\beta}$ in characteristic $p$. This gives $[x^c](u^aH)=1$ and
$[x^{c+p\beta}](u^aH)=0$ for $\beta\ne0$. The remaining assertions of
the theorem follow as explained after Theorem~\ref{cert0}.
\end{proof}

\begin{rem}\label{whichflats}
The proof uses \eqref{flatcond} only for those proper connected flats
that contain a form $u_i$ but not all the coordinates occurring in
$u_i$. For the other flats no positive pair exists.
\end{rem}
\ifcomplements
\section{Complements: local criteria and exact cancellation}\label{exact}

The theorems above bound the distance between loads and nonzero terms.
In special families one can say exactly which coefficients vanish. This
section and the next collect such results. They are independent of
Section~\ref{logproof}, and the main theorems do not depend on them.

\subsection{One form at a time}
\begin{lem}[Strings of a linear form]\label{strings}
Let $\ch K=p$, let $1\le c_j\le p-1$ for $j$ in a set $S$ of variables,
and let $L$ be a linear form with support $S$. For multiplication by $L$,
the box algebra on $S$ is a direct sum of graded strings
$g,Lg,\ldots,L^{l-1}g$ with $L^lg=0$. Each string has length $l=p$, or
has length $l<p$ and starts in a degree $b$ with $2b+l-1=c(S)$.
Consequently, for $1\le a<p$, multiplication by $L^a$ is injective in
degree $e$ if
\[
               2e+a\le c(S)\qquad\text{and}\qquad e+a\le p-1 .
\]
If some $c_j$ equals $p-1$, the second condition alone suffices.
\end{lem}
\begin{proof}
For unit capacities and odd $p$ the statement on strings is proved in
\cite[proof of Lemma~5]{Zhou}. For $p=2$ a form $L\ne0$ can be taken as a
coordinate, and all strings have length $2$. For general capacities use
the substitution of the proof of Theorem~\ref{zhouinput}. It makes the
box algebra a direct summand, as a graded module over $K[L]$, of a
square-zero algebra in $c(S)$ variables. The numbers of strings of each
length and starting degree are determined by the ranks of the powers of
$L$ between the graded pieces, so they are inherited by a direct
summand.

Now consider a string that meets degree $e$. If it is short, it starts
in a degree $b\le e$ and ends in degree $b+l-1=c(S)-b\ge e+a$. If it is
full, it ends in a degree at least $p-1\ge e+a$. In both cases $L^a$ is
nonzero on its element of degree $e$. If $c_j=p-1$, the form $L$ can
replace the coordinate $x_j$, and all strings are full.
\end{proof}

In characteristic zero the condition $2e+a\le c(S)$ suffices, by the
strong Lefschetz property of monomial complete intersections
\cite{Stanley}. For a single variable the exact condition in either
characteristic is $e+a\le c_j$. Applying the lemma to one factor at a
time gives a criterion that also allows a multiplier.

\begin{prop}[A local criterion]\label{local}
Let $0\ne f\in R_c$ be homogeneous, and let $L_1,\ldots,L_h$ be linear
forms with supports $S_1,\ldots,S_h$ among the variables of positive
capacity. For exponents $a_i\ge1$ let $b_i$ be the largest degree in the
variables of $S_i$ of a monomial of $f$, and put
\[
 e_i=b_i+\sum_{j<i,\ S_j\cap S_i\ne\varnothing}a_j .
\]
Then $f\prod_iL_i^{a_i}\ne0$ in $R_c$ if $2e_i+a_i\le c(S_i)$ whenever
$|S_i|\ge2$, and $e_i+a_i\le c_j$ whenever $S_i=\{j\}$. In
characteristic $p$ assume also $c_j\le p-1$ and $e_i+a_i\le p-1$ for all
$i$.
\end{prop}
\begin{proof}
Multiply by the powers in the given order. Before the $i$th step, expand
the current product in the monomials of the variables outside $S_i$. Its
coefficients are elements of the box algebra on $S_i$ of degree at most
$e_i$, and one of them is nonzero. Multiplication by $L_i^{a_i}$ acts on
these coefficients, and it is injective in each degree up to $e_i$ by
Lemma~\ref{strings} or the remarks after it.
\end{proof}

\begin{rem}[Positive forms]\label{positive}
Let $K=\R$ and suppose that, after changing the signs of some variables,
every form $L_i$ has a positive coefficient at every variable. If $0\ne f\in R_c$ is
homogeneous of degree $e$ and $2e+h\le|c|$, then
$f\,L_1\cdots L_h\ne0$ in $R_c$.
Indeed $R_c$ is the even cohomology ring of a product of projective
spaces. Complete the forms to $|c|-2e$ forms with positive coefficients.
By the mixed hard Lefschetz theorem \cite{DN}, multiplication by their
product is an isomorphism from degree $e$ to degree $|c|-e$.
\end{rem}

For example, let the supports be laminar, $f=1$ and all $a_i=1$, and
order the forms by increasing support. Then $u_1\cdots u_n\ne0$ in
characteristic zero as soon as $2(|I_U|-1)<c(U)$ for every support
$U$.

\begin{prop}[Two forms]\label{twodir}
Let $u,v$ be linear forms with supports $S,T$ and let $a,b\ge1$. Suppose
$\ch K=0$ or $\ch K>a+b$. If
\[
 c(S)\ge a,\qquad c(T)\ge b,\qquad c(S\cup T)\ge a+b+1,
\]
then $u^av^b\ne0$ in $R_c$. In particular
$\bx(u^av^b)\le\bxo(u^av^b)+1$.
\end{prop}

For two forms these are exactly the hypotheses of the weighted
permanent assertion in characteristic zero or in Theorem~\ref{Bthm}.
Here is an elementary proof.

\begin{proof}
Replace each $x_j$ by a sum of $c_j$ new variables of square zero. This
is a homomorphism from $R_c$ to a square-zero algebra, so it suffices to
prove the statement for unit capacities. We use induction on $a+b$.

Suppose a variable $y$ occurs in $u$ but not in $v$, with coefficient
$\mu$, and let $u_0$ be $u$ without this term. The coefficient of $y$ in
$u^av^b$ is $a\mu\,u_0^{\,a-1}v^b$. For $a=1$ it is nonzero because
$v^b$ is $b!$ times an elementary symmetric polynomial in at least $b$
variables. For $a\ge2$ the forms $u_0,v$ and the exponents $a-1,b$
satisfy the hypothesis. The case of a variable in $v$ alone is the same.

There remains the case $S=T$. Suppose $u^av^b=0$. Let $y$ be any
variable and write $u=u_0+\mu y$, $v=v_0+\nu y$. Then
\[
 u_0^{\,a}v_0^{\,b}=0,\qquad
 a\mu\,u_0^{\,a-1}v_0^{\,b}+b\nu\,u_0^{\,a}v_0^{\,b-1}=0 .
\]
Multiplying the second equation by $v_0$ gives
$u_0^{\,a-1}v_0^{\,b+1}=0$. So $u^{a-1}v^{b+1}$ vanishes after any
variable is set to zero. A squarefree monomial of degree $a+b$ omits one
of the at least $a+b+1$ variables. Hence $u^{a-1}v^{b+1}=0$. Repeating
this $a$ times gives $v^{a+b}=0$, which is false. For the last assertion
note that a uniform capacity $\bxo+1$ satisfies the three inequalities.
\end{proof}

\subsection{Real binary forms}
For binary forms with real coefficients, Descartes' rule of signs
controls the gaps in the support. Let $P(z)=\sum_{i=0}^n\mathsf a_iz^i$
be a real polynomial with $\mathsf a_0\mathsf a_n\ne0$, and let $q$ be
the number of pairs of nonreal roots, with multiplicity. We apply $\bx$
and $\rad$ to the binary form $\sum_i\mathsf a_ix^iy^{n-i}$, a product of
$n$ linear forms over $\C$. Its loads are all $(i,n-i)$. For consecutive
indices $i<j$ of the support let $l=j-i-1$ be the number of missing
indices between them.

\begin{thm}\label{descartes}
With this notation the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The gaps satisfy
\begin{equation}\label{budget}
 \sum_{i<j\ \mathrm{consecutive}}\Big(\floor{l/2}+
 \big[\,l\text{ odd and }\mathsf a_i\mathsf a_j>0\,\big]\Big)\ \le\ q ,
\end{equation}
where the bracket is $1$ if the condition holds and $0$ otherwise.
\item The largest value of $\rad(P)$, for given $n$ and $q$, is
$\min\{q+1,\floor{n/2}\}$.
\item The largest value of $\bx(P)$ is $s+\min\{q+1,s\}$ for $n=2s$,
and $s+1+q$ for $n=2s+1$.
\end{enumerate}
\end{thm}
\begin{proof}
(i) Let $V_+$ and $V_-$ be the numbers of sign changes in the sequences
of nonzero coefficients of $P(z)$ and of $P(-z)$. By Descartes' rule,
$P$ has at most $V_+$ positive and at most $V_-$ negative roots, so
$n-2q\le V_++V_-$. Consider consecutive indices $i<j$ of the support. If
$j-i$ is odd, exactly one of the two sequences changes sign there. If
$j-i$ is even, both change sign when $\mathsf a_i\mathsf a_j<0$ and none
does otherwise. Since the differences $j-i$ add up to $n$, the
inequality $\sum(j-i)-V_+-V_-\le2q$ is twice \eqref{budget}.

(ii), (iii): upper bounds. By \eqref{budget} a pair of consecutive
indices has $j-i\le2q+2$. A load between them is at distance at most
$\floor{(j-i)/2}\le q+1$ from the support. For $n=2s$ the number
$\bx(P)-s$ is the distance from $s$ to the support. For $n=2s+1$, if
$\bx(P)=s+1+e$ with $e>0$, the $2e$ indices from $s+1-e$ to $s+e$ are
missing, and \eqref{budget} gives $e\le q$.

Sharpness. Let $s',s''\ge0$ and $D\ge1$ be integers with
$s'+s''+D=n$. Choose real polynomials $\mathsf A,\mathsf B$ of degrees
$s',s''$ with positive coefficients and simple negative roots, and put
\[
 P_t(z)=\mathsf A(z)-t^D\,z^{s'+D}\,\mathsf B(t^2z)
\]
for small $t>0$. The support of $P_t$ consists of the indices
$0,\ldots,s'$ and $s'+D,\ldots,n$. As $t\to0$, the roots of $P_t$ are of
three kinds: $s'$ roots near those of $\mathsf A$; $s''$ roots of the
form $w/t^2$ with $w$ near a root of $\mathsf B$; and $D$ roots of the
form $w/t$ with $w$ near a root of
$\mathsf A_{s'}-w^D\mathsf B(0)$, where $\mathsf A_{s'}$ is the leading
coefficient of $\mathsf A$. Indeed $t^{s'}P_t(w/t)$ tends to
$w^{s'}(\mathsf A_{s'}-w^D\mathsf B(0))$ and $t^{2s'+D}P_t(w/t^2)$ tends
to $-w^{s'+D}\mathsf B(w)$. The roots of the first two kinds are real
and simple. Of the $D$ roots of the third kind, two are real if $D$ is
even and one if $D$ is odd. So $P_t$ has $\floor{(D-1)/2}$ pairs of
nonreal roots.

For (ii) take $D=2q+2$ if $q+1\le\floor{n/2}$, which gives a load at
distance $q+1$ from the support, and take $z^n+1$ otherwise. For (iii)
and $n=2s$ take $D=2q+2$ and $s'=s''=s-q-1$ if $q<s$, and $z^{2s}+1$ if
$q=s$. For $n=2s+1$ take $D=2q+1$ and $s'=s''=s-q$. In these cases the
gap is centred and $\bx(P_t)$ attains the bound.
\end{proof}

\begin{cor}\label{realpairs}
Let $Q$ be the product of the members of $s$ bases of real linear forms
in two variables. Then $\bx(Q)\le s+1$, and equality occurs for
every $s$.
\end{cor}
\begin{proof}
Write $Q=x^{k}y^{k'}P$, where $P$ has no coordinate factor. Each
coordinate occurs at most once in each basis, so $k,k'\le s$, and the
index $s$ lies in the interval $[k,2s-k']$ of the exponents of $x$ in
the loads of $Q$. All roots of $P$ are real. By \eqref{budget} with
$q=0$ no two consecutive indices are missing from the support. So $s$,
or both $s-1$ and $s+1$, belong to the support of $Q$. For equality take
$2s-1$ distinct positive numbers $\varrho_i$ and choose $\varrho_{2s}$
so that the elementary symmetric polynomial of degree $s$ of
$\varrho_1,\ldots,\varrho_{2s}$ vanishes. Then $\varrho_{2s}<0$, the
forms $x+\varrho_iy$ can be grouped into $s$ bases in any way, and the
middle coefficient of their product is zero.
\end{proof}

\subsection{Graphs: orientations and cacti}
Let $G$ be a multigraph without loops on the vertex set $[m]$. Give each
edge $e=jk$ a form $\mu_{e,j}x_j+\mu_{e,k}x_k$ with nonzero
coefficients, and let $P_{G,\mu}$ be the product of these forms. A
selection orients each edge towards the selected vertex, and its load is
the vector of indegrees. Let $\degen(G)$ be the degeneracy of $G$.

\begin{prop}\label{orientation}
An acyclic orientation is the only orientation with its indegrees.
Consequently, over every field,
\[
 \bx(P_{G,\mu})\le\degen(G)\le2\,\bxo(P_{G,\mu}).
\]
\end{prop}
\begin{proof}
If two orientations have the same indegrees, the edges on which they
differ form a digraph with equal indegree and outdegree at each vertex.
If it is not empty it contains a directed cycle. So the coefficient at
the indegree vector of an acyclic orientation is a single nonzero
product. Order the vertices so that each has at most $\degen(G)$ earlier
neighbours, counted with multiplicity, and orient every edge towards its
later end. This gives the first inequality. By \eqref{floor} every set
$U$ of vertices spans at most $\bxo\,|U|$ edges, so every subgraph has a
vertex of degree at most $2\bxo$. This gives the second.
\end{proof}

A \emph{cactus} is a simple graph in which every block is an edge or a
cycle. For a cycle $C$ with vertices $j_1,\ldots,j_l$ and edges
$e_i=j_ij_{i+1}$, indices modulo $l$, put
\[
 \sigma_C=\prod_i\mu_{e_i,j_i}+\prod_i\mu_{e_i,j_{i+1}} ,
\]
and call $C$ \emph{bad} if $\sigma_C=0$. For the graph polynomial
$\prod_{jk}(x_j-x_k)$ one has $\sigma_C=\pm(1+(-1)^{l})$, so the bad
cycles are the odd cycles in characteristic zero, and all cycles in
characteristic two.

\begin{thm}\label{cactus}
Let $G$ be a cactus with at least one edge.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A load of $P_{G,\mu}$ is the exponent of a nonzero term if and only
if no bad cycle has indegree one at each of its vertices, where only the
edges of the cycle are counted.
\item $\rad(P_{G,\mu})=1$ if there is a bad cycle, and $0$ otherwise.
\item $\bx(P_{G,\mu})=1$ if every component is a tree or contains
exactly one cycle, which is not bad. Otherwise $\bx(P_{G,\mu})=2$.
\end{enumerate}
\end{thm}
\begin{proof}
(i) Consider a block that contains at most one cut vertex. The
indegrees of its other vertices are part of the load, and the number of
edges of the block determines the contribution of the block to its cut
vertex. Removing the block and continuing, we see that the load
determines the indegrees within each block. So the coefficient at a load
is the product of the coefficients of the blocks. An edge has one
selection for each load. A cycle has one selection for each load, except
that the load with all indegrees one comes from the two cyclic
orientations, whose contributions add up to $\sigma_C$.

(ii) Let a load be given, and consider the bad cycles on which it
induces indegree one everywhere. In each of them choose one edge.
Reversing this edge in one or the other cyclic orientation moves one
unit between its ends, in either direction. The chosen edges form a
graph, and they can be oriented so that at each vertex the numbers of
incoming and outgoing chosen edges differ by at most one, as in the
proof of Corollary~\ref{sparsehole}. The resulting load is at distance
at most one and satisfies (i). Conversely a bad cycle gives a load that
is not in the support.

(iii) A tree, oriented away from a root, has indegrees at most one. In a
connected graph with one cycle and as many edges as vertices, a load with
entries at most one has all entries equal to one. After removing the
trees attached to the cycle, the cycle carries indegree one everywhere.
So $\bx=1$ exactly when the cycle is not bad. A component with two
cycles has more edges than vertices, so $\bx\ge2$. A cactus has
degeneracy at most $2$, and Proposition~\ref{orientation} gives
$\bx\le2$.
\end{proof}

\begin{cor}\label{line}
Let $G$ be a cactus of maximum degree $\Delta\ge3$, and let $P$ be the
graph polynomial of its line graph over $\Q$. Then $\bx(P)=\Delta-1$,
with a term of coefficient $\pm1$. Consequently the line graph has
Alon--Tarsi number $\Delta$, and the list chromatic index of $G$ is
$\Delta$.
\end{cor}
\begin{proof}
We claim that the line graph is $(\Delta-1)$-degenerate. In a subgraph
of $G$ with an edge, an edge at a vertex of degree one meets at most
$\Delta-1$ other edges. If there is no such vertex, some block is a
cycle with at most one cut vertex, and two adjacent vertices of this
cycle that are not cut vertices have degree two; the edge joining them
meets two other edges. By Proposition~\ref{orientation} some term of $P$
has exponents at most $\Delta-1$ and coefficient $\pm1$. If some term had
all exponents at most $\Delta-2$, the Combinatorial Nullstellensatz would
give a proper colouring of the line graph with $\Delta-1$ colours. This
is impossible, because the $\Delta$ edges at a vertex of maximum degree
form a clique. The last two assertions follow from the Combinatorial
Nullstellensatz with lists of size $\Delta$.
\end{proof}

The equality of the list chromatic index and $\Delta$ for these graphs
also follows from the theorem on series--parallel graphs in \cite{JMT}.
The argument above exhibits a coefficient. See \cite{Hefetz} for the
Alon--Tarsi number.
\section{Complements: broken-circuit covers}\label{nbc}

Corollary~\ref{twosided} bounds the distance from a load to the support
by the number of forms. This section relates the question to a
matroid invariant, the least number of bases without broken circuits
that cover the ground set, and computes examples. We fix a simple matroid
$\sM$ of rank $d\ge2$ and a basis $B$. In a representation by linear
forms we take the forms of $B$ as the coordinates $x_1,\ldots,x_d$ and
write
\[
                    g_B=\prod_{e\notin B}L_e
\]
for the product of the other forms. The product of all the forms is
$x_1\cdots x_d\,g_B$, with $\bx$ larger by one and the same $\rad$.

\subsection{Cover numbers}
Let $\dec(\sM)$ be the least number of independent sets that cover the
ground set. Fix a linear order of the ground set. A \emph{broken
circuit} is a circuit without its least element, and a set is
\emph{NBC} if it contains no broken circuit. A basis $T$ is NBC exactly
when no element $e\notin T$ is the least element of its fundamental
circuit in $T\cup\{e\}$. Every NBC set extends to an NBC basis: adjoin
repeatedly the least element outside the span. Let $\bc(\sM)$ be the
least number of NBC bases that cover the ground set, minimized over all
orders, and let $\rbc(\sM\mid B)$ be the same minimum over the orders in
which the elements of $B$ come first. Put
\[
 \lambda(\sM)=\max_{S:\ \rk S\ge2}\ceil{\frac{|S|-1}{\rk S-1}}.
\]

\begin{prop}\label{density}
For every simple matroid $\sM$ of rank at least two and every basis $B$,
\[
 \dec(\sM)\le\lambda(\sM)\le\bc(\sM)\le\rbc(\sM\mid B),\qquad
 \lambda(\sM)\le2\dec(\sM)-1 .
\]
In any representation $\bxo(g_B)\le\dec(\sM)-1$, and in characteristic
zero $\bx(g_B)\le2(\dec(\sM)-1)$.
\end{prop}
\begin{proof}
By Edmonds's theorem \cite{Edmonds},
$\dec(\sM)=\max_S\ceil{|S|/\rk S}$. For $k=\rk S\ge2$ one checks
$|S|/k\le(|S|-1)/(k-1)\le2|S|/k-1$, and a set of rank one has one
element. This gives $\dec\le\lambda\le2\dec-1$.

Let $q$ NBC bases cover the ground set, and let $S$ have rank $k\ge2$.
The parts of these bases in $S$ are NBC for the restriction of $\sM$ to
$S$, and extend to NBC bases of the restriction. Each of these contains
the least element of $S$, by the criterion on fundamental circuits. So
$|S|\le1+q(k-1)$. Hence $\lambda\le\bc$, and $\bc\le\rbc$ is clear.

For a set $U$ of coordinates, the flat spanned by $U$ consists of $U$
and of the forms $L_e$, $e\notin B$, supported in $U$. Its rank is $|U|$,
so there are at most $(\dec(\sM)-1)|U|$ such forms. Now \eqref{floor}
gives the bound for $\bxo$, and Corollary~\ref{onesided} the bound for
$\bx$.
\end{proof}

The same count gives a pointwise statement. If $q$ NBC bases cover the
ground set, for some order, then at most $(q-1)(|U|-1)$ forms outside
$B$ are supported in a set $U$ of at least two coordinates, and none in a
single coordinate.

\begin{cor}\label{nbcone}
Let $\ch K=0$, and let $q=\bc(\sM)$ or $q=\rbc(\sM\mid B)$. For every
load $\beta$ of $g_B$ there is a nonzero term $x^\alpha$ of $g_B$ with
\[
 \alpha_j-\beta_j\ \le\ \min\Big\{\dec(\sM)-1,\ \
 q-1-\floor{q/d}\Big\}\qquad(1\le j\le d).
\]
\end{cor}
\begin{proof}
If $g_B=1$, take $\alpha=\beta=0$. Otherwise by
Corollary~\ref{onesided}(ii) we may take
$\alpha_j-\beta_j\le\max_U\ceil{(|I_U|-1)/|U|}$. For $|U|=k\ge2$ this is
at most $\ceil{((q-1)(k-1)-1)/k}=q-1-\floor{q/k}$, which is largest for
$k=d$. The same maximum is at most $\dec(\sM)-1$ by
$|I_U|\le(\dec(\sM)-1)|U|$ from Proposition~\ref{density}.
\end{proof}

The corollary controls $\alpha-\beta$ from above only. Whether
$\rad(g_B)$ is bounded in terms of $\rbc(\sM\mid B)$ is
Question~\ref{qrel}. In Proposition~\ref{unbounded} the $n$ forms and
the coordinate $x_n$ span a set of rank two with $n+1$ elements, so
$\lambda\ge n$ there, and that example does not exclude such a bound.

\subsection{Examples}
The cover numbers can be computed in several families.

\smallskip\noindent\textbf{Uniform matroids.} In the uniform matroid of rank $d$
on $n$ elements the NBC bases are the bases that contain the least
element. Dividing the other elements into groups of at most $d-1$ shows
that $\bc=\rbc=\lambda=\ceil{(n-1)/(d-1)}$ for every $B$. For rank two
and $n=2s$ we get $\lambda=2\dec-1$.

\smallskip\noindent\textbf{Graphs.} For the cycle matroid of a simple
graph $G$ we have $\bc\le\degen(G)$. Order the vertices so that each has
at most $q=\degen(G)$ earlier neighbours. At each vertex give the edges
to its earlier neighbours different colours from a set of $q$ colours,
and order the edges by their later ends. In a cycle, the two edges at its
last vertex have different colours, and neither is the least edge of the
cycle. So no colour class contains a broken circuit, and the classes
extend to NBC bases.

A connected graph also has a spanning tree $B$ for which $\rad(g_B)=0$
in characteristic zero, for its usual representation by the forms
$x_j-x_k$. Take a depth-first search tree. Every other edge joins a
vertex to one of its ancestors, and in the coordinates given by the tree
edges its form is the sum of the variables on the tree path between its
ends. All coefficients are nonnegative, so every load is the exponent of
a nonzero term.

\begin{ex}[A star in $K_5$]\label{Kfive}
Let $B$ be the four edges at the vertex $0$ of the complete graph on
$\{0,\ldots,4\}$. Then $g_B=\prod_{1\le j<k\le4}(x_j-x_k)$, and
$\bx(g_B)=3$. For the order
\[
 01<02<03<04<13<12<14<24<23<34
\]
the trees $\{01,03,04,12\}$, $\{01,02,14,23\}$ and $\{01,13,24,34\}$ are
NBC and cover all edges. As $\lambda=3$, we get $\rbc(\sM\mid B)=3$. So
$\bx(g_B)+1$ can exceed $\rbc(\sM\mid B)$.
\end{ex}

\begin{ex}[The cover number depends on the basis]\label{nonfano}
Consider the seven columns, numbered $0,\ldots,6$, of
\[
 \begin{pmatrix}1&0&0&1&1&0&1\\0&1&0&1&0&1&1\\0&0&1&0&1&1&1\end{pmatrix}
\]
over $\Q$. The dependent triples are $013,024,056,125,146,236$. Hence
$\lambda=3$. For the natural order the bases $014,026,035$ are NBC and
cover, so $\bc=3$. Let $B=\{3,4,5\}$. Every pair from $\{0,1,2,6\}$ lies
in a dependent triple with a member of $B$, so in an order that begins
with $B$ it is a broken circuit. Four NBC bases are needed, and for the
order $3<4<5<0<1<2<6$ the bases $034,134,234,356$ suffice. Hence
$\rbc(\sM\mid B)=4$.
\end{ex}

\smallskip\noindent\textbf{Equality $\lambda=2\dec-1$ in rank three.}
Number the vectors $001,010,100,011,101,110$ of $\F_2^3$ by
$1,\ldots,6$, and let $B=\{1,2,3\}$.
The bases $125$ and $346$ partition the ground set, so $\dec=2$. The
whole set gives $\lambda\ge\ceil{5/2}=3$. The bases $123,125,146$ are NBC
for the natural order and cover. So $\rbc(\sM\mid B)=\lambda=3$.

\subsection{Trees of real pencils}
Let $\mathsf F$ be a rooted forest on the vertex set $[d]$ with at least
one edge. For each edge $e=jk$, with $j$ the parent of $k$, let
\[
 p_e=\prod_{i=1}^{n_e}(\mathsf a_{ei}x_j+\mathsf b_{ei}x_k)
\]
be a product of $n_e\ge1$ pairwise nonproportional forms with nonzero
real coefficients. Let $g_B=\prod_ep_e$, with $B$ the coordinates, and
$n_*=\max_en_e$.

\begin{thm}\label{tree}
For this family,
\[
 \rbc(\sM\mid B)=n_*+1,\qquad
 \bx(g_B)\le\min\{n_*,\ \bxo(g_B)+1\},\qquad \rad(g_B)\le1 .
\]
Moreover $\rad(g_B)=0$ exactly when every $p_e$ has all its $n_e+1$
coefficients nonzero. The characteristic polynomial of $\sM$ is
$(t-1)^{\mathsf c}\prod_e(t-n_e-1)$, where $\mathsf c$ is the number of
components of $\mathsf F$.
\end{thm}
\begin{proof}
Order the coordinates first, parents before children, and then the other
forms. For a root $k$ let $X_k=\{x_k\}$. For another vertex $k$ let
$X_k$ consist of $x_k$ and the forms of the edge from its parent $j$. Two
members of $X_k$ and the coordinate $x_j$ form a circuit whose least
element is $x_j$. So an NBC set contains at most one member of each
$X_k$. Conversely let $T$ contain exactly one member of each $X_k$. It is
a basis, since it is triangular for the order of the vertices. Let
$e\in X_k$ be outside $T$. Eliminating $x_k$ between $e$ and the chosen
member of $X_k$ leaves a multiple of $x_j$. If $x_j\notin T$, eliminate
$x_j$ in the same way, and continue towards the root. The process stops
at a coordinate in $T$, which belongs to the fundamental circuit of $e$
and precedes $e$. So $T$ is NBC. Thus the NBC sets are the sets with at
most one member in each $X_k$. This gives the characteristic polynomial
$\prod_k(t-|X_k|)$ by the broken-circuit theorem \cite{BZ}. Covering the
largest $X_k$ needs $n_*+1$ of these bases, and this many suffice. An
edge with $n_e=n_*$ gives a set of rank two with $n_*+2$ elements, so
$\lambda\ge n_*+1$.

For a selection let $k_e$ be the number of forms of $p_e$ that choose the
child. Let $\mathsf F_k$ be the subtree below a vertex $k$ with parent
$j$. A load $\alpha$ determines
\[
 k_{jk}=\sum_{w\in\mathsf F_k}\alpha_w-\sum_{e\in E(\mathsf F_k)}n_e .
\]
So the coefficient at $\alpha$ is the product over the edges of the
coefficients of $x_j^{\,n_e-k_e}x_k^{\,k_e}$ in $p_e$. If all these are
nonzero for all $e$ and all $k_e$, every load is in the support. In
general each $p_e$ has only real roots, and by \eqref{budget} a missing
exponent $k_e$ has both neighbours $k_e\pm1$ in the support. Changing
$k_e$ by one moves one unit between the ends of $e$, in either
direction. As in the proof of Corollary~\ref{sparsehole} the directions
can be chosen so that every coordinate changes by at most one. This
gives $\rad\le1$. If some coefficient of some $p_e$ vanishes, any load
with this value of $k_e$ is outside the support. Finally the selection in
which every form chooses the child has a nonzero coefficient and all
entries at most $n_*$, and $\bx\le\bxo+\rad$.
\end{proof}

\subsection{Vandermonde products}
For $d\ge2$ and $s\ge1$ let
\[
              V_{d,s}=\prod_{1\le j<k\le d}(x_j^s-x_k^s).
\]
Over a field of characteristic zero that contains the $s$th roots of
unity this is a product of $s\binom d2$ linear forms.

\begin{thm}\label{vand}
The support of $V_{d,s}$ is the set of permutations of
$(0,s,2s,\ldots,(d-1)s)$. With $\mathsf h=s(d-1)/2$,
\[
 \bx(V_{d,s})=2\mathsf h,\qquad\bxo(V_{d,s})=\ceil{\mathsf h},\qquad
 \rad(V_{d,s})=\floor{\mathsf h} .
\]
\end{thm}
\begin{proof}
The support is given by the expansion of the Vandermonde determinant in
the powers $x_j^s$. Every permutation has the entry $(d-1)s$, so
$\bx=2\mathsf h$. Exactly $s\binom k2$ of the linear forms are supported
on a set of $k$ coordinates, and \eqref{floor} gives
$\bxo=\ceil{\mathsf h}$. A vector with entries $\floor{\mathsf h}$ and
$\ceil{\mathsf h}$ and the correct sum is a load, by
Proposition~\ref{hall}. Every point of the support has an entry zero, so
this load is at distance at least $\floor{\mathsf h}$ from the support.

Conversely let $\beta$ be a load, sorted so that
$\beta_1\le\cdots\le\beta_d$. By Proposition~\ref{hall} the sum of the
first $i$ entries is at least $s\binom i2$, and the sum of the last
$d-i+1$ entries is at most the sum of the $d-i+1$ largest entries of the
permutation. Comparing $\beta_i$ with the average of each group gives
\[
        \frac{s(i-1)}2\ \le\ \beta_i\ \le\ \frac{s(i+d-2)}2 .
\]
So $|\beta_i-s(i-1)|\le\mathsf h$ for all $i$, and
$\rad\le\floor{\mathsf h}$.
\end{proof}

With the coordinates adjoined, the matroid of these forms has
$\lambda\ge1+\ceil{sd/2}$, since there are $d+s\binom d2$ elements. So
$\rad(V_{d,s})\le\rbc(\sM\mid B)-2$. For $s=2$ equality holds.

\begin{thm}\label{typed}
Let $\ch K\ne2$. Let $B$ consist of the coordinates
$\mathsf b_i=x_i$, and take the forms $\mathsf p_{ij}=x_i+x_j$ and
$\mathsf m_{ij}=x_i-x_j$ for $i<j$. This matroid, of type $B_d$, has
$\rbc(\sM\mid B)=d+1$, and
\[
 \rad(V_{d,2})=\bxo(V_{d,2})=\rbc(\sM\mid B)-2=d-1,\qquad
 \bx(V_{d,2})=2(d-1).
\]
\end{thm}
\begin{proof}
Order the coordinates first by increasing index, then the forms
$\mathsf p_{ij}$ by increasing $j-i$, then the forms $\mathsf m_{ij}$ by
decreasing $j-i$. For $1\le i\le d$ let
\[
 T_i=\{\mathsf p_{ij}:j>i\}\cup\{\mathsf m_{ji}:j<i\},\qquad
 F_i=\{\mathsf b_1\}\cup T_i .
\]
The $d-1$ forms of $T_i$ are independent, as one sees from their
coefficients outside $x_i$. They span the hyperplane $H_i$ on which the
linear functional with values $1$ on $\mathsf b_k$, $k\le i$, and $-1$ on
$\mathsf b_k$, $k>i$, vanishes. So $F_i$ is a basis. An element outside
$H_i$ has $\mathsf b_1$ in its fundamental circuit. The other elements
of $H_i$ are
\[
 \begin{array}{lll}
 \mathsf p_{ab}=\mathsf p_{ib}+\mathsf m_{ai}&(a<i<b),
  &\mathsf p_{ib}\text{ is earlier},\\
 \mathsf m_{ab}=\mathsf p_{ia}-\mathsf p_{ib}&(i<a<b),
  &\mathsf p_{ia}\text{ is earlier},\\
 \mathsf m_{ab}=\mathsf m_{ai}-\mathsf m_{bi}&(a<b<i),
  &\mathsf m_{ai}\text{ is earlier}.
 \end{array}
\]
So each $F_i$ is NBC. Together with $B$ the bases $F_1,\ldots,F_d$ cover
all $d^2$ elements. Proposition~\ref{density} gives
$\rbc\ge\lambda\ge(d^2-1)/(d-1)=d+1$. The remaining assertions are
Theorem~\ref{vand} for $s=2$, whose proof is valid in characteristic
different from two.
\end{proof}
\fi
\section{Questions}\label{questions}

\subsection{The range of the sumset identity}
\begin{question}\label{gapq}
Does $T(u^a)+\Lambda(E_i)=\Lambda(u^aE_i)$ hold for every $i$ in
characteristic $p>|a|$, with no further dependence on $n$?
\end{question}
Theorem~\ref{Bthm} gives this for $n\le2$ and whenever
$p\ge |a|+n-1$. Its counterexamples have $|a|=p$. In the remaining
range Theorem~\ref{omitcert} puts a restriction on a possible failure.
For an offending load $c$ there must be a proper connected flat with
$\Delta_i(F)>p$. In particular, if $p=N-2$ then every form must be in
that flat and each coordinate in it must have capacity zero. After
discarding variables with $c_j=0$, the same argument applies to the
restricted forms, all of which are nonzero because $c$ is a load.
Thus in this boundary case the restricted forms must be connected
and span a proper subspace containing no coordinate.

\subsection{The number of bases}
\begin{question}\label{qm}
Let $\ch K=p$ and $1\le a\le p-1$. What is the least number $l$ such
that, for every $n$ and for every matrix $M$ whose columns are the union
of $l$ bases of $K^n$, the product $u_1^a\cdots u_n^a$ is nonzero in the
square-zero algebra?
\end{question}
Theorem~\ref{C} gives $l\le p-1+a$, which is optimal if $p-1$
deletions are allowed. In characteristic zero $a+1$ bases
suffice, even after one deletion, by Corollary~\ref{wycor}.
Corollary~\ref{fewbases} gives $a+1$ bases in characteristic $p$ when
$p\ge(a+1)(n-1)$. For $a=p-1$ over $\F_p$ the statement with $p$ bases is
the permanent conjecture of Alon, Linial and Meshulam
\cite[Conjecture~4.3]{ALM}, which
would imply that any $p$ bases of $\F_p^n$ form an additive basis. For
$a=1$ and two equal bases it is the conjecture of Kahn and Tarsi.

\begin{question}\label{qfour}
Is $\bx(x_1\cdots x_d\,B_A^{\,2})\le4$ for all primes $p\ge5$, all $d$
and all $A\in\GL_d(\F_p)$?
\end{question}
By Corollary~\ref{taus} a counterexample must have a proper connected
flat with $3(t-b)>p$ and another one with $(p-3)(b-t)>p$. For $p=5$ this
means $t-b\ge2$ on one flat and $b-t\ge3$ on another, which requires
$d\ge5$. For $d=5$ only $p=5$ and $p=7$ are not covered by
Theorem~\ref{D}. For $p=5$ the question is the conjecture of Kahn and
Tarsi in characteristic five, by Remark~\ref{char5}.

\begin{question}\label{qcube}
Let $\ch K=0$, $A\in\GL_d(K)$ and $s\ge1$. Does $B_A^{\,s}$ have a
nonzero term in which every exponent is $s-1$, $s$ or $s+1$?
\end{question}
Corollary~\ref{co} gives the upper and the lower bound for two possibly
different terms. Corollary~\ref{sparsehole} gives one term when every
column of $A$ has at most two nonzero entries.

\begin{question}\label{qroot}
Does $p\ge3r-1$ imply $\Theta_Y\notin(x_1^p,\ldots,x_d^p)$ for all
independent sets $Y_1,\ldots,Y_r$ as in Theorem~\ref{E}, without the
condition on flats?
\end{question}
Theorem~\ref{E} shows that $3r-1$ cannot be replaced uniformly by $3r-2$.

\ifcomplements
\subsection{Broken-circuit covers}
The bounds of Section~\ref{nbc} use only restrictions and fundamental
circuits. They suggest the following questions.

\begin{question}\label{qrel}
For a representation of a simple matroid in characteristic zero and a
basis $B$, is $\rad(g_B)\le\max\{1,\ \rbc(\sM\mid B)-2\}$?
\end{question}
Corollary~\ref{nbcone} is a one-sided step in this direction. By
Theorems~\ref{tree} and~\ref{typed} the bound would be attained. A
degeneration to a broken-circuit ring, as in \cite{PS}, controls the
dimensions of graded pieces, whereas the question concerns individual
coefficients.

\begin{question}\label{qbc}
Is $\bc(\sM)=\lambda(\sM)$ for every simple matroid of rank at least
two? For every basis $B$, is
$\rbc(\sM\mid B)\le\max\{\lambda(\sM),\dec(\sM)+1\}$?
\end{question}
Example~\ref{nonfano} shows that $\rbc(\sM\mid B)$ can exceed
$\lambda(\sM)$.

\begin{question}\label{qopt}
Does every representation of a simple matroid in characteristic zero
admit a basis $B$ with $\rad(g_B)=0$?
\end{question}
For graphs the answer is yes, by the depth-first search trees of
Section~\ref{nbc}.
\fi

\subsection{A quantitative obstruction}
For a real matrix $A=(\mathsf a_{ij})$ of order $d$ write
$\mathsf c_\alpha=[x^\alpha]B_A$ and put
\[
 U(A)=\sum_{\alpha\le2\cdot\one}|\mathsf c_\alpha|^2,\qquad
 V(A)=\max_{\pi\in\mathfrak S_d}\prod_i|\mathsf a_{i,\pi(i)}|^2 .
\]
By Corollary~\ref{basis}, $V(A)>0$ implies $U(A)>0$. For $d=2$ one
even has $U(A)\ge V(A)$. When $V(A)>0$, put a maximizing transversal on
the diagonal and normalize its entries to $1$. With off-diagonal entries
$\mathsf a,\mathsf b$ the difference is
$(\mathsf a+\mathsf b)^2+\mathsf a^2\mathsf b^2$.

\begin{prop}\label{quantfailure}
For each $d\ge4$ the infimum of $U(A)/V(A)$ over invertible real
matrices of order $d$ is zero.
\end{prop}
\begin{proof}
For $h>0$ consider the matrix
\[
 A_{h,t}=\begin{pmatrix}
 1&1&0&0\\ -h&h&1&1\\ 0&-h&1&1\\ h&0&1&1+t
 \end{pmatrix}.
\]
Writing $s=z+w$ we have
\[
 B_{A_{h,0}}=(x+y)(s+h(y-x))(s-hy)(s+hx)
    =(x+y)s^3-h^2s(x^3+y^3)+h^3xy(x^2-y^2).
\]
Modulo $(x^3,y^3,z^3,w^3)$ this equals $3(x+y)zw(z+w)$.
Thus $U(A_{h,0})=36$, while $V(A_{h,0})\ge h^2$ from the diagonal.
For fixed $h$ the ratio is continuous at $t=0$ and
$\det A_{h,t}=3ht$. Given $\varepsilon>0$, choose $h$ so that
$36/h^2<\varepsilon$, then choose $t\ne0$ sufficiently small.
Adjoining an identity block preserves both quantities.
\end{proof}

For an integer example multiply the last row of $A_{7,1/49}$ by $49$.
The resulting matrix has determinant $21$, $U=90\,807$ and
$V=122\,500$.

\begin{question}\label{qparseval}
Does $U(A)\ge V(A)$ hold for all real orthogonal matrices?
\end{question}
For an orthogonal matrix $A$ there is a weighted statement. The inner
product on polynomials for which the monomials are orthogonal with
$\langle x^\alpha,x^\alpha\rangle=\alpha!$ is invariant under orthogonal
substitutions. As $\prod_iy_i$ has norm one, the numbers
$\alpha!\,\mathsf c_\alpha^2$ are a probability distribution on the
exponents. Computing the norm of $\partial^kB_A/\partial x_j^k$ in the
coordinates $Ax$ gives the factorial moments
\[
 \mathbb E\big[\alpha_j(\alpha_j-1)\cdots(\alpha_j-k+1)\big]
 =(k!)^2\,e_k(\mathsf a_{1j}^2,\ldots,\mathsf a_{dj}^2),
\]
where $e_k$ is the elementary symmetric polynomial. Hence, by Markov's
inequality and the union bound, $B_A$ has a nonzero term with all
exponents less than $k$ as soon as
$k!\sum_je_k(\mathsf a_{1j}^2,\ldots,\mathsf a_{dj}^2)<1$.
\appendix
\ifcomplements
\section{Explicit certificates in small cases}\label{certs}

This appendix gives explicit nonzero coefficients for some products of
Sections~\ref{charzero} and~\ref{two}, without the use of
Section~\ref{logproof}.

\subsection{Sparse forms first}
Let $\ch K=0$ and let $Q$ be the product of the members of $s$ bases of
linear forms in $d$ variables, as in Corollary~\ref{basis}. For every
$1\le t\le d$,
\[
 \bx(Q)\le C_t=\max\Big\{st,\ \ceil{\frac{2sd-1}{t+1}}\Big\}.
\]
Call a factor \emph{sparse} if it involves at most $t$ variables. A set
$U$ of variables supports at most $s|U|$ factors, so some variable of
$U$ occurs in at most $st$ sparse factors supported in $U$. Remove such
a variable and the sparse factors containing it, and repeat. Let each
sparse factor select the variable with which it was removed. This is the
only selection of the sparse factors with its load, and the load has
entries at most $st$. Now multiply by the other factors one at a time,
as in Proposition~\ref{local}. Each of them involves at least $t+1$
variables, of total capacity at least $(t+1)C_t\ge2sd-1$, and the degree
before each step is at most $sd-1$. So each step preserves nonvanishing.
The bound of Corollary~\ref{basis} is better in general, but this
argument names the starting monomial.

\subsection{Three variables}
We show directly that $B_A^{\,2}$ has a nonzero term with exponents at
most $3$ for $A\in\GL_3(K)$, when $\ch K=0$ or $\ch K\ge5$.

Suppose first that some column of $A$ has no zero entry. Scale the forms
to $x+\ell_i(y,z)$, and let $e_1,e_2,e_3$ be the elementary symmetric
polynomials of $\ell_1,\ell_2,\ell_3$. The coefficient of $x^3$ in
$B_A^{\,2}$ is the binary cubic $2(e_1e_2+e_3)$, and every monomial of a
binary cubic has exponents at most $3$. So it suffices to show that this
cubic is not zero. Two of the $\ell_i$ are independent. In coordinates
with $\ell_1=y$, $\ell_2=z$ and $\ell_3=\mathsf ay+\mathsf bz$, the
coefficients of $y^3$ and $z^3$ in $e_1e_2+e_3$ are
$\mathsf a(1+\mathsf a)$ and $\mathsf b(1+\mathsf b)$. If both vanish,
then $(\mathsf a,\mathsf b)$ is one of $(0,0)$, $(0,-1)$, $(-1,0)$,
$(-1,-1)$, and the coefficients of $y^2z$ and $yz^2$ are $(1,1)$,
$(0,-2)$, $(-2,0)$, $(-1,-1)$, respectively.

If a variable occurs in one form only, take its square from the square
of that form. The other two forms, restricted to the other two
variables, are independent, and the square of their product has a term
other than a pure fourth power. If a form is a multiple of one variable,
say of $z$, apply Proposition~\ref{twodir} to the squares of the other
two forms with capacities $(3,3,1)$. Otherwise every row and every
column of $A$ has exactly two nonzero entries, and up to permutations
the forms are $\mathsf ay+\mathsf bz$,
$\mathsf cx+\mathsf dz$, $\mathsf ex+\mathsf fy$. The coefficient of
$x^3z^3$ in the square of their product is
$2\,\mathsf b^2\mathsf c\,\mathsf d\,\mathsf e^2$.

\subsection{Six coefficients in four variables}
For $d=4$ the following table gives, for six patterns of zeros of $A$,
an exponent of $\Theta_A$ with entries at most $4$ whose coefficient is a
single monomial in the entries of $A$. A pattern lists the supports of
the four rows. In the third column, a pair $jk$ in position $i$ means
that the two factors $u_i$ select the variables $x_j$ and $x_k$. The
last column is the number of such selections. For instance the
coefficient in the first line is
$2\,\mathsf a_{13}\mathsf a_{14}\mathsf a_{24}^2\mathsf a_{33}^2
\mathsf a_{42}^2$.
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
Pattern & Exponent in $\Theta_A$ & Selections by row & Multiplicity\\
\midrule
\texttt{0011/0101/1010/1100} & $(1,3,4,4)$ & $34,\ 44,\ 33,\ 22$ & $2$\\
\texttt{0011/0101/1001/1110} & $(1,4,4,3)$ & $33,\ 22,\ 44,\ 23$ & $2$\\
\texttt{0011/0101/1010/1101} & $(3,4,4,1)$ & $33,\ 22,\ 13,\ 12$ & $4$\\
\texttt{0011/0101/1010/1111} & $(4,4,1,3)$ & $44,\ 22,\ 11,\ 12$ & $2$\\
\texttt{0011/0101/1011/1110} & $(4,4,1,3)$ & $44,\ 22,\ 11,\ 12$ & $2$\\
\texttt{0011/0111/1011/1100} & $(4,4,1,3)$ & $44,\ 22,\ 11,\ 12$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
For each row of the table the unordered pairs are forced by the
load. Each mixed pair gives two ordered choices, accounting for the
multiplicities in the last column. To see this,
subtract $\one$ from the exponent, which accounts for the factor
$x_1\cdots x_4$, and note that the variable with remaining exponent zero
is not used. In the first two lines this determines the selections of
three rows. In the third line it determines rows $1$ and $2$, and then
rows $3$ and $4$. In the last three lines row $1$ must take both units
of $x_4$, row $2$ both units of $x_2$, and row $3$ both units of $x_1$.

\subsection{A real lift that does not detect units}
One may try to decide whether a coefficient is nonzero modulo $p$ by
lifting to characteristic zero. Let $Z$ be a list of vectors of $\F_p^d$
that can be divided into at most $p-1$ independent sets, and lift their
entries to integers in $\{0,\ldots,p-1\}$. The product of the lifted
forms has nonnegative coefficients, and by Hall's theorem it has a term
with exponents at most $p-1$. But such a term need not survive modulo
$p$. In $\F_5^2$ the three bases
\[
 \big((2,3),(2,1)\big),\qquad\big((1,2),(0,1)\big),\qquad
 \big((3,0),(4,4)\big)
\]
give the forms $2x+3y$, $2x+y$, $x+2y$, $y$, $3x$, $4x+4y$, whose product
is $2xy^5+3x^5y$ modulo $5$.
\fi
\section{Computer checks}\label{compapp}

The package that accompanies this paper contains the programs listed
below, with their reference outputs. All computations are exact, over
$\Q$ or over prime fields.

\smallskip\noindent\texttt{unified\_checks.py} tests the results of
Sections~\ref{charzero}, \ref{flats} and~\ref{additive} on exhaustive
and random families: the sumset identity \eqref{sumset} in
characteristic zero ($7\,774$ identities, $160\,336$ lattice points) and
for a sample with $p\ge2N-2$.
It also checks the cut formula \eqref{cut}, the omission bounds and the
annihilator statement \eqref{relative}; the ranks of the spaces of
functions in Theorem~\ref{grid}; Proposition~\ref{margin},
Example~\ref{mix} and Corollary~\ref{fewdel}.

\smallskip\noindent\texttt{checks.py} recomputes the examples of
Sections~\ref{two} and~\ref{rooted}: Proposition~\ref{pencilprop} for
the primes from $7$ to $47$, Example~\ref{seven},
Remark~\ref{repeated}, Proposition~\ref{unbounded} and the matrix of
Section~\ref{certify}.
\ifcomplements
It also verifies the covers by NBC bases of Examples~\ref{Kfive}
and~\ref{nonfano} and of Theorem~\ref{typed}, and the table of
Appendix~\ref{certs}.
\fi
Finally it tests Theorem~\ref{flatbound}, including the vanishing of the
coefficients at $x^{c+p\beta}$, on $1\,427$ random lists over $\F_p$,
$p\le11$, that satisfy the flat condition.

\smallskip\noindent\texttt{boxes.cpp} enumerates $\GL_4(\F_p)$ up to
scaling of rows and columns for the product $\Theta_A$ of
Section~\ref{two}. A pattern of zeros of a nonsingular matrix of order
four admits a transversal, and there are $149$ such patterns up to
permutations of rows and columns. For each pattern the entries on a
spanning forest of the support graph are normalized to one. Singular
matrices are discarded, and the terms of $B_A^{\,2}$ with exponents at
most $3$ are computed. Table~\ref{counts} gives the numbers of normalized
matrices with $\bx(\Theta_A)=3$, which means that the coefficient of
$x_1^3x_2^3x_3^3x_4^3$ is nonzero, and with $\bx(\Theta_A)=4$. No matrix
has $\bx(\Theta_A)>4$, in agreement with Theorem~\ref{D}. The rows
marked ``core'' refer to the $19$ patterns in which every row has at
least two nonzero entries and every column has two or three. The counts
for all patterns, weighted by the sizes of the orbits, add up to
$|\GL_4(\F_p)|$.

\begin{table}[ht]
\caption{Normalized matrices of order four.}\label{counts}
\centering\small
\begin{tabular}{llrrr}
\toprule
Patterns & $p$ & Nonsingular & $\bx(\Theta_A)=3$ & $\bx(\Theta_A)=4$\\
\midrule
all & $5$ & $315\,477$ & $261\,071$ & $54\,406$\\
all & $7$ & $10\,843\,381$ & $9\,314\,678$ & $1\,528\,703$\\
\midrule
core & $5$ & $3\,446$ & $2\,877$ & $569$\\
core & $7$ & $25\,090$ & $21\,193$ & $3\,897$\\
core & $11$& $312\,458$ & $281\,091$ & $31\,367$\\
\bottomrule
\end{tabular}
\end{table}

\smallskip\noindent\texttt{examples.py} tests further examples and
lemmas: Examples~\ref{toycert}, \ref{sharpflat} and~\ref{charcut}, the
dimension formula of Theorem~\ref{C}(ii) in small cases,
Lemmas~\ref{saveone} and~\ref{hess} on exhaustive or
random families, and Propositions~\ref{binarytest} and~\ref{Ct}.
\ifcomplements
It also tests the polynomials in the proof of Theorem~\ref{descartes},
whose real roots are counted by Sturm sequences, and
Theorem~\ref{vand} for ten pairs $(d,s)$.
\fi

\smallskip\noindent\texttt{gap\_search.py} tests the portion of
Theorem~\ref{Bthm} with
$N\le p<2N-2$: up to scaling and ordering, all lists of two forms over $\F_5$ in two
to four variables, all lists of two or three forms over $\F_7$ in two
or three variables, and $4\,000$ random lists over each of $\F_7$, $\F_{11}$ and
$\F_{13}$. In $117\,008$ of the $196\,006$ lists some load lies outside
the support. All the tested identities held.

\smallskip\noindent\texttt{extensions.py} checks the coefficient
relations in Lemma~\ref{remove}, the stronger certificate of
Theorem~\ref{omitcert}, the endpoint $p=N-1$, the one-deletion bound,
the translate bounds of Theorem~\ref{translates} and the family in
Proposition~\ref{quantfailure}.
\subsection*{Use of artificial intelligence}
AI assistance was used for mathematical exploration, including the
proof of Lemma~\ref{remove}, the bounds for translates of boxes and the
quantitative counterexample, and for computations and revision of the
exposition.

\end{document}